\documentclass[letterpaper,11pt,oneside,reqno]{article}

\usepackage[pdftex,backref=page,colorlinks=true,linkcolor=blue,citecolor=red]{hyperref}
\usepackage[alphabetic,nobysame]{amsrefs}

\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage{upgreek}

\allowdisplaybreaks
\numberwithin{equation}{section}

\usepackage[nosort]{cleveref}
\usepackage{enumerate}
\usepackage{tikz}

\usepackage[DIV=12]{typearea}

\newcommand{\ssp}{\hspace{1pt}}
\newcommand{\xx}{\mathsf{x}}
\newcommand{\XX}{\mathsf{X}}
\newcommand{\kk}{\mathsf{k}}
\newcommand{\band}{\mathbf{B}}
\newcommand{\pdtile}[1]{\tikz[x=1.1em,y=1.1em,baseline=0.25em]{%
	\draw[gray!60] (0,0) rectangle (1,1);#1}}
\newcommand{\crosstile}{\pdtile{\draw[very thick] (0.5,0)--(0.5,1) (0,0.5)--(1,0.5);}}
\newcommand{\bumptile}{\pdtile{\draw[very thick] (0,0.5) arc[start angle=-90,end angle=0,radius=0.55em] (0.5,0) arc[start angle=180,end angle=90,radius=0.55em];}}
\newcommand{\halfbumptile}{\pdtile{\draw[very thick] (0,0.5) arc[start angle=-90,end angle=0,radius=0.55em];}}

\usepackage{aliascnt}
\newtheorem{proposition}{Proposition}[section]
\newaliascnt{lemma}{proposition}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{proposition}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\newaliascnt{theorem}{proposition}
\newtheorem{theorem}[theorem]{Theorem}
\aliascntresetthe{theorem}
\theoremstyle{definition}
\newaliascnt{remark}{proposition}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}

\title{Asymptotics of principal evaluations of $\beta$-Grothendieck polynomials at layered permutations}
\author{Greta Panova and Leonid Petrov}
\date{December 3, 2026}

\begin{document}

\maketitle

\begin{abstract}
	We study the asymptotics of the principal specializations
	$\Upsilon_w(\beta)=\mathfrak{G}^{\beta}_w(1,\ldots,1)$
	of the
	Grothen\-dieck polynomials
	with a general parameter $\beta>-1$
	at layered permutations
	$w$. The special case $\beta=0$ corresponds to Schubert
	polynomials.
	These specializations factor over the blocks of~$w$: a
	block of size $n$ preceded by $k$ entries contributes a
	$k\times k$ Hankel determinant
	$F(k,n,\beta)$
	of suitably normalized
	Narayana polynomials with indices starting at $n$. The
	Narayana polynomials are the moments of the Marchenko--Pastur
	law (which first appeared as the limiting spectral distribution
	of Wishart random matrices), so these determinants are
	log-gas averages.

	Using this log-gas representation, we show that the
	leading term of $\log F(k,n,\beta)$ is $(k+n)^2$ times an
	explicit function of $k/(k+n)$, uniformly in $k$. For
	$\beta\ne0$, this function has a third-order phase
	transition at
	$k/(k+n)=\min(\sqrt{1+\beta},1/\sqrt{1+\beta})$. Below
	this value, the log-gas has a soft edge. Above it, the
	gas fills its whole support. When $k/(k+n)$ exceeds
	this value by at least a fixed $\varepsilon>0$,
	$F(k,n,\beta)$ equals an elementary pipe-dream upper
	bound, up to an exponentially small relative error.
	For $\beta\ne0$, the ratio of $F(k,n,\beta)$ to this
	bound is the emptiness formation probability of a
	triangular region in the six-vertex model at its
	free-fermion point with domain wall boundary conditions.
	Our asymptotics prove the formula for its free energy,
	with the third-order transition, proposed by Colomo and
	Pronko \cite{colomo2024scaling}.

	From the leading asymptotics of the determinants,
	we find the growth
	constant
	$c_L(\beta)=\lim_{M\to\infty}M^{-2}\log_2\max\Upsilon_w(\beta)$
	over layered $w\in S_M$ as the supremum of an
	explicit function of one variable. For $-1<\beta<1$, the
	sets of rescaled block boundaries of the maximizers
	converge in the Hausdorff distance to a geometric
	progression together with its limit zero, and at
	$\beta=0$ we recover the ratio and the constant found in
	\cite{MoralesPakPanova2019} for Schubert polynomials. For
	$\beta\ge1$, we have $c_L(\beta)=\frac12\log_2(1+\beta)$,
	which is also the growth constant of the maximum and of
	the sum of $\Upsilon_w(\beta)$ over all permutations of a
	given size. This extends the $\beta=1$ result of
	\cite{GrothendieckShenanigans2024} to all $\beta\ge1$.
	For $\beta>1$, we also find the next term, of
	order $M^{3/2}$, of the layered maximum, and the shape
	of the maximizers.
	Finally, a counterexample of
	\cite{AndersonPanovaPetrov2026} to the Merzon--Smirnov
	conjecture \cite{merzon2016determinantal} for Schubert
	polynomials extends to all $\beta$ near $0$: no layered
	permutation maximizes $\Upsilon_w(\beta)$ over $S_{17}$.
\end{abstract}

\section{Introduction}
\label{sec:intro}

\subsection{Overview}

For $w\in S_M$, let $\mathfrak S_w(1,\ldots,1)$ be the
principal specialization of the Schubert polynomial
$\mathfrak S_w$ \cite{LascouxSchutzenberger1982Schubert}.
Stanley \cite{stanley2017some} suggested
that the limit
$\lim_{M\to\infty}M^{-2}\log_2\max_{w\in S_M}\mathfrak S_w(1,\ldots,1)$
exists, and asked for its value and for a limiting
description of the maximizing permutations. The question
remains open. From exact
values for $M\le10$, Merzon and Smirnov
\cite{merzon2016determinantal} conjectured that for every
$M$ the maximum is attained at a layered permutation.

Recall that a permutation $w\in S_M$ is \emph{layered} if
$\{1,\ldots,M\}$ splits into intervals, called
\emph{blocks}, such that $w$ maps each block onto itself
in reverse order. Let $L_M\subset S_M$ be the set of
layered permutations. For example, $32165487\in L_8$ has
blocks $\{1,2,3\}$, $\{4,5,6\}$, and $\{7,8\}$.
\Cref{fig:layered} shows a larger example.

For layered permutations, Morales, Pak, and Panova
\cite{MoralesPakPanova2019} answered Stanley's question:
the limit
$c_L(0)\coloneqq\lim_{M\to\infty}M^{-2}\log_2\max_{w\in L_M}\mathfrak S_w(1,\ldots,1)$
exists, $c_L(0)=0.2932\ldots$, and the block
boundaries of the maximizers in $L_M$, rescaled by $M$,
approach a geometric progression with ratio
$0.4331\ldots$. In particular, the $\liminf$ in Stanley's
question is at least $c_L(0)$.

In the other
direction, $\mathfrak S_w(1,\ldots,1)$ counts the reduced
bumpless pipe dreams of $w$
\cite{LamLeeShimozono2021BPD}, while all bumpless pipe
dreams of size $M$, reduced or not, are equinumerous with
$M\times M$ alternating sign matrices
\cite{Weigandt2020_bumpless}. By the enumeration of
alternating sign matrices \cite{zeilberger1996proof},
\cite{kuperberg1996another}, this bounds the
$\limsup$ by $\log_2(3\sqrt3/4)=0.3774\ldots$
\cite[Remark~6.8]{GrothendieckShenanigans2024}.

The layered analysis of \cite{MoralesPakPanova2019} was
extended in \cite{Zhang2025multilayered} to the
specializations $\mathfrak S_w(1,q,q^2,\ldots)$ of
multi-layered permutations at roots of unity~$q$.

\begin{figure}[ht]
	\centering
	\begin{tikzpicture}[scale=0.25]
		\foreach \a/\b in {0/1,1/3,3/7,7/17}
			\fill[gray!20] ({\a+0.5},{17.5-\b}) rectangle ({\b+0.5},{17.5-\a});
		\draw[gray!40,very thin] (0.5,0.5) grid (17.5,17.5);
		\foreach \v [count=\i] in {1,3,2,7,6,5,4,17,16,15,14,13,12,11,10,9,8}
			\fill (\v,{18-\i}) circle (5pt);
	\end{tikzpicture}
	\caption{The layered permutation
	$w=(1,3,2,7,6,5,4,17,16,\ldots,8)\in S_{17}$, with blocks
	(shaded) of sizes $1,2,4,10$. Row $i$ has its dot in
	column $w(i)$. Among layered permutations in $S_{17}$, it
	has the largest principal specialization
	$\mathfrak S_w(1,\ldots,1)$.}
	\label{fig:layered}
\end{figure}

Anderson, Panova, and Petrov found a permutation in
$S_{17}$ whose specialization exceeds that of every
layered permutation of the same size
\cite[Theorem~2]{AndersonPanovaPetrov2026}, which disproves
the Merzon--Smirnov conjecture. However, they conjectured
that the maximum over all permutations still has the
layered growth constant, that is,
$M^{-2}\log_2\max_{w\in S_M}\mathfrak S_w(1,\ldots,1)$
tends to $c_L(0)$
\cite[Conjecture~24]{AndersonPanovaPetrov2026}.

\medskip

The $\beta$-Grothendieck polynomials
$\mathfrak G^\beta_w$ \cite{fomin1994grothendieck} are a
one-parameter deformation of the Schubert polynomials,
with $\mathfrak G^0_w=\mathfrak S_w$, and the case
$\beta=-1$ corresponds to the Grothendieck polynomials of
\cite{lascoux1982structure}. The question of how
large the principal specializations of
$\mathfrak G^\beta_w$ can be was first
touched on in \cite{MPP4GrothExcited}, \cite{dennin2022}.
In particular, \cite{MPP4GrothExcited} asked whether the
layered analysis of \cite{MoralesPakPanova2019} extends
to $\beta>0$.
Morales, Panova, Petrov, and Yeliussizov
\cite{GrothendieckShenanigans2024} computed the analogous
limit for the principal specializations
$\Upsilon_w(\beta)\coloneqq\mathfrak G^\beta_w(1,\ldots,1)$
at $\beta=1$ and gave bounds for $\beta>0$. At
$\beta=1$, the maximum and the sum of $\Upsilon_w(1)$
over $w\in S_M$ both grow as $2^{M^2/2+o(M^2)}$, and
layered permutations reach this rate. The same paper also
shows that, for all values of $\beta$ and all $w\in L_M$,
the specialization $\Upsilon_w(\beta)$ factors over the
blocks of~$w$
\cite[Proposition~6.18]{GrothendieckShenanigans2024}. The
corresponding block factors $F(k,n,\beta)$ are, up to a
power of $1+\beta$, Hankel determinants of Narayana
polynomials
\cite[Theorem~6.15]{GrothendieckShenanigans2024} (see also
\cite[Theorem~5.9]{HKYY2019reverse}).

\medskip

In this paper, we find, for every $\beta>-1$, the leading
asymptotics of the block factors
$F(k,n,\beta)$
and the growth constant
\begin{equation}
	\label{eq:cL_def}
	c_L(\beta)\coloneqq\lim_{M\to\infty}\frac1{M^2}\log_2\max_{w\in L_M}\Upsilon_w(\beta)
\end{equation}
of the layered maximum. Our main results are as
follows:

\begin{enumerate}[$\bullet$]
	\item We find the leading asymptotics of
	$\log F(k,n,\beta)$ on the scale $(k+n)^2$, uniformly
	in $k$, and show that it has a third-order phase
	transition at
	$k/(k+n)=\min(\sqrt{1+\beta},1/\sqrt{1+\beta})$ for
	$\beta\ne0$ (\Cref{thm:asymptotics}).
	\item For $k/(k+n)$ at a fixed distance above the
	transition point, we compute $\log F(k,n,\beta)$
	explicitly up to an error exponentially small in $k+n$
	(\Cref{prop:frozen}). The main term is the logarithm of
	an elementary pipe-dream upper bound
	(\Cref{prop:sites}).
	\item We prove that the limit \eqref{eq:cL_def} defining
	$c_L(\beta)$ exists,
	and express $c_L(\beta)$ as the supremum of an explicit function
	of one variable (\Cref{thm:layered}).
	\item For $-1<\beta<1$, we determine the limit shape of
	the layered maximizers: their rescaled block boundaries
	converge to a geometric progression
	$\{\upalpha^j\}_{j\ge0}$ together with its limit $0$,
	where the ratio $\upalpha$ is the root of an explicit
	equation (\Cref{thm:layered}).
	\item For $\beta\ge1$, we show that
	$c_L(\beta)=\frac12\log_2(1+\beta)$ and that this is
	also the growth constant of the maximum and of the sum
	of $\Upsilon_w(\beta)$ over all of $S_M$
	(\Cref{thm:layered}). This extends the $\beta=1$ result
	of \cite{GrothendieckShenanigans2024}.
	\item For $\beta>1$, we find the correction of order
	$M^{3/2}$ to $\log\max_{w\in L_M}\Upsilon_w(\beta)$ and
	show that the block sizes of the maximizers lie within
	$O(M^{1/4})$ of an arithmetic progression
	(\Cref{prop:large_beta}).
	\item We extend the $S_{17}$ counterexample of
	\cite{AndersonPanovaPetrov2026} from $\beta=0$ to an
	explicit interval of $\beta$ around $0$
	(\Cref{rmk:non_layered}).
\end{enumerate}
Let us now describe these results in more detail.

\subsection{Asymptotics of block factors}
\label{subsec:intro_asymptotics}

For $k,n\ge0$, let $w_0(k,n)\in S_{k+n}$ be the
permutation that fixes $1,\ldots,k$ and reverses
$k+1,\ldots,k+n$, and let
$F(k,n,\beta)\coloneqq\Upsilon_{w_0(k,n)}(\beta)$. For a
composition $b=(b_\ell,\ldots,b_1)$ of $M$, let
$w(b)\in S_M$ be the layered permutation with blocks of
sizes $b_\ell,\ldots,b_1$ from left to right. Let
$M_i\coloneqq M-b_1-\cdots-b_i$ for $0\le i\le\ell$, so
that for $i\ge1$ the block of size $b_i$ is preceded by
$M_i$ entries. By
\cite[Proposition~6.18]{GrothendieckShenanigans2024},
\begin{equation}
	\label{eq:layered_product}
	\Upsilon_{w(b)}(\beta)=\prod_{i=1}^{\ell}F(M_i,b_i,\beta).
\end{equation}

Throughout the paper, we denote
\begin{equation*}
	\xx\coloneqq1+\beta>0.
\end{equation*}
The block factors are, up to a power of~$\xx$, Hankel
determinants of Narayana polynomials in~$\xx$. For
$m\ge0$, let $\mathrm{Dyck}(m)$ be the set of Dyck paths
of semilength $m$, and for $d\in\mathrm{Dyck}(m)$, let
$v(d)$ be its number of valleys, that is, of down steps
immediately followed by an up step. The Narayana
polynomials are
\begin{equation}
	\label{eq:narayana}
	\mathcal{L}_{m}(\xx)\coloneqq\sum_{d\in\mathrm{Dyck}(m)}\xx^{v(d)}.
\end{equation}
For example, $\mathcal L_0(\xx)=\mathcal L_1(\xx)=1$,
$\mathcal L_2(\xx)=1+\xx$, and
$\mathcal L_3(\xx)=1+3\xx+\xx^2$ (see \Cref{fig:dyck}). In
general,
$\mathcal L_m(\xx)=\sum_{j=0}^{m-1}\frac1m\binom mj\binom m{j+1}\xx^j$
for $m\ge1$, and $\mathcal L_m(1)=\frac1{m+1}\binom{2m}m$
is the Catalan number.
By \cite[Theorem~6.15]{GrothendieckShenanigans2024}, see also
\cite[Theorem~5.9]{HKYY2019reverse},
\begin{equation}
	\label{eq:F}
	F(k,n,\beta)=\xx^{-\binom{k}{2}}\det\bigl[\mathcal{L}_{n+i+j-2}(\xx)\bigr]_{i,j=1}^{k}.
\end{equation}

Let $N\coloneqq k+n$. We show that the leading term of
$\log F(k,n,\beta)$ is $N^2$ times an explicit function
of the ratio $\kk\coloneqq k/N$. In terms of the
constants $\uplambda_\pm\coloneqq(1\pm\sqrt\xx)^2$,
$\XX_+\coloneqq\max(1,\xx)$, and
$\updelta\coloneqq\min(\sqrt\xx,1/\sqrt\xx)$, this function
is
\begin{align*}
	h_{\xx}(\kk)&\coloneqq \kk\log\uplambda_+-\frac{\kk^2}{2}\log\xx+\kk^2\log \kk-\frac{(1+\kk)^2}{2}\log(1+\kk)-\frac{(1-\kk)^2}{2}\log(1-\kk),&&0\le \kk\le\updelta,\\
	h_{\xx}(\kk)&\coloneqq \kk(1-\kk)\log \XX_+-\frac{(1-\kk)^2}{2}\log(1-\updelta^2),&&\updelta\le \kk\le1,
\end{align*}
with $0\log0\coloneqq0$. At $\xx=1$ (the Schubert case),
we have $\uplambda_+=4$ and $\updelta=1$, so only the first
line is used, and it reads
\begin{equation*}
	h_1(\kk)=2\kk\log2+\kk^2\log\kk-\frac{(1+\kk)^2}{2}\log(1+\kk)-\frac{(1-\kk)^2}{2}\log(1-\kk),\qquad0\le\kk\le1.
\end{equation*}

\begin{figure}[ht]
	\centering
	\begin{tikzpicture}[scale=0.4]
		\foreach \s in {0,8,16,24,32}
			\draw[gray!50] (\s,0)--(\s+6,0);
		\draw[thick] (0,0)--(3,3)--(6,0);
		\node at (3,-1.2) {$1$};
		\begin{scope}[shift={(8,0)}]
			\draw[thick] (0,0)--(2,2)--(3,1)--(4,2)--(6,0);
			\draw[fill=white] (3,1) circle (5pt);
			\node at (3,-1.2) {$\xx$};
		\end{scope}
		\begin{scope}[shift={(16,0)}]
			\draw[thick] (0,0)--(2,2)--(4,0)--(5,1)--(6,0);
			\draw[fill=white] (4,0) circle (5pt);
			\node at (3,-1.2) {$\xx$};
		\end{scope}
		\begin{scope}[shift={(24,0)}]
			\draw[thick] (0,0)--(1,1)--(2,0)--(4,2)--(6,0);
			\draw[fill=white] (2,0) circle (5pt);
			\node at (3,-1.2) {$\xx$};
		\end{scope}
		\begin{scope}[shift={(32,0)}]
			\draw[thick] (0,0)--(1,1)--(2,0)--(3,1)--(4,0)--(5,1)--(6,0);
			\draw[fill=white] (2,0) circle (5pt) (4,0) circle (5pt);
			\node at (3,-1.2) {$\xx^2$};
		\end{scope}
	\end{tikzpicture}
	\caption{The five Dyck paths $d\in\mathrm{Dyck}(3)$,
	with their valleys marked by open circles and the
	weight $\xx^{v(d)}$ below each path. Summing the weights
	gives $\mathcal L_3(\xx)=1+3\xx+\xx^2$.}
	\label{fig:dyck}
\end{figure}

\begin{theorem}[\Cref{thm:asymptotics} in the text]
	For fixed $\xx>0$, we have the uniform convergence
	\begin{equation}
		\label{eq:intro_asymptotics}
		\sup_{0\le k\le N}\Bigl|\frac{1}{N^2}\log F(k,N-k,\beta)-h_{\xx}\Bigl(\frac kN\Bigr)\Bigr|\to0,\qquad N\to\infty.
	\end{equation}
	For $\xx\ne1$, $h_{\xx}$ is $C^2$ but not $C^3$ at $\kk=\updelta$.
\end{theorem}

The Narayana polynomials $\mathcal L_m(\xx)$ are the
moments of the Marchenko--Pastur law $\mu_{\xx}$
\cite{MarchenkoPastur} with
parameter $\xx$, so by Heine's
formula, $F(k,n,\beta)$ is the expectation of
$\prod_{i=1}^kt_i^{\ssp n}$ in the $k$-point log-gas,
that is, the orthogonal polynomial ensemble with the one-particle
weight~$\mu_{\xx}$ (see \Cref{sec:narayana}). The function $h_{\xx}$ comes from
the equilibrium measure of this log-gas, whose external
field is a multiple of $\log t$ (see \Cref{sec:asymptotics}). For
$\kk<\updelta$, the support of the equilibrium measure has a
soft left edge strictly inside $[\uplambda_-,\uplambda_+]$,
while for $\kk\ge\updelta$ it fills the whole interval. The two
formulas for $h_{\xx}$ match up to the second derivative at
$\kk=\updelta$, but not to the third, so the transition is of
third order. Third-order phase transitions in log-gases
and matrix models go back to \cite{GrossWitten1980},
\cite{DouglasKazakov1993}; see also the survey
\cite{MajumdarSchehr2014}. We prove
\Cref{thm:asymptotics} by the Laplace principle for this
log-gas, an analogue of the large deviation principle for
log-gases \cite{BenArousGuionnet1997},
\cite{AndersonGuionnetZeitouniBook}. The underlying
variational problem is the weighted equilibrium problem
of potential theory \cite{saff2013logarithmic}. At
$\beta=0$, we have
$\updelta=1$ and $\uplambda_-=0$, so the second regime reduces to
$\kk=1$ and the external field is singular at the hard edge
$t=0$. For this reason, we keep the argument
self-contained. In this case, $F(k,n,0)$ is also an
explicit product \cite{Proctor90}, \cite{FK},
\cite[Theorem~6.13]{GrothendieckShenanigans2024} (the
evaluation of the determinant below goes back to
\cite{DesainteCatherineViennot1986}):
\begin{equation*}
	F(k,n,0)=\det\Bigl[\frac{1}{n+i+j-1}\binom{2(n+i+j-2)}{n+i+j-2}\Bigr]_{i,j=1}^{k}=\prod_{1\le i<j\le n}\frac{2k+i+j-1}{i+j-1},
\end{equation*}
which allows a direct asymptotic analysis
in the Schubert case performed in \cite{MoralesPakPanova2019}.

\subsection{Saturated regime and pipe dreams}
\label{subsec:intro_saturated}

For $\updelta\le \kk\le1$, the second formula for $h_{\xx}$
has a direct meaning in terms of pipe dreams, which we
now recall. A \emph{pipe
dream} of size~$N$ is a tiling of the staircase
$\{(i,j)\colon i,j\ge1,\ i+j\le N\}$ by
crosses~\crosstile\ and bumps~\bumptile, with half
bumps~\halfbumptile\ on the adjacent cells $i+j=N+1$. We
identify it with its set $D$ of crosses. The tiles form $N$ pipes,
one entering each row from the left and one leaving each
column through the top. The pipe dream is \emph{reduced}
if any two pipes cross at most once. Traverse the cells
column by column from left to right, and from bottom to
top within each column, and replace by a bump every cross
whose two pipes have already crossed. This gives a
reduced pipe dream
\cite[Definition~1.1]{GrothendieckShenanigans2024}.
Let $\partial D(i)$ be the column through which its pipe
entering row~$i$ leaves. The permutation
$\partial D\in S_N$ is the Demazure product of $D$
\cite{KnutsonMiller2004}. In these terms
\cite[Theorem~2.3]{fomin1994grothendieck}, see also
\cite[Corollary~5.4]{KnutsonMiller2004},
\begin{equation}
	\label{eq:pipe_dreams}
	\Upsilon_w(\beta)=\sum_{D\colon\partial D=w}\beta^{|D|-\ell(w)}.
\end{equation}
Here $|D|$ is the number of crosses in~$D$, and $\ell(w)$
is the length of~$w$, that is, its number of inversions. In particular,
$\ell(w_0(k,n))=\binom n2$.

Every $D$ with $\partial D=w_0(k,n)$ lies in the band $\band$
of the $|\band|=k(n-1)+\binom n2$ cells with $k<i+j-1<k+n$.
The band contains the bottom pipe dream \cite{BilleyBergeron} of $w_0(k,n)$, which fills
the lowest $n-1$ rows of the staircase, and every
$D\subseteq\band$ containing this pipe dream has
$\partial D=w_0(k,n)$ (see \Cref{fig:band} and
\Cref{prop:sites}). For $\beta>0$, all terms of the sum
for $F(k,n,\beta)=\Upsilon_{w_0(k,n)}(\beta)$ are
positive, so extending it to all $2^{|\band|}$ subsets
$D\subseteq\band$ gives the upper bound
$\beta^{-\binom n2}(1+\beta)^{|\band|}$ for $F(k,n,\beta)$. The
ratio of $F(k,n,\beta)$ to this bound is a probability.
More generally, for all $\xx\ne1$ and $n\ge1$,
\begin{equation}
	\label{eq:intro_pd_probability}
	F(k,n,\beta)=\XX_+^{k(n-1)}(1-\updelta^2)^{-\binom n2}\ssp\mathbb P\bigl(\partial D=w_0(k,n)\bigr),
\end{equation}
where the random set $D\subseteq\band$ contains each cell of
$\band$ independently with probability $1-\updelta^2$. For
$\xx>1$, this is the computation above, since $\XX_+=\xx$
and $1-\updelta^2=\beta/(1+\beta)$. For $0<\xx<1$, it
follows from the case $\xx>1$ by the symmetry
$F(k,n,\beta)=\xx^{k(n-1)}F(k,n,\beta')$ with
$1+\beta'=1/\xx$ (\Cref{prop:exact}).

\begin{figure}[ht]
	\centering
	\begin{tikzpicture}[scale=0.45]
		\foreach \i in {1,...,7}{
			\pgfmathtruncatemacro{\r}{8-\i}
			\foreach \j in {1,...,\r}{
				\pgfmathtruncatemacro{\m}{\i+\j-1}
				\ifnum\m>4\relax
					\fill[gray!25] (\j-1,-\i) rectangle (\j,1-\i);
				\fi
				\draw[gray!60] (\j-1,-\i) rectangle (\j,1-\i);
			}
		}
		\foreach \i/\j in {5/1,5/2,5/3,6/1,6/2,7/1}
			\draw[very thick] (\j-0.5,-\i)--(\j-0.5,1-\i) (\j-1,0.5-\i)--(\j,0.5-\i);
		\foreach \i/\j in {1/6,2/4,3/5,4/2,4/3}
			\draw[very thick,blue!70!black] (\j-0.5,-\i)--(\j-0.5,1-\i) (\j-1,0.5-\i)--(\j,0.5-\i);
		\foreach \i in {1,...,7}
			\node[left] at (0,0.5-\i) {\scriptsize$\i$};
		\foreach \j in {1,...,7}
			\node[above] at (\j-0.5,0) {\scriptsize$\j$};
	\end{tikzpicture}
	\caption{The staircase of size $N=8$ for $k=n=4$, with
	rows $i$ numbered downward and columns $j$ to the
	right. The band $\band$ (shaded) consists of the
	$18$ cells with $4<i+j-1<8$. The crosses in rows
	$5,6,7$ fill the cells of $\band$ there and form the bottom
	pipe dream of $w_0(4,4)$, which is reduced. Adding any
	further crosses in $\band$, such as those in rows $1$
	to $4$, gives a pipe dream $D$ with
	$\partial D=w_0(4,4)$.}
	\label{fig:band}
\end{figure}

Let $\xx\ne1$, and recall that $\kk=k/N$. Up to $O(N)$, the
logarithm of the prefactor in
\eqref{eq:intro_pd_probability} is $N^2$ times
$\kk(1-\kk)\log \XX_+-\frac{(1-\kk)^2}{2}\log(1-\updelta^2)$, the
second formula for $h_{\xx}(\kk)$. For $\kk\ge\updelta$, this is
$h_{\xx}(\kk)$, so by \Cref{thm:asymptotics} the
probability in \eqref{eq:intro_pd_probability} is
$e^{o(N^2)}$. For $0<\kk<\updelta$, the second formula
exceeds $h_{\xx}(\kk)$ by some $c_{\kk}>0$ (see
\Cref{lem:transition}), so the probability is
$e^{-c_{\kk}N^2+o(N^2)}$. The next result sharpens the first
case: if $\kk$ exceeds $\updelta$ by a fixed amount, then the
random set $D$ has Demazure product $w_0(k,n)$ with
probability $1-O(e^{-\kappa N})$. Hence $F(k,n,\beta)$
saturates the upper bound
$\XX_+^{k(n-1)}(1-\updelta^2)^{-\binom n2}$ up to an
exponentially small relative error.

\begin{proposition}[\Cref{prop:frozen} in the text]
	Let $\varepsilon>0$. For $n\ge1$ and $k/N\ge\updelta+\varepsilon$,
	\begin{equation}
		\label{eq:intro_frozen_exact}
		\log F(k,n,\beta)=k(n-1)\log \XX_++\binom n2\log\frac{1}{1-\updelta^2}+O(e^{-\kappa N}),
	\end{equation}
	where $\kappa>0$ and the constant in $O(e^{-\kappa N})$ depend only on $\xx$ and $\varepsilon$. In particular, for $n\ge1$ and $k/N\ge1/\sqrt2+\varepsilon$,
	\begin{equation*}
		\log_2F(k,n,1)=\frac{N^2-k^2}{2}-\frac{N+k}{2}+O(e^{-\kappa N}),
	\end{equation*}
	which sharpens the estimate $\frac{N^2-k^2}{2}-O(N)$ of \cite[Lemma~6.19]{GrothendieckShenanigans2024}.
\end{proposition}

To prove \Cref{prop:frozen}, we use Chebyshev
polynomials to write
$F(k,n,\beta)$ as a Toeplitz-plus-Hankel determinant with
symbol $(1+\sqrt\xx\ssp z)^{n-1}(1+\sqrt\xx/z)^{n-1}$. For
$0<\xx<1$, the probability in
\eqref{eq:intro_pd_probability} is
$(1-\xx)^{\binom n2}F(k,n,\beta)$. An identity of Basor
and Ehrhardt \cite{BasorEhrhardt2009}, a
Toeplitz-plus-Hankel analogue of the
Borodin--Okounkov--Geronimo--Case formula
\cite{BorodinOkounkov2000}, \cite{GeronimoCase1979},
expresses this probability as a Fredholm
determinant, and we show that this determinant is
exponentially close to $1$. The case $\xx>1$ follows from
the symmetry $\xx\leftrightarrow1/\xx$ of \Cref{prop:exact}.

The probability in \eqref{eq:intro_pd_probability} is the
emptiness formation probability
\cite{ColomoPronko2008EFP} of a triangular region in
the six-vertex model at its free-fermion point with
domain wall boundary conditions. Explicit formulas for
it were obtained by Kitaev and Pronko
\cite{KitaevPronko2019}, and it was studied by Colomo and
Pronko \cite{colomo2024scaling} (see
\Cref{rmk:colomo_pronko}). By a saddle point analysis of
a discrete log-gas, Colomo and Pronko proposed a formula for the
exponential decay rate of this probability on the scale
$N^2$ for a fixed ratio $k/N$, with a third-order phase
transition at $\kk=\updelta$; see also
\cite[Remark~6.20]{GrothendieckShenanigans2024} for
$\beta=1$. \Cref{thm:asymptotics} proves this formula,
uniformly in~$k$. For a square region, a similar
third-order transition was found in
\cite{ColomoPronko2013}, and precise asymptotics for the
corresponding domino tilings of the Aztec diamond with a
rectangular corner removed were recently proved in
\cite{CharlierClaeys2025}.

\subsection{Layered maximum}

Recall the growth constant $c_L(\beta)$ defined in
\eqref{eq:cL_def}. For $\beta=0$, it is the constant
$c_L(0)$ of \cite{MoralesPakPanova2019}. The map $b\mapsto w(b)$ is a
bijection from the compositions of $M$ onto $L_M$, so the
maximum is over $\Upsilon_{w(b)}(\beta)$, and each of these
factorizes into the $F(M_i,b_i,\beta)$.
Combining the factorization with \Cref{thm:asymptotics},
which is uniform in $k$, reduces the computation of
$c_L(\beta)$ to a variational problem in one variable.

\begin{figure}[ht]
	\centering
	\begin{tikzpicture}[x=2.4cm,y=5cm]
		\draw[->] (-1.1,0)--(3.2,0) node[right] {$\beta$};
		\draw[->] (-1,-0.05)--(-1,1.1) node[above] {$c_L(\beta)$};
		\foreach \b in {0,1,2,3}
			\draw (\b,0)--(\b,-0.02) node[below] {\scriptsize$\b$};
		\node[below] at (-1,-0.02) {\scriptsize$-1$};
		\foreach \c in {0.5,1}
			\draw (-1,\c)--(-1.04,\c) node[left] {\scriptsize$\c$};
		\draw[gray!60] (1,0)--(1,0.5);
		\draw[dashed] (-1,0)--(0,0) plot[domain=0:1,samples=30] (\x,{ln(1+\x)/(2*ln(2))});
		\draw[thick] plot coordinates {(-1,0) (-0.9994,0.0004) (-0.9978,0.0015) (-0.9950,0.0032) (-0.9911,0.0055) (-0.9861,0.0084) (-0.9800,0.0117) (-0.9728,0.0154) (-0.9644,0.0196) (-0.9550,0.0241) (-0.9444,0.0290) (-0.9328,0.0342) (-0.9200,0.0397) (-0.9061,0.0454) (-0.8911,0.0515) (-0.8750,0.0578) (-0.8578,0.0643) (-0.8394,0.0710) (-0.8200,0.0780) (-0.7994,0.0851) (-0.7778,0.0924) (-0.7550,0.0999) (-0.7311,0.1076) (-0.7061,0.1154) (-0.6800,0.1234) (-0.6528,0.1316) (-0.6244,0.1398) (-0.5950,0.1483) (-0.5644,0.1568) (-0.5328,0.1655) (-0.5000,0.1743) (-0.4661,0.1832) (-0.4311,0.1922) (-0.3950,0.2014) (-0.3578,0.2107) (-0.3194,0.2200) (-0.2800,0.2295) (-0.2394,0.2391) (-0.1978,0.2489) (-0.1550,0.2587) (-0.1111,0.2686) (-0.0661,0.2787) (-0.0200,0.2889) (0.0272,0.2992) (0.0756,0.3096) (0.1250,0.3201) (0.1756,0.3307) (0.2272,0.3415) (0.2800,0.3524) (0.3339,0.3635) (0.3889,0.3747) (0.4450,0.3861) (0.5022,0.3976) (0.5606,0.4094) (0.6200,0.4213) (0.6806,0.4335) (0.7422,0.4459) (0.8050,0.4587) (0.8689,0.4718) (0.9339,0.4855) (1.0000,0.5000) (1.1000,0.5352) (1.2000,0.5688) (1.3000,0.6008) (1.4000,0.6315) (1.5000,0.6610) (1.6000,0.6893) (1.7000,0.7165) (1.8000,0.7427) (1.9000,0.7680) (2.0000,0.7925) (2.1000,0.8161) (2.2000,0.8390) (2.3000,0.8612) (2.4000,0.8828) (2.5000,0.9037) (2.6000,0.9240) (2.7000,0.9438) (2.8000,0.9630) (2.9000,0.9817) (3.0000,1.0000)};
		\fill (0,0.2932) circle[radius=1.5pt];
		\node[above left] at (0,0.2932) {\scriptsize$c_L(0)$};
	\end{tikzpicture}
	\caption{The growth constant $c_L(\beta)$ 
	\eqref{eq:cL_def}
		for $-1<\beta\le3$
	(solid), and the lower bound $\frac12\log_2\XX_+$ of
	\Cref{thm:layered} (dashed). The two agree for $\beta\ge1$.
	The marked point is $c_L(0)=0.2932\ldots$ of
	\cite{MoralesPakPanova2019}. The derivative of $c_L$ jumps
	at $\beta=1$.}
	\label{fig:cL}
\end{figure}

\begin{theorem}[\Cref{thm:layered} in the text]
	The limit \eqref{eq:cL_def} defining $c_L(\beta)$
	as the growth constant of the layered maxima
	exists, and
	\begin{equation}
		\label{eq:intro_c_sup}
		c_L(\beta)=\frac1{\log2}\sup_{0\le \kk<1}\frac{h_{\xx}(\kk)}{1-\kk^2}.
	\end{equation}
	\begin{enumerate}[$\bullet$]
		\item For $\beta\ge1$, $c_L(\beta)=\frac12\log_2(1+\beta)$. Moreover,
		\begin{equation*}
			\lim_{M\to\infty}\frac1{M^2}\log_2\max_{w\in S_M}\Upsilon_w(\beta)=\lim_{M\to\infty}\frac1{M^2}\log_2\sum_{w\in S_M}\Upsilon_w(\beta)=\frac12\log_2(1+\beta).
		\end{equation*}
		\item For $-1<\beta<1$, the supremum in \eqref{eq:intro_c_sup} is attained at a unique $\upalpha\in(0,\updelta)$, the unique root in $(0,\updelta)$ of
		\begin{equation}
			\label{eq:intro_alpha}
			(1+\upalpha^2)\log\uplambda_+-\upalpha\log\xx+2\upalpha\log\upalpha-(1+\upalpha)^2\log(1+\upalpha)+(1-\upalpha)^2\log(1-\upalpha)=0,
		\end{equation}
		and
		\begin{equation}
			\label{eq:intro_c_closed}
			c_L(\beta)=\frac12\bigl[\upalpha\log_2\uplambda_+-(1+\upalpha)\log_2(1+\upalpha)-(1-\upalpha)\log_2(1-\upalpha)\bigr],
		\end{equation}
		and $c_L(\beta)>\frac12\log_2\XX_+$. If $b=b^{(M)}$ are compositions of $M$ with $M^{-2}\log_2\Upsilon_{w(b)}(\beta)\to c_L(\beta)$, for instance the maximizers, then the sets $\{M_i/M\colon0\le i\le\ell\}$ converge in the Hausdorff distance to $\{\upalpha^j\colon j\ge0\}\cup\{0\}$.
		\item $c_L'(1^-)=\frac{4\sqrt2-5}{4\log2}$ and $c_L'(1^+)=\frac1{4\log2}$.
	\end{enumerate}
\end{theorem}

At $\xx=1$ (the Schubert case $\beta=0$), \eqref{eq:intro_alpha} and
\eqref{eq:intro_c_closed} recover the ratio
$\upalpha=0.4331\ldots$ and the constant
$c_L(0)=0.2932\ldots$ of
\cite{MoralesPakPanova2019} (\Cref{rmk:table}). At
$\beta=1$, \cite[Theorem~6.16 and Remark~6.17]{GrothendieckShenanigans2024} constructed
layered permutations reaching the growth constant
$\frac12$, with geometric block sizes of any ratio
in $[1/\sqrt2,1)$, and left open which compositions are
optimal. By the last item of \Cref{thm:layered},
the derivative of $c_L(\beta)$ jumps at $\beta=1$ (see \Cref{fig:cL}). For $\beta\ge1$,
the layered lower bound matches, to leading order, the
elementary bound
$\sum_{w\in S_M}\Upsilon_w(\beta)\le(1+\beta)^{\binom M2}$
from the pipe dream expansion, which proves the statement
about all of $S_M$ in the first item of
\Cref{thm:layered}. In the notation of
\cite[(6.17)]{GrothendieckShenanigans2024}, where
$c(\beta)$ denotes the base-$2$ growth constant over all
of $S_M$, this shows that $c(\beta)$ exists for
$\beta\ge1$, as conjectured for all $\beta\ge0$ in
\cite[Section~7.12]{MPP4GrothExcited}, and equals the upper bound
$\frac12\log_2(1+\beta)$ of
\cite[Proposition~6.22]{GrothendieckShenanigans2024}.

For $\beta>1$, \Cref{prop:large_beta} goes one order
further. The logarithm of the layered maximum has a
negative correction of order $M^{3/2}$ with an explicit
constant, and every maximizer is close, within
$O(M^{1/4})$ in each block, to an arithmetic progression
of block sizes that decreases from the last block to the
first. Such maximizers have about $\sqrt{2M/\log_\beta(1+\beta)}$ blocks, each
of size $O(\sqrt M)$, so their rescaled block boundaries
fill $[0,1]$, unlike the geometric progressions for
$-1<\beta<1$. The proof reduces the problem to a
quadratic optimization over compositions.

\subsection{Beyond layered permutations}

Merzon and Smirnov \cite{merzon2016determinantal}
conjectured that for every $M$, the maximum of
$\mathfrak S_w(1,\ldots,1)$ over $w\in S_M$ is attained
at a layered permutation. The larger of the two counterexamples in
\cite[Theorem~2]{AndersonPanovaPetrov2026} is the
non-layered permutation
\begin{equation*}
	u^*=(1,3,2,8,6,5,17,4,16,15,14,13,12,11,10,9,7)\in S_{17},
\end{equation*}
whose value $\Upsilon_{u^*}(0)$ exceeds the layered
maximum $\Upsilon_{w(1,2,4,10)}(0)$ over $S_{17}$ by
about $16\%$. In \Cref{rmk:non_layered}, we show that
$u^*$ still beats every layered permutation in $S_{17}$
for all $\beta$ with $-\beta_2\le\beta\le\beta_1$, where
$\beta_1=523/131072\approx0.004$ and
$\beta_2=75/65536\approx0.0011$. Hence for these $\beta$,
no layered permutation maximizes $\Upsilon_w(\beta)$ over
$S_{17}$.

The argument uses that, by \eqref{eq:pipe_dreams}, each
$\Upsilon_w(\beta)$ is a polynomial in $\beta$ with
nonnegative coefficients. For $\beta\ge0$, it then
suffices to compare $\Upsilon_{u^*}(0)$ with the layered
maximum at $\beta_1$. For $\beta<0$, we instead compare
the layered maximum at $\beta_2$ with a lower bound on
$\Upsilon_{u^*}(\beta)$ derived from the fact that every
pipe dream of $u^*$ contains a reduced one
\cite[Lemma~3.4(1)]{KnutsonMiller2004}. We compute both
layered maxima exactly from the block factorization over
all $2^{16}$ compositions of $17$.

The question for large $M$ remains open. For
$\beta\ge1$, layered permutations are optimal to leading
order: by \Cref{thm:layered}, the maximum over $S_M$ and
the maximum over layered permutations have the same
growth constant $\frac12\log_2(1+\beta)$. For
$-1<\beta<1$, we do not know whether
$M^{-2}\log_2\max_{w\in S_M}\Upsilon_w(\beta)$ converges
to $c_L(\beta)$. At $\beta=0$, this convergence is
\cite[Conjecture~24]{AndersonPanovaPetrov2026}.

\subsection{Outline}

In \Cref{sec:narayana}, we recall the pipe dream
expansion of $\Upsilon_w(\beta)$ and its block
factorization for layered permutations, and identify the
Narayana polynomials as the moments of the
Marchenko--Pastur law. This expresses $F(k,n,\beta)$ as
an average over a log-gas. In \Cref{sec:bounds}, we bound
$F(k,n,\beta)$ from above and below for $\xx>1$ by
locating its pipe dreams in a staircase, and pass to
$0<\xx<1$ by the symmetry $\xx\leftrightarrow1/\xx$. In
\Cref{sec:asymptotics}, we prove \Cref{thm:asymptotics}
by the Laplace principle for the log-gas, and
\Cref{prop:frozen} by writing $F(k,n,\beta)$ as a
Toeplitz-plus-Hankel determinant. In \Cref{sec:layered},
we combine the block factorization with
\Cref{thm:asymptotics} to prove \Cref{thm:layered}, go
one order further for $\beta>1$ in
\Cref{prop:large_beta}, and discuss non-layered
maximizers. \Cref{app:potential} contains the proofs of
the standard facts from potential theory used in
\Cref{sec:asymptotics}, and \Cref{app:elementary} the
proofs of three lemmas that use only elementary real
analysis.

\subsection{Acknowledgments}

This work grew out of discussions at the
American Institute of Mathematics (AIM) SQuaRE
``Young tableau asymptotics'' (2019--2024), organized by
Igor Pak, with Jehanne Dousse, Alejandro Morales, Greta
Panova, Leonid Petrov, and Damir Yeliussizov. 
The present work
was largely carried out with the help of AI (see the
statement below)
during the thematic programme
``Statistical Mechanics and Combinatorics of Discrete
Planar Structures'' (September--October 2026) at the
Erwin Schr\"odinger International Institute for
Mathematics and Physics (ESI), Vienna. We are grateful
to AIM and ESI for their support and hospitality.

GP was partially supported by NSF grant CCF:AF-2302174.
LP was partially supported by 
the Simons Foundation Travel Support for
Mathematicians.

\subsection{Provenance of work and AI statement}

The question of maximizing principal specializations of
$\beta$-Grothendieck polynomials over layered
permutations, which extends the Schubert case $\beta=0$
of \cite{MoralesPakPanova2019}, was raised in
\cite{MPP4GrothExcited} and posed to the AI models by
G.~Panova and L.~Petrov.
The work builds on
\cite{MoralesPakPanova2019} and
\cite{GrothendieckShenanigans2024}, but also involves
log-gases, as in \cite{ColomoPronko2013},
\cite{colomo2024scaling}, and Toeplitz-plus-Hankel determinants.

The main text and the proofs were written with Claude
Code (Claude Opus 5.5, Fable 5.1, and Fable 5.2). The
abstract and the Introduction were written with Claude
Code under close human supervision.

Claude Code also wrote and ran numerical checks. They
verify, in exact arithmetic for small values of the
parameters or by numerical quadrature, identities and
explicit formulas used in the proofs, including the
cited inputs \eqref{eq:layered_product} and
\eqref{eq:F}. They also compare the main
results with exact finite-size values (see
\Cref{rmk:num_energy,rmk:num_asymptotics,rmk:table,rmk:num_large_beta}).

Web-based ChatGPT sessions (ChatGPT~6~Pro and GPT-6.2
Astra) independently derived the leading asymptotics and
the layered maximum, in agreement with the text. Further
sessions refereed the paper, and we incorporated their
corrections.

The authors have read the entire paper and checked both
its mathematics and its exposition.

\section{Narayana measure}
\label{sec:narayana}

In this section, we identify the Narayana polynomials
\eqref{eq:narayana} as the moments of the
Marchenko--Pastur law (\Cref{lem:measure}). The block
factors $F(k,n,\beta)$ are, up to a power of $\xx$,
Hankel determinants \eqref{eq:F} of these polynomials, so
Heine's formula turns $F(k,n,\beta)$
into expectations over
orthogonal polynomial ensembles (\Cref{cor:heine}). We
first fix the normalization of the $\beta$-Grothendieck
polynomials and recall the notation and formulas of
\Cref{sec:intro}.

Throughout, $\xx=1+\beta>0$ and $\XX_+=\max(1,\xx)$, and
$\Upsilon_w(\beta)=\mathfrak{G}^{\beta}_w(1,\ldots,1)$. We
normalize the $\beta$-Grothendieck polynomials as in
\cite[Section~2]{fomin1994grothendieck}. Namely, for the longest
permutation of $S_N$, $\mathfrak G^\beta_w=x_1^{N-1}x_2^{N-2}\cdots
x_{N-1}$, and if $\ell(ws_i)=\ell(w)+1$, where
$s_i=(i,i+1)$ is the elementary transposition, 
we put
\begin{equation*}
	\mathfrak G^\beta_w=\frac{(1+\beta x_{i+1})\ssp f-(1+\beta x_i)\ssp
	f|_{x_i\leftrightarrow x_{i+1}}}{x_i-x_{i+1}},\qquad
	f=\mathfrak G^\beta_{ws_i}.
\end{equation*}
With this sign of $\beta$, all coefficients of
$\mathfrak G^\beta_w$ are nonnegative for $\beta\ge0$, and
$\mathfrak G^0_w=\mathfrak S_w$. Let
$PD(w)$ be the set of (not necessarily reduced) pipe
dreams $D$ with Demazure product $\partial D=w$. Then
\eqref{eq:pipe_dreams} reads
$\Upsilon_w(\beta)=\sum_{D\in PD(w)}\beta^{|D|-\ell(w)}$,
so that $\Upsilon_w(0)$ is the Schubert specialization,
the number of reduced pipe dreams of $w$
\cite{BilleyJockuschStanley1993}, \cite{BilleyBergeron}.
The block factors
$F(k,n,\beta)=\Upsilon_{w_0(k,n)}(\beta)$, where
$w_0(k,n)\in S_{k+n}$ fixes $1,\ldots,k$ and reverses
$k+1,\ldots,k+n$, are the Hankel determinants
\eqref{eq:F} of the Narayana polynomials
$\mathcal L_m(\xx)=\sum_{d\in\mathrm{Dyck}(m)}\xx^{v(d)}$
from \eqref{eq:narayana},
where $v(d)$ is the number of valleys of a Dyck path
$d$ (see \Cref{fig:dyck}). For a composition $b=(b_\ell,\ldots,b_1)$ of $M$,
the layered permutation $w(b)\in S_M$ has blocks of sizes
$b_\ell,\ldots,b_1$ from left to right, and, with
$M_i=M-b_1-\cdots-b_i$, its specialization factors over
the blocks as in \eqref{eq:layered_product}. This is the
general-$\beta$ version of
\cite[(6.16)]{GrothendieckShenanigans2024}. The first
block and the blocks of size one contribute nothing to
\eqref{eq:layered_product}, since
$F(0,n,\beta)=F(k,0,\beta)=F(k,1,\beta)=1$. Finally,
recall that $\uplambda_\pm=(1\pm\sqrt\xx)^2$.

\begin{lemma}
	\label{lem:measure}
	The numbers $\mathcal L_m(\xx)$, $m\ge0$, are the moments of the probability measure
	\begin{equation}
		\label{eq:mu_x}
		\mu_{\xx}(dt)=\frac{\sqrt{(\uplambda_+-t)(t-\uplambda_-)}}{2\pi\xx\ssp t}\ssp\mathbf{1}_{[\uplambda_-,\uplambda_+]}(t)\ssp dt+\bigl(1-\xx^{-1}\bigr)_+\ssp\delta_0(dt).
	\end{equation}
\end{lemma}
\begin{proof}
	Splitting a nonempty Dyck path at its first return,
	$d=Ud_1Dd_2$, gives
	\begin{equation*}
		v(d)=v(d_1)+v(d_2)+\mathbf 1_{d_2\ne\varnothing}.
	\end{equation*}
	Hence the series
	$\mathsf M(y)\coloneqq\sum_{m\ge0}\mathcal L_m(\xx)y^m$
	satisfies
	\begin{equation*}
		\mathsf M=1+y\ssp\mathsf M\bigl(1+\xx(\mathsf M-1)\bigr),
		\qquad\text{that is,}\qquad
		\mathsf M=1+(1-\xx)y\ssp\mathsf M+\xx y\ssp\mathsf M^2.
	\end{equation*}
	Solving this quadratic equation, we get
	\begin{equation*}
		\int\frac{\mu_{\xx}(dt)}{z-t}=\frac{z+\xx-1-\sqrt{(z-\uplambda_-)(z-\uplambda_+)}}{2\xx z},
	\end{equation*}
	where the branch of the square root is asymptotic to $z$ at infinity and equals $-|1-\xx|$ at $z=0$. Stieltjes inversion gives \eqref{eq:mu_x}. For $\xx\ne1$, the atom comes from the residue $(1-\xx^{-1})_+$ at $z=0$. For $\xx=1$, the right-hand side is $O(|z|^{-1/2})$ as $z\to0$, so there is no atom.
\end{proof}

Recall from \eqref{eq:F} that
$F(k,n,\beta)=\xx^{-\binom k2}\det[\mathcal L_{n+i+j-2}(\xx)]_{i,j=1}^k$,
and that $\mu_{\xx}$ is the Marchenko--Pastur law
\eqref{eq:mu_x}, whose moments are $\mathcal L_m(\xx)$.
Multiplying $\mu_{\xx}$ by $t$ removes its atom at $0$
and leaves a semicircle law on $[\uplambda_-,\uplambda_+]$:
\begin{equation}
	\label{eq:sigma_x}
	\sigma_{\xx}(dt)\coloneqq t\ssp\mu_{\xx}(dt)=\frac{1}{2\pi\xx}\sqrt{(\uplambda_+-t)(t-\uplambda_-)}\ssp\mathbf 1_{[\uplambda_-,\uplambda_+]}(t)\ssp dt,
\end{equation}
a probability measure with moments
$\int t^m\ssp\sigma_{\xx}(dt)=\mathcal L_{m+1}(\xx)$. Let
$V(t)\coloneqq\prod_{1\le i<j\le k}(t_j-t_i)$ be the
Vandermonde determinant. Denote by $\mathbb E_{\mu_{\xx},k}$
and $\mathbb E_{\sigma_{\xx},k}$ the expectations in the
$k$-point orthogonal polynomial ensembles with weights
$\mu_{\xx}$ and $\sigma_{\xx}$, that is, under the
probability measures on $\mathbb R^k$ proportional to
$V(t)^2\prod_{i=1}^k\mu_{\xx}(dt_i)$ and
$V(t)^2\prod_{i=1}^k\sigma_{\xx}(dt_i)$, respectively.

\begin{corollary}
	\label{cor:heine}
	For $n\ge1$,
	\begin{equation}
		\label{eq:heine}
		F(k,n,\beta)=\mathbb{E}_{\mu_{\xx},k}\Bigl[\ssp\prod_{i=1}^k t_i^{\ssp n}\Bigr]
		=\mathbb{E}_{\sigma_{\xx},k}\Bigl[\ssp\prod_{i=1}^k t_i^{\ssp n-1}\Bigr].
	\end{equation}
\end{corollary}
\begin{proof}
	Both equalities are Heine's formula
	\cite{Szego1975}, see also
	\cite[Section~2.1]{ismailBook}, with the
	normalizations
	$\det[\mathcal L_{i+j-2}(\xx)]_{i,j=1}^k=\xx^{\binom k2}$ and
	$\det[\mathcal L_{i+j-1}(\xx)]_{i,j=1}^k=\xx^{\binom k2}$.
\end{proof}

\begin{remark}[Symplectic form]
	\label{rmk:usp}
	The proofs of our main results do not depend on this
	remark; we use it only to compare with the literature. Let
	$J\coloneqq\bigl(\begin{smallmatrix}0&I_k\\-I_k&0\end{smallmatrix}\bigr)$,
	and let
	\begin{equation*}
		\mathrm{USp}(2k)\coloneqq\bigl\{U\in\mathrm U(2k)\colon U^{\mathsf T}JU=J\bigr\}
	\end{equation*}
	be the compact symplectic group, formed by the
	$2k\times2k$ unitary matrices preserving the symplectic
	form $J$. The eigenvalues of $U\in\mathrm{USp}(2k)$ come in
	complex conjugate pairs $e^{\pm\mathrm i\theta_j}$, with
	$\theta_j\in[0,\pi]$, $1\le j\le k$. Let $dU$ be the Haar
	probability measure on $\mathrm{USp}(2k)$. By the Weyl
	integration formula \cite{Weyl1946}, \cite{Forrester-LogGas}, the
	joint density of $\theta_1,\ldots,\theta_k$ under $dU$ is
	proportional to
	$\prod_{i<j}(\cos\theta_i-\cos\theta_j)^2\prod_{j}\sin^2\theta_j$.
	The change of variables
	$t_j=|1+\sqrt\xx\ssp e^{\mathrm i\theta_j}|^2=1+\xx+2\sqrt\xx\cos\theta_j$
	maps $[0,\pi]$ onto $[\uplambda_-,\uplambda_+]$ and
	$\sin^2\theta_j\ssp d\theta_j$ to a constant multiple of
	$\sigma_{\xx}(dt_j)$. Hence it turns the eigenvalue
	distribution of $U$ into the ensemble
	$\mathbb E_{\sigma_{\xx},k}$. Since
	$\det(I+\sqrt\xx\ssp U)=t_1\cdots t_k$, \eqref{eq:heine}
	reads
	\begin{equation*}
		F(k,n,\beta)=\int_{\mathrm{USp}(2k)}\det\bigl(I+\sqrt\xx\ssp U\bigr)^{n-1}dU.
	\end{equation*}
	Thus \Cref{thm:asymptotics} describes moments of
	characteristic polynomials of random symplectic matrices
	when the size $2k$ and the exponent $n-1$ grow
	proportionally. For a fixed exponent and $k\to\infty$,
	moments of $\det(I-U)$ over $\mathrm{USp}(2k)$ were computed
	in \cite{KeatingSnaith2000Lfunctions}, in connection with
	families of $L$-functions. Expanding
	$\det(I+\sqrt\xx\ssp U)^{n-1}$ by the dual Cauchy identity
	and integrating the Schur functions over
	$\mathrm{USp}(2k)$ \cite{BumpGamburd2006}, see also
	\cite{baik_rains2001algebraic}, gives
	\begin{equation*}
		F(k,n,\beta)=\sum_{\lambda\subseteq(k^{n-1})}s_{2\lambda}(1^{n-1})\ssp\xx^{|\lambda|},
	\end{equation*}
	where $s_{2\lambda}$ is the Schur polynomial of the
	partition with parts $2\lambda_i$. In particular,
	$F(k,n,\beta)$ is a polynomial in $\xx$ with nonnegative
	integer coefficients.
\end{remark}

\section{Elementary bounds}
\label{sec:bounds}

In this section, we bound $F(k,n,\beta)$ from above and
below, using the pipe dream expansion
\eqref{eq:pipe_dreams} for $\xx\ge1$ and the following
symmetry for $0<\xx<1$. Recall that $\xx=1+\beta$ and that
$F(k,n,\beta)$ is given by \eqref{eq:F}.

\begin{proposition}
	\label{prop:exact}
	For $k\ge0$ and $n\ge1$, $F(k,n,\beta)=(1+\beta)^{k(n-1)}F\bigl(k,n,-\frac{\beta}{1+\beta}\bigr)$.
\end{proposition}
\begin{proof}
	From the symmetry 
	$\mathcal L_m(\xx)=\xx^{m-1}\mathcal L_m(1/\xx)$, $m\ge1$,
	of the Narayana polynomials, by
	factoring powers of $\xx$ out of the rows and columns of
	the determinant
	\begin{equation*}
		F(k,n,\beta)=\xx^{-\binom k2}\det\bigl[\mathcal L_{n+i+j-2}(\xx)\bigr]_{i,j=1}^k
	\end{equation*}
	in \eqref{eq:F}, we get the desired identity.
\end{proof}

Recall from \Cref{subsec:intro_saturated} that we
identify a pipe dream of size~$N$ with its set $D$ of
crosses, a subset of the staircase
$\{(i,j)\colon i,j\ge1,\ i+j\le N\}$; thus $|D|$ is the
number of crosses. For $w\in S_N$, $PD(w)$ is the set of
(not necessarily reduced) pipe dreams $D$ of size~$N$
with Demazure product $\partial D=w$, and
$w_0(k,n)\in S_{k+n}$ fixes
$1,\ldots,k$ and reverses $k+1,\ldots,k+n$.

\begin{proposition}
	\label{prop:sites}
	Let $k\ge0$ and $n\ge1$, and let
	\begin{equation*}
		\band\coloneqq\{(i,j)\in\mathbb Z_{\ge1}^2\colon k<i+j-1<k+n\}
	\end{equation*}
	be the band of the staircase of size $k+n$ shown in \Cref{fig:band}. It consists of $|\band|=k(n-1)+\binom n2$ cells. Every $D\in PD(w_0(k,n))$ satisfies $D\subseteq\band$. Moreover, $F(k,n,\beta)\ge1$ for all $\xx>0$, and
	\begin{equation}
		\label{eq:site_bounds}
		\begin{aligned}
			\xx^{k(n-1)}\le F(k,n,\beta)&\le \xx^{k(n-1)}\Bigl(\frac{\xx}{\xx-1}\Bigr)^{\binom n2},&&\xx>1,\\
			1\le F(k,n,\beta)&\le(1-\xx)^{-\binom n2},&&0<\xx<1.
		\end{aligned}
	\end{equation}
\end{proposition}
\begin{proof}
	Since $i+j\le k+n$ on $\band$, the band lies in the staircase
	of size $k+n$. Its antidiagonal $i+j-1=m$ consists of $m$
	cells, so $|\band|=\sum_{m=k+1}^{k+n-1}m=k(n-1)+\binom n2$. A
	cross in the cell $(i,j)$ is the letter $s_{i+j-1}$,
	where $s_m=(m,m+1)$ is a simple transposition. The
	Demazure product of a word dominates, in the Bruhat
	order, the Demazure product of each of its subwords
	\cite[Lemma~3.4(1)]{KnutsonMiller2004}, and in particular
	each of its letters. Since $s_m\le w_0(k,n)$ exactly for
	$k<m<k+n$, every $D\in PD(w_0(k,n))$ lies in $\band$. Now let
	$D_0$ be a reduced pipe dream of $w_0(k,n)$, for instance
	the bottom pipe dream \cite{BilleyBergeron}, which
	consists of the cells $(k+i,j)$ with $i\ge1$ and
	$i+j\le n$. Then $|D_0|=\ell(w_0(k,n))=\binom n2$ and
	$D_0\subseteq\band$. For $D_0\subseteq D\subseteq\band$ we have
	$w_0(k,n)=\partial D_0\le\partial D$, and $\partial D$ lies
	in the parabolic subgroup generated by
	$s_{k+1},\ldots,s_{k+n-1}$, whose longest element is
	$w_0(k,n)$. Hence $D\in PD(w_0(k,n))$.

	Let $\beta\ge0$, so that all terms of
	\eqref{eq:pipe_dreams} are nonnegative. Keeping only the
	sets $D$ with $D_0\subseteq D\subseteq\band$ gives
	\begin{equation*}
		F(k,n,\beta)\ge\sum_{D_0\subseteq D\subseteq\band}\beta^{|D|-\binom n2}=(1+\beta)^{|\band|-\binom n2}=\xx^{k(n-1)},
	\end{equation*}
	and for $\beta>0$, summing over all $D\subseteq\band$ gives
	$F(k,n,\beta)\le\beta^{-\binom n2}\xx^{|\band|}=\xx^{k(n-1)}\bigl(\frac{\xx}{\xx-1}\bigr)^{\binom n2}$.
	This proves the claims for $\xx\ge1$. For $0<\xx<1$, let
	$\beta'\coloneqq-\beta/(1+\beta)$, so that
	$1+\beta'=1/\xx>1$. By \Cref{prop:exact},
	$F(k,n,\beta)=\xx^{k(n-1)}F(k,n,\beta')$, and the case
	$\xx>1$ applied to $\beta'$ gives
	$1\le F(k,n,\beta)\le(1-\xx)^{-\binom n2}$, since
	$\frac{1/\xx}{1/\xx-1}=\frac1{1-\xx}$.
\end{proof}

\section{Asymptotics of block factors}
\label{sec:asymptotics}

In this section, we find the leading asymptotics of the
block factors $F(k,n,\beta)$ \eqref{eq:F} when both
indices $k$ and $n$ grow proportionally.
\Cref{subsec:asym_statement} states the result. By
\eqref{eq:heine}, $F(k,n,\beta)$ is an expectation in an
orthogonal polynomial ensemble, and we prove
\Cref{thm:asymptotics} in
\Cref{subsec:asym_energy,subsec:asym_maximizers,subsec:asym_laplace,subsec:asym_proof}
by the Laplace principle for this ensemble. This
principle is an analogue of the large deviation
principle for log-gases \cite{BenArousGuionnet1997},
\cite{AndersonGuionnetZeitouniBook}, and the variational
problem behind it is the weighted equilibrium problem of
potential theory \cite{saff2013logarithmic}. We keep the
argument self-contained, since the cited large deviation
results assume a continuous external field on
$\mathbb R$, while here the points are confined to
$[\uplambda_-,\uplambda_+]$ and, for $\xx=1$, the external
field, a multiple of $\log t$, is singular at the hard
edge $t=0$.

In \Cref{subsec:asym_energy}, we set up the variational
problem behind the Laplace principle and state the facts
from potential theory that we need, which we prove in
\Cref{app:potential}. \Cref{subsec:asym_maximizers} finds
the maximizers explicitly, and \Cref{subsec:asym_laplace}
proves the Laplace principle and computes the maximal
value. \Cref{subsec:asym_proof} completes the proof.
Finally, in \Cref{subsec:asym_saturated}, we show that in
the saturated regime $n\ge1$, $k/N\ge\updelta+\varepsilon$, where
$\updelta=\min(\sqrt\xx,1/\sqrt\xx)$ and $\varepsilon>0$
is fixed, $F(k,n,\beta)$ equals the upper bound in
\eqref{eq:site_bounds} up to an exponentially small
relative error. \Cref{subsec:asym_numerics} collects
numerical checks.

\subsection{Statement}
\label{subsec:asym_statement}

Recall that $\xx=1+\beta>0$, $N=k+n$,
$\XX_+=\max(1,\xx)$, $\uplambda_\pm=(1\pm\sqrt\xx)^2$, and
$\updelta=\min(\sqrt\xx,1/\sqrt\xx)$. We restate the
definition of $h_{\xx}$ from \Cref{sec:intro}:
\begin{align}
	\label{eq:h_soft}
	h_{\xx}(\kk)&\coloneqq \kk\log\uplambda_+-\frac{\kk^2}{2}\log\xx+\kk^2\log \kk-\frac{(1+\kk)^2}{2}\log(1+\kk)-\frac{(1-\kk)^2}{2}\log(1-\kk),&&0\le \kk\le\updelta,\\
	\label{eq:h_frozen}
	h_{\xx}(\kk)&\coloneqq \kk(1-\kk)\log \XX_+-\frac{(1-\kk)^2}{2}\log(1-\updelta^2),&&\updelta\le \kk\le1,
\end{align}
with $0\log0\coloneqq0$. At $\xx=1$, we have $\updelta=1$, and
only \eqref{eq:h_soft} is used.

\begin{theorem}
	\label{thm:asymptotics}
	For fixed $\xx>0$, we have the uniform convergence
	\begin{equation}
		\label{eq:asymptotics}
		\sup_{0\le k\le N}\Bigl|\frac{1}{N^2}\log F(k,N-k,\beta)-h_{\xx}\Bigl(\frac kN\Bigr)\Bigr|\to0,\qquad N\to\infty.
	\end{equation}
	For $\xx\ne1$, $h_{\xx}$ is $C^2$ but not $C^3$ at $\kk=\updelta$.
\end{theorem}

\begin{remark}[Connection to \cite{colomo2024scaling}]
	\label{rmk:colomo_pronko}
	Let $\xx\ne1$ and $n\ge1$, and consider the ratio of
	$F(k,n,\beta)$ to the upper bound
	$\XX_+^{k(n-1)}(1-\updelta^2)^{-\binom n2}$ in
	\eqref{eq:site_bounds}, which is the probability in
	\eqref{eq:intro_pd_probability}. This ratio is the
	triangular
	emptiness formation probability $T_{r,s}$ of
	\cite{KitaevPronko2019}, \cite{colomo2024scaling} with $r=k+1$, $s=n-1$, and with
	the weight parameter of \cite{colomo2024scaling} equal to $\updelta^2$. Indeed, for
	$0<\xx<1$, substituting the expansion of $F(k,n,\beta)$
	from \Cref{rmk:usp} into this ratio gives the sum formula
	for $T_{r,s}$ of \cite{KitaevPronko2019} (see also
	\cite{colomo2024scaling}), because
	$s_{2\lambda}(1^{n-1})=\prod_{1\le i<j\le n-1}\frac{2\lambda_i-2\lambda_j+j-i}{j-i}$.
	The case $\xx>1$ follows from \Cref{prop:exact}.
	For $0<\kk<\updelta$, let $c$ be the difference of the
	right-hand sides of \eqref{eq:h_frozen} and
	\eqref{eq:h_soft} at $\kk$, so that $c>0$ by
	\Cref{lem:transition}. By \Cref{thm:asymptotics}, as
	$k/N\to\kk$, the ratio is $e^{-cN^2+o(N^2)}$. For
	$\kk\ge\updelta$, it is $e^{o(N^2)}$. Colomo and Pronko
	\cite{colomo2024scaling} proposed this decay rate, with
	its third-order phase transition at $\kk=\updelta$, from
	a saddle point analysis of a discrete log-gas. For
	$\beta=1$, the relation to \cite{colomo2024scaling} was
	noted in \cite[Remark~6.20]{GrothendieckShenanigans2024}.
\end{remark}

\subsection{Logarithmic energy and potentials}
\label{subsec:asym_energy}

For a compact $\Sigma\subset[0,\infty)$, let
$\mathcal P(\Sigma)$ be the set of probability measures
on $\Sigma$. It is compact in the weak topology. For
$\tau\ge0$ and $\rho\in\mathcal P(\Sigma)$ let
\begin{equation}
	\label{eq:J}
	\mathcal J_\tau(\rho)\coloneqq\iint\log|s-t|\ssp\rho(ds)\rho(dt)+\tau\int\log t\ssp\rho(dt)\in[-\infty,\infty),
\end{equation}
where the second term is omitted if $\tau=0$, as are the
terms with the factor $\tau$ in \Cref{lem:variational}
below. Since $\Sigma$ is compact, both integrands are
bounded above on $\Sigma$, so $\mathcal J_\tau(\rho)$ is
well-defined.

The functional $\mathcal J_\tau$ comes from the
expectation over $\sigma_{\xx}$ in \eqref{eq:heine}.
Namely, for the empirical measure $\rho$ of
$t_1,\ldots,t_k$, the logarithms of the Vandermonde
factor $V(t)^2$ and of the factor $\prod_it_i^{\ssp n-1}$
are $k^2$ times the two terms of \eqref{eq:J} with
$\tau=(n-1)/k$, once the diagonal terms are dropped from
the double integral. The points $t_i$ range over the
support $[\uplambda_-,\uplambda_+]$ of $\sigma_{\xx}$
\eqref{eq:sigma_x}, so we let
\begin{equation}
	\label{eq:Ex}
	\mathcal E_{\xx}(\tau)\coloneqq\sup_{\rho\in\mathcal P([\uplambda_-,\uplambda_+])}\mathcal J_\tau(\rho).
\end{equation}

For a finite positive measure $\rho$ on $\mathbb R$ with
compact support, its logarithmic potential and its
Stieltjes transform are
$U^\rho(t)\coloneqq\int\log|t-s|\ssp\rho(ds)\in[-\infty,\infty)$ for $t\in\mathbb R$ and $G^\rho(z)\coloneqq\int\frac{\rho(ds)}{z-s}$ for $z\in\mathbb C\setminus\operatorname{supp}\rho$. We say that $\rho$ has finite energy if $\iint|\log|s-t||\ssp\rho(ds)\rho(dt)<\infty$. A measure of finite energy has no atoms, since an atom would give positive mass to the diagonal, where the integrand is infinite.

The two lemmas below are the tools for showing in
\Cref{subsec:asym_maximizers} that explicit measures
maximize $\mathcal J_\tau$. \Cref{lem:variational} is a
sufficient condition for a maximizer in terms of
$U^\rho$, and \Cref{lem:potential} gives the properties
of $U^\rho$ used to check this condition. Both are
standard, and we prove them in \Cref{app:potential}.

\begin{lemma}
	\label{lem:variational}
	Let $\Sigma\subset[0,\infty)$ be compact, $\tau\ge0$, and let $\rho\in\mathcal P(\Sigma)$ have finite energy. Suppose that for some $\ell\in\mathbb R$ the function $\Psi\coloneqq2U^\rho+\tau\log t$ satisfies $\Psi\le\ell$ on $\Sigma$ and $\Psi=\ell$ $\rho$-almost everywhere. Then $\tau\int\log t\ssp\rho(dt)$ is finite, and every $\nu\in\mathcal P(\Sigma)$ with $\mathcal J_\tau(\nu)>-\infty$ satisfies
	\begin{equation}
		\label{eq:variational}
		\mathcal J_\tau(\nu)\le\mathcal J_\tau(\rho)+\iint\log|s-t|\ssp(\nu-\rho)(ds)(\nu-\rho)(dt)\le\mathcal J_\tau(\rho)=\frac{\ell}2+\frac\tau2\int\log t\ssp\rho(dt).
	\end{equation}
	In particular, $\rho$ maximizes $\mathcal J_\tau$ on $\mathcal P(\Sigma)$.
\end{lemma}

\begin{lemma}
	\label{lem:potential}
	Let $\rho$ be a finite positive measure on $\mathbb R$ with compact support and with a density $g\in L^p(\mathbb R)$ for some $p>1$. Then:
	\begin{enumerate}[(i)]
		\item $\rho$ has finite energy;
		\item the potential $U^\rho(z)\coloneqq\int\log|z-s|\ssp\rho(ds)$, extended to $z\in\mathbb C$, is continuous on $\mathbb C$, and $\partial_uU^\rho(z)=\operatorname{Re}G^\rho(z)$ for $z=u+\mathrm iy\notin\mathbb R$;
		\item if the restriction of $G^\rho$ to $\mathbb C_+\coloneqq\{\operatorname{Im}z>0\}$ extends continuously to $\mathbb C_+\cup I$ for an open interval $I\subset\mathbb R$, with boundary values $G^\rho_+(t)\coloneqq\lim_{y\downarrow0}G^\rho(t+\mathrm iy)$, then $U^\rho$ is continuously differentiable on $I$ with $(U^\rho)'=\operatorname{Re}G^\rho_+$.
	\end{enumerate}
\end{lemma}

In \Cref{subsec:asym_maximizers}, we check the hypothesis
of \Cref{lem:variational} for explicit measures $\rho$
whose Stieltjes transforms $G^\rho$ are known in closed
form, by differentiating the potential $U^\rho$.
Formally, $(U^\rho)'(t)$ is the principal value integral
$\mathrm{p.v.}\int\frac{\rho(ds)}{t-s}$, which is the
real part of the boundary value of $G^\rho$ from the
upper half-plane $\mathbb C_+$. So
$\Psi=2U^\rho+\tau\log t$ is constant on an interval
where this real part equals $-\tau/(2t)$. Part~(iii) of
\Cref{lem:potential} makes this rigorous without
principal values, by letting $z\in\mathbb C_+$ tend to
the real axis. Parts~(i) and~(ii) provide the finite
energy required in \Cref{lem:variational} and the
continuity of $U^\rho$ on $\mathbb R$, which carries the
constancy of $\Psi$ from an open interval to its closure.
The lemma assumes only a density in $L^p$ for some $p>1$,
since the densities in question are unbounded: they
behave like $|t-a|^{-1/2}$ at an endpoint $a$ of the
support, so they lie in $L^p$ only for $p<2$.

\subsection{Explicit maximizers}
\label{subsec:asym_maximizers}

In this subsection, we find the maximizers of
$\mathcal J_\tau$ explicitly. \Cref{rmk:eq} states the
formulas, and \Cref{lem:explicit} proves that they
satisfy the condition of \Cref{lem:variational}, with the
help of the integrals computed in \Cref{lem:arcsine}.

\begin{remark}[Equilibrium measures]
	\label{rmk:eq}
	Let $\tau\ge0$ play the role of $n/k$, so that
	$\kk=1/(1+\tau)$ plays the role of $k/N$, and let
	$\uptau_c\coloneqq\max(\sqrt\xx,1/\sqrt\xx)-1=1/\updelta-1$,
	so that the threshold $\kk=\updelta$ corresponds to
	$\tau=\uptau_c$. The leading asymptotics of the
	expectations in \eqref{eq:heine} are expressed through
	the supremum $\mathcal E_{\xx}(\tau)$ \eqref{eq:Ex} of
	$\mathcal J_\tau$ from \eqref{eq:J} on
	$\mathcal P([\uplambda_-,\uplambda_+])$, and this
	supremum is attained at the following measure
	$\rho_\tau$. For $\kk\ge\updelta$, that is
	$\tau\le\uptau_c$,
	\begin{equation}
		\label{eq:rho_hard}
		\rho_\tau(dt)=\frac{1+\frac \tau2-\frac{\tau\ssp|1-\xx|}{2t}}{\pi\sqrt{(t-\uplambda_-)(\uplambda_+-t)}}\ssp dt,\qquad \uplambda_-<t<\uplambda_+.
	\end{equation}
	For $\kk\le\updelta$, that is $\tau\ge\uptau_c$,
	\begin{equation}
		\label{eq:rho_soft}
		\rho_\tau(dt)=\frac{\tau+2}{2\pi t}\sqrt{\frac{t-\uplambda_\tau}{\uplambda_+-t}}\ssp dt,\qquad \uplambda_\tau<t<\uplambda_+,\qquad \uplambda_\tau\coloneqq\uplambda_+\Bigl(\frac \tau{\tau+2}\Bigr)^2\ge\uplambda_-.
	\end{equation}
	\Cref{lem:explicit} below proves that $\rho_\tau$
	maximizes $\mathcal J_\tau$, and \Cref{lem:laplace}
	expresses the leading asymptotics through
	$\mathcal E_{\xx}(\tau)$.
\end{remark}

The Stieltjes transforms in
\Cref{lem:arcsine,lem:explicit} below, and their boundary
values on the real line, are expressed through the
following square roots. For $u<\uplambda_+$ let
$S_u(z)\coloneqq\sqrt{(z-u)/(z-\uplambda_+)}$ with the
principal branch of the square root. Since
$(z-u)/(z-\uplambda_+)\in(-\infty,0]$ exactly for
$z\in[u,\uplambda_+)$, the function $S_u$ is analytic on
$\mathbb C\setminus[u,\uplambda_+]$, with
$S_u(\bar z)=\overline{S_u(z)}$, $S_u(z)\to1$ as
$z\to\infty$, and $S_u(t)=\sqrt{(u-t)/(\uplambda_+-t)}>0$
for $t<u$. For $z\in\mathbb C_+$ we have
$\operatorname{Im}\frac{z-u}{z-\uplambda_+}=\frac{(u-\uplambda_+)\operatorname{Im}z}{|z-\uplambda_+|^2}<0$, so $S_u(t+\mathrm iy)\to-\mathrm i\sqrt{(t-u)/(\uplambda_+-t)}$ as $y\downarrow0$ for $t\in(u,\uplambda_+)$, and $S_u(z)\to0$ as $z\to u$. Thus the restriction of $S_u$ to $\mathbb C_+$ extends continuously to $\mathbb C_+\cup(-\infty,\uplambda_+)$. The function $(z-\uplambda_+)S_{\uplambda_-}(z)$ is the branch of $\sqrt{(z-\uplambda_-)(z-\uplambda_+)}$ which is asymptotic to $z$ at infinity, as in the proof of \Cref{lem:measure}.

\begin{lemma}
	\label{lem:arcsine}
	Let $\omega(dt)\coloneqq\frac{dt}{\pi\sqrt{(t-\uplambda_-)(\uplambda_+-t)}}$ on $(\uplambda_-,\uplambda_+)$. Then $\omega$ is the image of the uniform distribution of $\theta\in[0,\pi]$ under $t=|1+\sqrt\xx\ssp e^{\mathrm i\theta}|^2=1+\xx+2\sqrt\xx\cos\theta$, in particular a probability measure, and
	\begin{gather*}
		G^\omega(z)=\frac{1}{(z-\uplambda_+)S_{\uplambda_-}(z)},\quad z\notin[\uplambda_-,\uplambda_+],\\
		U^\omega(t)=\frac12\log\xx,\quad t\in[\uplambda_-,\uplambda_+],\qquad\int\log t\ssp\omega(dt)=\log \XX_+.
	\end{gather*}
	For $\xx\ne1$, we have $|1-\xx|=\sqrt{\uplambda_-\uplambda_+}$ and
	\begin{equation}
		\label{eq:arcsine_ints}
		\int\frac{\omega(dt)}t=\frac1{|1-\xx|},\qquad\int\frac{\log t}{t}\ssp\omega(dt)=\frac{2\log|1-\xx|-\log \XX_+}{|1-\xx|}.
	\end{equation}
\end{lemma}

The proof of \Cref{lem:arcsine}, a classical computation,
is in \Cref{app:potential}.

\begin{lemma}
	\label{lem:explicit}
	Let $\tau\ge0$, and let $\rho_\tau$ be given by \eqref{eq:rho_hard} if $\xx\ne1$ and $\tau\le\uptau_c$, and by \eqref{eq:rho_soft} if $\tau\ge\uptau_c$ (for all $\tau\ge0$ if $\xx=1$). At $\tau=\uptau_c$, the two formulas agree. Then $\rho_\tau$ is a probability measure with support $[\uplambda_-,\uplambda_+]$, respectively $[\uplambda_\tau,\uplambda_+]$, whose density is bounded by a constant multiple of $((t-\uplambda_-)(\uplambda_+-t))^{-1/2}$, and
	\begin{align}
		\label{eq:G_hard}
		G^{\rho_\tau}(z)&=-\frac{\tau}{2z}+\frac{(\tau+2)\ssp z-\tau|1-\xx|}{2z\ssp(z-\uplambda_+)S_{\uplambda_-}(z)},&&\xx\ne1,\ \tau\le\uptau_c,\\
		\label{eq:G_soft}
		G^{\rho_\tau}(z)&=-\frac{\tau}{2z}+\frac{\tau+2}{2z}\ssp S_{\uplambda_\tau}(z),&&\tau\ge\uptau_c,
	\end{align}
	for $z\notin\operatorname{supp}\rho_\tau$. Unless $\xx=1$ and $\tau=0$, the point $z=0$ lies outside $\operatorname{supp}\rho_\tau$, and the singularity of \eqref{eq:G_hard} and \eqref{eq:G_soft} there is removable. The function $\Psi_\tau\coloneqq2U^{\rho_\tau}+\tau\log t$ is constant on $\operatorname{supp}\rho_\tau$, say equal to $\ell_\tau$, and in the second case $\Psi_\tau<\ell_\tau$ on $(0,\uplambda_\tau)$. Consequently, $\rho_\tau$ maximizes $\mathcal J_\tau$ on $\mathcal P([\uplambda_-,\uplambda_+])$, in the second case also on $\mathcal P([0,\uplambda_+])$, and $\mathcal E_{\xx}(\tau)=\mathcal J_\tau(\rho_\tau)$.
\end{lemma}
\begin{proof}
	Since
	$\sqrt{\uplambda_+}-\sqrt{\uplambda_-}=2\min(1,\sqrt\xx)$ and
	$\sqrt{\uplambda_-}=|1-\sqrt\xx|$, we have
	\begin{equation*}
		\frac{2\sqrt{\uplambda_-}}{\sqrt{\uplambda_+}-\sqrt{\uplambda_-}}=\frac{|1-\sqrt\xx|}{\min(1,\sqrt\xx)}=\uptau_c.
	\end{equation*}
	Hence $\uplambda_\tau\ge\uplambda_-$, that is
	$\frac\tau{\tau+2}\ge\sqrt{\uplambda_-/\uplambda_+}$,
	holds exactly for $\tau\ge\uptau_c$, with equality at
	$\tau=\uptau_c$. There the two formulas agree: the
	displayed formula for $\uptau_c$ and
	$|1-\xx|=\sqrt{\uplambda_-\uplambda_+}$ give
	$\uptau_c|1-\xx|=(\uptau_c+2)\ssp\uplambda_-$, and hence
	$1+\frac{\uptau_c}2-\frac{\uptau_c|1-\xx|}{2t}=\frac{(\uptau_c+2)(t-\uplambda_-)}{2t}$.

	\emph{First case.} Let $\xx\ne1$ and $0\le\tau\le\uptau_c$,
	and let $\omega_1(dt)\coloneqq t^{-1}\omega(dt)$, so that
	$\rho_\tau=(1+\frac\tau2)\ssp\omega-\frac{\tau|1-\xx|}2\ssp\omega_1$ has mass $1$ by \eqref{eq:arcsine_ints}. Its density is nonnegative and at most $1+\frac\tau2$ times that of $\omega$, because the numerator $1+\frac\tau2-\frac{\tau|1-\xx|}{2t}$ is at most $1+\frac\tau2$, increases in $t$, and equals $1+\frac\tau2-\frac\tau2\sqrt{\uplambda_+/\uplambda_-}\ge0$ at $t=\uplambda_-$, by the displayed formula for $\uptau_c$. Hence the density of $\rho_\tau$ lies in $L^p$ for $1<p<2$, and $\rho_\tau$ has finite energy by \Cref{lem:potential}. Partial fractions, $\frac1{s(z-s)}=\frac1z\bigl(\frac1s+\frac1{z-s}\bigr)$, give $G^{\omega_1}(z)=\frac1z\bigl(\frac1{|1-\xx|}+G^\omega(z)\bigr)$, and \eqref{eq:G_hard} follows from \Cref{lem:arcsine}. The singularity at $0$ is removable since $G^\omega(0)=-1/(\uplambda_+\ssp S_{\uplambda_-}(0))=-1/\sqrt{\uplambda_-\uplambda_+}=-1/|1-\xx|$. By the boundary values of $S_{\uplambda_-}$, for $t\in(\uplambda_-,\uplambda_+)$ we have $G^\omega(t+\mathrm iy)\to-\mathrm i/\sqrt{(t-\uplambda_-)(\uplambda_+-t)}$ as $y\downarrow0$, a purely imaginary limit. So the restriction of $G^{\rho_\tau}$ to $\mathbb C_+$ extends continuously to $\mathbb C_+\cup(\uplambda_-,\uplambda_+)$, with $\operatorname{Re}G^{\rho_\tau}_+(t)=-\frac{\tau|1-\xx|}2\cdot\frac1{|1-\xx|\ssp t}=-\frac\tau{2t}$. By \Cref{lem:potential}, $\Psi_\tau$ is continuously differentiable on $(\uplambda_-,\uplambda_+)$ with $\Psi_\tau'=2\operatorname{Re}G^{\rho_\tau}_++\tau/t=0$, and $U^{\rho_\tau}$ is continuous on $\mathbb R$. So $\Psi_\tau$ is constant on $[\uplambda_-,\uplambda_+]$, and \Cref{lem:variational} with $\Sigma=[\uplambda_-,\uplambda_+]$ gives the remaining claims.

	\emph{Second case.} Let $\tau\ge\uptau_c$. If $\tau=0$,
	then $\xx=1$, $\uplambda_-=\uplambda_\tau=0$,
	$\uplambda_+=4$, $\rho_0=\omega$, and \eqref{eq:G_soft}
	reads $G^\omega(z)=S_0(z)/z=1/\sqrt{z(z-4)}$, which is
	\Cref{lem:arcsine}. Moreover, $\omega$ has finite energy
	by \Cref{lem:potential}, since its density lies in $L^p$
	for $1<p<2$, and $\Psi_0=2U^\omega$ is constant on
	$[0,4]$ by \Cref{lem:arcsine}, so \Cref{lem:variational}
	with $\Sigma=[0,4]$ applies. Let $\tau>0$ and
	$u\coloneqq\uplambda_\tau\in(0,\uplambda_+)$. The density
	of $\rho_\tau$ is nonnegative and bounded by
	$\frac{(\tau+2)\sqrt{\uplambda_+}}{2\pi u}(\uplambda_+-t)^{-1/2}$
	on $(u,\uplambda_+)$, hence by a constant multiple of
	$((t-\uplambda_-)(\uplambda_+-t))^{-1/2}$. So it lies in
	$L^p$ for $1<p<2$, and $\rho_\tau$ has finite energy by
	\Cref{lem:potential}.
	Let
	$\omega^{(u)}(dt)\coloneqq\frac{dt}{\pi\sqrt{(t-u)(\uplambda_+-t)}}$ on $(u,\uplambda_+)$. The substitution $t=\frac{u+\uplambda_+}2+\frac{\uplambda_+-u}2\cos\theta$, $\theta\in[0,\pi]$, shows that $\omega^{(u)}$ is a probability measure. With this substitution, the integral formula in the proof of \Cref{lem:arcsine} gives, as there and using $u>0$ for the second identity,
	\begin{equation*}
		G^{\omega^{(u)}}(z)=\frac1{(z-\uplambda_+)S_u(z)},\quad z\notin[u,\uplambda_+],\qquad\int\frac{\omega^{(u)}(dt)}t=\frac1{\sqrt{u\uplambda_+}}.
	\end{equation*}
	Let $\omega^{(u)}_1(dt)\coloneqq t^{-1}\omega^{(u)}(dt)$. The
	density of $\rho_\tau$ is $\frac{(\tau+2)(t-u)}{2t}$
	times that of $\omega^{(u)}$, so
	$\rho_\tau=(1+\frac\tau2)\ssp\omega^{(u)}-\frac{(\tau+2)\ssp u}2\ssp\omega^{(u)}_1$ has mass $1+\frac\tau2-\frac{\tau+2}2\sqrt{u/\uplambda_+}=1$, since $\sqrt{u/\uplambda_+}=\frac\tau{\tau+2}$. As in the first case, partial fractions give $G^{\omega^{(u)}_1}(z)=\frac1z\bigl(\frac1{\sqrt{u\uplambda_+}}+G^{\omega^{(u)}}(z)\bigr)$ for $z\notin[u,\uplambda_+]\cup\{0\}$, and hence
	\begin{equation*}
		G^{\rho_\tau}(z)=-\frac{\tau}{2z}+\frac{\tau+2}2\Bigl(1-\frac uz\Bigr)G^{\omega^{(u)}}(z)=-\frac{\tau}{2z}+\frac{(\tau+2)(z-u)}{2z\ssp(z-\uplambda_+)S_u(z)}=-\frac{\tau}{2z}+\frac{\tau+2}{2z}\ssp S_u(z),
	\end{equation*}
	which is \eqref{eq:G_soft}, as
	$S_u(z)^2=\frac{z-u}{z-\uplambda_+}$. The singularity at
	$0$ is removable since
	$S_u(0)=\frac\tau{\tau+2}$. By the boundary values of
	$S_u$, the restriction of $G^{\rho_\tau}$ to
	$\mathbb C_+$ extends continuously to
	$\mathbb C_+\cup(-\infty,\uplambda_+)$, with
	$\operatorname{Re}G^{\rho_\tau}_+(t)=-\frac\tau{2t}$ for
	$t\in(u,\uplambda_+)$ and
	$G^{\rho_\tau}_+(t)=G^{\rho_\tau}(t)$ for $t<u$. By
	\Cref{lem:potential}, $\Psi_\tau$ is continuously
	differentiable on $(0,\uplambda_+)$, with $\Psi_\tau'=0$ on
	$(u,\uplambda_+)$ and
	\begin{equation}
		\label{eq:psi_gap}
		\Psi_\tau'(t)=2G^{\rho_\tau}(t)+\frac\tau t=\frac{\tau+2}{t}\sqrt{\frac{u-t}{\uplambda_+-t}}>0,\qquad0<t<u.
	\end{equation}
	Hence, by the continuity of $U^{\rho_\tau}$, $\Psi_\tau$
	is constant on $[u,\uplambda_+]$ and smaller on $(0,u)$,
	while $\Psi_\tau(0)=-\infty$. Since
	$\uplambda_\tau\ge\uplambda_-$, the support
	$[u,\uplambda_+]$ of $\rho_\tau$ lies in
	$[\uplambda_-,\uplambda_+]$. So \Cref{lem:variational}
	applies with $\Sigma=[0,\uplambda_+]$ and with
	$\Sigma=[\uplambda_-,\uplambda_+]$, and gives the
	remaining claims.
\end{proof}

\subsection{Laplace principle and computation of\texorpdfstring{$\mathcal E_{\xx}$}{E}}
\label{subsec:asym_laplace}

In this subsection, we prove in \Cref{lem:laplace} the
Laplace principle for the integrals \eqref{eq:Z} below,
and we compute $\mathcal E_{\xx}(\tau)$ in closed form in
\Cref{lem:energy}. Then \Cref{lem:transition} proves the
regularity of $h_{\xx}$ claimed in
\Cref{thm:asymptotics}.

For integers $r\ge0$ (below, $r=n-1$) let
\begin{equation}
	\label{eq:Z}
	Z_{k,r}\coloneqq\frac1{k!}\int_{[\uplambda_-,\uplambda_+]^k}V(t)^2\prod_{i=1}^kt_i^{\ssp r}\ssp\sigma_{\xx}(dt_i)=\det\bigl[\mathcal L_{r+i+j-1}(\xx)\bigr]_{i,j=1}^k=\xx^{\binom k2}F(k,r+1,\beta),
\end{equation}
with $\sigma_{\xx}$ from \eqref{eq:sigma_x} and $V(t)$ the Vandermonde product defined before \Cref{cor:heine}.
The second equality is Heine's formula, as in the proof
of \Cref{cor:heine}, since
$\int t^m\ssp\sigma_{\xx}(dt)=\mathcal L_{m+1}(\xx)$, and the
third one is \eqref{eq:F}.

\begin{lemma}
	\label{lem:laplace}
	Let $\tau\ge0$, and let the integers $r_k\ge0$ satisfy $r_k/k\to\tau$ as $k\to\infty$. Then $k^{-2}\log Z_{k,r_k}\to\mathcal E_{\xx}(\tau)$.
\end{lemma}
\begin{proof}
	\emph{Upper bound.} For $L>0$ and
	$0<\varepsilon<\uplambda_+$ let
	$K_L(s,t)\coloneqq\max(\log|s-t|,-L)$ and
	$g_\varepsilon(t)\coloneqq\log\max(t,\varepsilon)$, which
	are continuous functions on $[\uplambda_-,\uplambda_+]^2$ and
	on $[\uplambda_-,\uplambda_+]$, respectively. For
	$\vartheta\ge0$ let
	$\Phi^{\vartheta}_{L,\varepsilon}(\rho)\coloneqq\iint K_L\ssp d\rho\ssp d\rho+\vartheta\int g_\varepsilon\ssp d\rho$, a continuous function on the compact space $\mathcal P([\uplambda_-,\uplambda_+])$. For $t\in[\uplambda_-,\uplambda_+]^k$ let $\rho^{(t)}$ be its empirical measure, the average of the unit point masses at $t_1,\ldots,t_k$. Since $K_L(t_i,t_i)=-L$ and $r\ge0$, we have
	\begin{equation*}
		\sum_{i\ne j}\log|t_i-t_j|\le\sum_{i\ne j}K_L(t_i,t_j)=k^2\iint K_L\ssp d\rho^{(t)}d\rho^{(t)}+kL,\qquad r\sum_i\log t_i\le kr\int g_\varepsilon\ssp d\rho^{(t)}.
	\end{equation*}
	Hence the integrand of \eqref{eq:Z} is at most
	$\exp\bigl(k^2\Phi^{r/k}_{L,\varepsilon}(\rho^{(t)})+kL\bigr)$. As $k!\ge1$, $\sigma_{\xx}$ is a probability measure, and $|g_\varepsilon|\le\max(|\log\varepsilon|,\log\uplambda_+)$, we get
	\begin{equation*}
		\frac1{k^2}\log Z_{k,r}\le\frac Lk+\sup_{\rho}\Phi^{r/k}_{L,\varepsilon}(\rho)\le\frac Lk+\sup_\rho\Phi^{\tau}_{L,\varepsilon}(\rho)+\Bigl|\frac rk-\tau\Bigr|\max(|\log\varepsilon|,\log\uplambda_+).
	\end{equation*}
	Therefore
	$\limsup_kk^{-2}\log Z_{k,r_k}\le\Phi^*_j\coloneqq\sup_\rho\Phi^\tau_{j,1/j}(\rho)$ for every integer $j>1/\uplambda_+$. As $j\to\infty$, $\Phi^\tau_{j,1/j}(\rho)$ decreases to $\mathcal J_\tau(\rho)$ for every $\rho$, by monotone convergence. If $c<\inf_j\Phi^*_j$, then the closed sets $\{\rho\colon\Phi^\tau_{j,1/j}(\rho)\ge c\}$ are nonempty and decrease in $j$. By compactness, they have a common point $\rho$, and $\mathcal J_\tau(\rho)=\lim_j\Phi^\tau_{j,1/j}(\rho)\ge c$. Hence $\inf_j\Phi^*_j\le\mathcal E_{\xx}(\tau)$, which proves $\limsup_kk^{-2}\log Z_{k,r_k}\le\mathcal E_{\xx}(\tau)$.

	\emph{Lower bound.} Call
	$\nu\in\mathcal P([\uplambda_-,\uplambda_+])$ admissible if
	$\nu=f\sigma_{\xx}$ with $f$ bounded and
	$\operatorname{supp}\nu\subset[a',b']\subset(\uplambda_-,\uplambda_+)$ for some $a'>0$. Restricting the integral in \eqref{eq:Z} to $\{f>0\}^k$, where $\sigma_{\xx}(dt)=f(t)^{-1}\nu(dt)$, and applying Jensen's inequality to the concave function $\log$ and the probability measure $\nu^{\otimes k}$, we get
	\begin{equation*}
		\log Z_{k,r}\ge-\log k!+k(k-1)\iint\log|s-t|\ssp\nu(ds)\nu(dt)+kr\int\log t\ssp\nu(dt)-k\int\log f\ssp d\nu,
	\end{equation*}
	where all integrals are finite: $\nu$ has a bounded
	density with respect to Lebesgue measure, its support
	lies in $[a',b']$, and
	$-1/e\le\int\log f\ssp d\nu=\int f\log f\ssp d\sigma_{\xx}\le\log\|f\|_\infty$. Dividing by $k^2$ and passing to the limit, we obtain $\liminf_kk^{-2}\log Z_{k,r_k}\ge\mathcal J_\tau(\nu)$ for every admissible $\nu$.

	Let $\rho_\tau$ be the measure of \Cref{lem:explicit},
	and for large $j$ let
	$A_j\coloneqq[\uplambda_-+1/j,\uplambda_+-1/j]$ and
	$\nu_j\coloneqq\rho_\tau(A_j)^{-1}\ssp\mathbf 1_{A_j}\rho_\tau$. Since the density of $\rho_\tau$ is bounded on $A_j$ and the density of $\sigma_{\xx}$ is bounded below there, $\nu_j$ is admissible. Since $\rho_\tau$ has no atoms, we have $\rho_\tau(A_j)\to1$. Moreover, $\rho_\tau$ has finite energy by \Cref{lem:potential}, since by \Cref{lem:explicit} its density is bounded by a constant multiple of $((t-\uplambda_-)(\uplambda_+-t))^{-1/2}$ and hence lies in $L^p$ for $1<p<2$. If $\tau>0$, then also $\int|\log t|\ssp\rho_\tau(dt)<\infty$, since $0\notin\operatorname{supp}\rho_\tau$ by \Cref{lem:explicit}. So dominated convergence gives $\mathcal J_\tau(\nu_j)\to\mathcal J_\tau(\rho_\tau)=\mathcal E_{\xx}(\tau)$, and hence $\liminf_kk^{-2}\log Z_{k,r_k}\ge\mathcal E_{\xx}(\tau)$.
\end{proof}

At $\beta=0$ we have $\xx=1$, and $F(k,n,0)$ is given by
Proctor's product formula, whose asymptotics yield
$\mathcal E_1(\tau)$ and hence, by a rescaling,
$\mathcal E_{\xx}(\tau)$ for $\tau\ge\uptau_c$ in
\Cref{lem:energy}.

\begin{lemma}
	\label{lem:proctor_limit}
	Let $\tau>0$, and let the integers $n_k\ge1$ satisfy $n_k/k\to\tau$ as $k\to\infty$. Then
	\begin{equation*}
		\lim_{k\to\infty}\frac1{k^2}\log F(k,n_k,0)=\int_0^{2\tau}\min\Bigl(\frac w2,\tau-\frac w2\Bigr)\log\Bigl(1+\frac2w\Bigr)dw=(1+\tau)\log4+H(\tau),
	\end{equation*}
	where $H(\tau)\coloneqq(\tau+1)^2\log(\tau+1)-\frac{\tau^2}2\log\tau-\frac{(\tau+2)^2}2\log(\tau+2)$, with $0\log0\coloneqq0$.
\end{lemma}

The proof of \Cref{lem:proctor_limit}, a Riemann-sum
estimate followed by two integrations by parts, is in
\Cref{app:elementary}.

Recall that $h_{\xx}$ is defined by \eqref{eq:h_soft} and
\eqref{eq:h_frozen}.

\begin{lemma}
	\label{lem:energy}
	For $\xx\ne1$ and $0\le\tau\le\uptau_c$,
	\begin{equation}
		\label{eq:E_hard}
		\mathcal E_{\xx}(\tau)=\frac12\log\xx+\tau\log \XX_++\frac{\tau^2}2\log\frac{\XX_+}{|1-\xx|},
	\end{equation}
	and for $\tau\ge\uptau_c$ (for all $\tau\ge0$ if $\xx=1$)
	\begin{equation}
		\label{eq:E_soft}
		\mathcal E_{\xx}(\tau)=(1+\tau)\log\uplambda_++H(\tau),
	\end{equation}
	with $H$ as in \Cref{lem:proctor_limit}. Moreover, for $0<\kk<1$ and $\tau=(1-\kk)/\kk$,
	\begin{equation}
		\label{eq:h_from_E}
		h_{\xx}(\kk)=\kk^2\Bigl(\mathcal E_{\xx}(\tau)-\frac12\log\xx\Bigr).
	\end{equation}
\end{lemma}
\begin{proof}
	By \Cref{lem:explicit} and \Cref{lem:arcsine},
	$\rho_0=\omega$ and
	$\mathcal E_{\xx}(0)=\mathcal J_0(\omega)=\int U^\omega d\omega=\frac12\log\xx$.

	Let $\xx\ne1$ and $0\le\tau\le\uptau_c$. By
	\Cref{lem:arcsine}, \eqref{eq:arcsine_ints}, and
	$\rho_\tau=(1+\frac\tau2)\ssp\omega-\frac{\tau|1-\xx|}2\ssp\omega_1$
	with $\omega_1(dt)=t^{-1}\omega(dt)$,
	\begin{equation*}
		m(\tau)\coloneqq\int\log t\ssp\rho_\tau(dt)=\Bigl(1+\frac\tau2\Bigr)\log \XX_+-\frac{\tau|1-\xx|}2\cdot\frac{2\log|1-\xx|-\log \XX_+}{|1-\xx|}=\log \XX_++\tau\log\frac{\XX_+}{|1-\xx|}.
	\end{equation*}
	For $\tau,\tau'\in[0,\uptau_c]$ we have
	$\mathcal J_{\tau'}(\rho_\tau)=\mathcal J_\tau(\rho_\tau)+(\tau'-\tau)\ssp m(\tau)$, hence $\mathcal E_{\xx}(\tau')\ge\mathcal E_{\xx}(\tau)+(\tau'-\tau)\ssp m(\tau)$ by \Cref{lem:explicit}. Exchanging the roles of $\tau$ and $\tau'$, for $\tau<\tau'$ we get
	\begin{equation*}
		m(\tau)\le\frac{\mathcal E_{\xx}(\tau')-\mathcal E_{\xx}(\tau)}{\tau'-\tau}\le m(\tau').
	\end{equation*}
	As $m$ is continuous, $\mathcal E_{\xx}$ is differentiable on
	$[0,\uptau_c]$, one-sidedly at the endpoints, with
	$\mathcal E_{\xx}'=m$. Integrating from
	$\mathcal E_{\xx}(0)=\frac12\log\xx$ gives \eqref{eq:E_hard}.

	Now let $\xx=1$, so that $\uplambda_-=0$, $\uplambda_+=4$, and
	$Z_{k,r}=F(k,r+1,0)$ by \eqref{eq:Z}. For $\tau>0$,
	\Cref{lem:laplace} with
	$r_k\coloneqq\lfloor\tau k\rfloor$ and
	\Cref{lem:proctor_limit} with $n_k\coloneqq r_k+1$ give
	$\mathcal E_1(\tau)=(1+\tau)\log4+H(\tau)$. For $\tau=0$
	both sides vanish, as $H(0)=-2\log2$.

	Let $\xx\ne1$ and $\tau\ge\uptau_c$. By \Cref{lem:explicit},
	$\mathcal E_{\xx}(\tau)=\sup_{\rho\in\mathcal P([0,\uplambda_+])}\mathcal J_\tau(\rho)$. The map $t\mapsto4t/\uplambda_+$ induces a bijection of $\mathcal P([0,\uplambda_+])$ onto $\mathcal P([0,4])$, and $\mathcal J_\tau(\rho)=\mathcal J_\tau(\tilde\rho)+(1+\tau)\log\frac{\uplambda_+}4$ for the image $\tilde\rho$ of $\rho$. Hence $\mathcal E_{\xx}(\tau)=\mathcal E_1(\tau)+(1+\tau)\log\frac{\uplambda_+}4$, which is \eqref{eq:E_soft}.

	Let $0<\kk<1$ and $\tau=(1-\kk)/\kk$, so that $1+\tau=1/\kk$,
	$2+\tau=(1+\kk)/\kk$, and $\kk\ge\updelta$ if and only if
	$\tau\le\uptau_c$. For $\xx\ne1$ and $\kk\ge\updelta$,
	\eqref{eq:E_hard} gives
	$\kk^2(\mathcal E_{\xx}(\tau)-\frac12\log\xx)=\kk(1-\kk)\log \XX_++\frac{(1-\kk)^2}2\log\frac{\XX_+}{|1-\xx|}$, which is \eqref{eq:h_frozen} because $\frac{\XX_+}{|1-\xx|}=\frac1{1-\updelta^2}$. For $\kk\le\updelta$, \eqref{eq:E_soft} gives $\kk^2(1+\tau)\log\uplambda_+=\kk\log\uplambda_+$ and
	\begin{align*}
		\kk^2H(\tau)&=-\log \kk-\frac{(1-\kk)^2}{2}\bigl(\log(1-\kk)-\log \kk\bigr)-\frac{(1+\kk)^2}{2}\bigl(\log(1+\kk)-\log \kk\bigr)\\
		&=\kk^2\log \kk-\frac{(1-\kk)^2}2\log(1-\kk)-\frac{(1+\kk)^2}2\log(1+\kk),
	\end{align*}
	so $\kk^2(\mathcal E_{\xx}(\tau)-\frac12\log\xx)$ is \eqref{eq:h_soft}.
\end{proof}

\begin{lemma}
	\label{lem:transition}
	For every $\xx>0$, the function $h_{\xx}$ is continuous on $[0,1]$ with $h_{\xx}(0)=h_{\xx}(1)=0$. Let $\xx\ne1$. Then $\mathcal E_{\xx}$ is twice continuously differentiable on $(0,\infty)$ and smooth on $(0,\infty)\setminus\{\uptau_c\}$, and $\mathcal E_{\xx}'''$ jumps at $\uptau_c$. Hence $h_{\xx}$ is $C^2$ but not $C^3$ at $\kk=\updelta$, and $h_{\xx}$ is strictly smaller than the right-hand side of \eqref{eq:h_frozen} on $(0,\updelta)$.
\end{lemma}

The proof of \Cref{lem:transition}, a direct computation
with \eqref{eq:E_hard} and \eqref{eq:E_soft}, is in
\Cref{app:elementary}.

\subsection{Proof of \texorpdfstring{\Cref{thm:asymptotics}}{asymptotics of block factors}}
\label{subsec:asym_proof}

\begin{proof}
	By \Cref{lem:transition}, $h_{\xx}$ is continuous on
	$[0,1]$ with $h_{\xx}(0)=h_{\xx}(1)=0$, and for $\xx\ne1$
	it is $C^2$ but not $C^3$ at $\kk=\updelta$. So it
	remains to prove \eqref{eq:asymptotics}. Suppose that
	\eqref{eq:asymptotics} fails. Then there are
	$\varepsilon>0$, $N_j\to\infty$, and $0\le k_j\le N_j$
	with $n_j\coloneqq N_j-k_j$ and
	$|N_j^{-2}\log F(k_j,n_j,\beta)-h_{\xx}(k_j/N_j)|\ge\varepsilon$. Passing to a subsequence, we may assume that $k_j/N_j\to \kk\in[0,1]$. For $n\ge1$, \Cref{prop:sites} gives $F(k,n,\beta)\ge1$, and \eqref{eq:heine} gives the second inequality below, since the Marchenko--Pastur law $\mu_{\xx}$ \eqref{eq:mu_x} is supported in $[0,\uplambda_+]$. As $F(k,0,\beta)=1$, we have, for all $0\le k\le N$,
	\begin{equation*}
		0\le\frac1{N^2}\log F(k,n,\beta)\le\frac{kn}{N^2}\log\uplambda_+\le\min\Bigl(\frac kN,\frac nN\Bigr)\log\uplambda_+.
	\end{equation*}
	If $\kk\in\{0,1\}$, then
	$N_j^{-2}\log F(k_j,n_j,\beta)\to0=h_{\xx}(\kk)$, while
	$h_{\xx}(k_j/N_j)\to h_{\xx}(\kk)$ by the continuity of $h_{\xx}$, a contradiction.
	If $\kk\in(0,1)$, then $k_j\to\infty$, $n_j\to\infty$,
	and $r_j\coloneqq n_j-1$ satisfies
	$r_j/k_j\to\tau\coloneqq(1-\kk)/\kk$. Passing to a
	further subsequence, we may assume that $k_1<k_2<\cdots$,
	so that \Cref{lem:laplace} applies along $k=k_j$ with
	$r_j$ in place of $r_k$. By \eqref{eq:Z} and
	\Cref{lem:laplace},
	\begin{equation*}
		\frac1{k_j^2}\log F(k_j,n_j,\beta)=\frac1{k_j^2}\log Z_{k_j,r_j}-\frac1{k_j^2}\binom{k_j}2\log\xx\to\mathcal E_{\xx}(\tau)-\frac12\log\xx.
	\end{equation*}
	Multiplying by $(k_j/N_j)^2\to \kk^2$ and using
	\eqref{eq:h_from_E} and the continuity of $h_{\xx}$ at $\kk$,
	we see that the difference
	$N_j^{-2}\log F(k_j,n_j,\beta)-h_{\xx}(k_j/N_j)$ tends to
	$0$, a contradiction.
\end{proof}

\subsection{Saturated regime}
\label{subsec:asym_saturated}

When $n\ge1$ and $k/N$ exceeds the threshold $\updelta$ by
at least a fixed amount, the next statement shows that
$F(k,n,\beta)$ equals the upper bound
$\XX_+^{k(n-1)}(1-\updelta^2)^{-\binom n2}$ in
\eqref{eq:site_bounds} up to an exponentially small
relative error.

\begin{proposition}
	\label{prop:frozen}
	Let $\varepsilon>0$. For $n\ge1$ and $k/N\ge\updelta+\varepsilon$,
	\begin{equation}
		\label{eq:frozen_exact}
		\log F(k,n,\beta)=k(n-1)\log \XX_++\binom n2\log\frac{1}{1-\updelta^2}+O(e^{-\kappa N}),
	\end{equation}
	where $\kappa>0$ and the constant in $O(e^{-\kappa N})$ depend only on $\xx$ and $\varepsilon$. In particular, for $n\ge1$ and $k/N\ge1/\sqrt2+\varepsilon$,
	\begin{equation*}
		\log_2F(k,n,1)=\frac{N^2-k^2}{2}-\frac{N+k}{2}+O(e^{-\kappa N}),
	\end{equation*}
	which sharpens the estimate $\frac{N^2-k^2}{2}-O(N)$ of \cite[Lemma~6.19]{GrothendieckShenanigans2024}.
\end{proposition}

Dividing \eqref{eq:frozen_exact} by $N^2$ and comparing
with the branch \eqref{eq:h_frozen} of $h_{\xx}$ gives
$N^{-2}\log F(k,n,\beta)=h_{\xx}(k/N)+O(1/N)$ for
$k/N\ge\updelta+\varepsilon$, which sharpens
\Cref{thm:asymptotics} there.

The proof of \Cref{prop:frozen} does not use
\Cref{subsec:asym_energy,subsec:asym_maximizers,subsec:asym_laplace,subsec:asym_proof}.
We write $F(k,n,\beta)$ as a Toeplitz-plus-Hankel
determinant, see \eqref{eq:F_TH} below, and apply to it
an exact identity of Basor and Ehrhardt, a
Toeplitz-plus-Hankel analogue of the
Borodin--Okounkov--Geronimo--Case formula
\cite{BorodinOkounkov2000}, \cite{GeronimoCase1979}. For a function $f$ on the unit circle, let
$f_m$, $m\in\mathbb Z$, be its Fourier coefficients, and
let $\tilde f(z)\coloneqq f(1/z)$.

\begin{lemma}[{\cite[Proposition~4.1]{BasorEhrhardt2009}}]
	\label{lem:BE}
	Let $\gamma(z)=\sum_{m\ge1}\gamma_m z^m$ be holomorphic in a neighborhood of the closed unit disk, and let $\phi\coloneqq e^{\gamma+\tilde\gamma}$ and $\psi\coloneqq e^{\tilde\gamma-\gamma}$ on $|z|=1$. Then for all $k\ge0$,
	\begin{equation}
		\label{eq:BE}
		\det\bigl[\phi_{j-l}-\phi_{j+l+2}\bigr]_{j,l=0}^{k-1}
		=\exp\Bigl(-\sum_{m\ge1}\gamma_{2m}+\frac12\sum_{m\ge1}m\ssp\gamma_m^2\Bigr)
		\det(I-K_k),
		\qquad
		K_k\coloneqq\bigl[\psi_{2k+2+i+j}\bigr]_{i,j\ge0},
	\end{equation}
	where $K_k$ is a trace class operator on $\ell^2(\mathbb Z_{\ge0})$ and $\det(I-K_k)$ is its Fredholm determinant.
\end{lemma}
\begin{proof}
	Let $T(f)\coloneqq[f_{j-l}]_{j,l\ge0}$ and
	$\mathcal H(f)\coloneqq[f_{j+l+1}]_{j,l\ge0}$. The
	left-hand side of \eqref{eq:BE} is the determinant of the
	upper left $k\times k$ corner of
	$M(\phi)\coloneqq T(\phi)-\mathcal H(z^{-1}\phi)$. The
	Besov class $B^1_1$ consists of the functions $f$ with
	$\mathcal H(f)$ and $\mathcal H(\tilde f)$ trace class
	\cite[Section~3]{BasorEhrhardt2009}, and by
	\cite[Proposition~3.1]{BasorEhrhardt2009}, $M$ and $B^1_1$ form
	a compatible pair. We have $\gamma\in B^1_1$, since
	$\mathcal H(\tilde\gamma)=0$ and the entries of
	$\mathcal H(\gamma)$ decay exponentially. Hence
	\cite[Proposition~4.1]{BasorEhrhardt2009} applies to
	$a_+\coloneqq e^{\gamma}$ and
	$a\coloneqq a_+\tilde a_+=\phi$. In its notation,
	$G[\phi]=e^{(\gamma+\tilde\gamma)_0}=1$, the constant
	$\hat F[\phi]$ is the exponential in \eqref{eq:BE} by
	\cite[Proposition~3.3]{BasorEhrhardt2009}, and
	$K=-\mathcal H(z^{-1}\psi)$ by the remark following
	\cite[Proposition~4.1]{BasorEhrhardt2009}. Since
	$\mathcal H(z^{-1}\psi)=[\psi_{j+l+2}]_{j,l\ge0}$, the
	determinant $\det(I+Q_kKQ_k)$ there, with $Q_k$ the
	orthogonal projection onto the coordinates $\ge k$,
	equals $\det(I-K_k)$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:frozen}]
	Let $\mathsf{s}\coloneqq\sqrt\xx$, $r\coloneqq n-1\ge0$, and
	$\phi(z)\coloneqq(1+\mathsf{s}z)^r(1+\mathsf{s}/z)^r$. We first show that
	for all $\xx>0$,
	\begin{equation}
		\label{eq:F_TH}
		F(k,n,\beta)=\det\bigl[\phi_{j-l}-\phi_{j+l+2}\bigr]_{j,l=0}^{k-1}.
	\end{equation}
	This is a case of the Toeplitz-plus-Hankel formula for
	averages over $\mathrm{USp}(2k)$
	\cite{baik_rains2001algebraic} (see \Cref{rmk:usp}). We
	include a short proof. Let
	$P_j(2\cos\theta)\coloneqq\frac{\sin((j+1)\theta)}{\sin\theta}$ be the Chebyshev polynomials of the second kind. The map $\theta\mapsto t=|1+\mathsf{s}\ssp e^{\mathrm{i}\theta}|^2=1+\xx+2\mathsf{s}\cos\theta$ takes $\frac2\pi\sin^2\theta\ssp d\theta$ on $[0,\pi]$ to $\sigma_{\xx}$. Hence the polynomials $p_j(t)\coloneqq P_j\bigl(\frac{t-1-\xx}{\mathsf{s}}\bigr)$ have degree $j$ and are orthonormal for $\sigma_{\xx}$. The Vandermonde determinant in $t_1,\ldots,t_k$ is a constant multiple of $\det[p_l(t_i)]_{1\le i\le k,\,0\le l\le k-1}$, so the Andr\'eief identity \cite{forrester2019meet} and orthonormality, applied to the $\sigma_{\xx}$-expectation in \eqref{eq:heine}, give $F(k,n,\beta)=\det[\int t^{r}p_jp_l\,d\sigma_{\xx}]_{j,l=0}^{k-1}$. As $t^r=\phi(e^{\mathrm{i}\theta})$ is even in $\theta$, the $(j,l)$ entry equals
	\begin{equation*}
		\frac1\pi\int_0^\pi\phi(e^{\mathrm{i}\theta})\bigl(\cos(j-l)\theta-\cos(j+l+2)\theta\bigr)\ssp d\theta=\phi_{j-l}-\phi_{j+l+2}.
	\end{equation*}

	Now let $0<\xx<1$, so that $\updelta=\mathsf{s}$ and
	$\XX_+=1$. The function
	$\gamma(z)\coloneqq r\log(1+\mathsf{s}z)$ is holomorphic
	in $|z|<1/\mathsf{s}$, a neighborhood of the closed unit
	disk, and $e^{\gamma+\tilde\gamma}=\phi$. Since
	$\gamma_m=r(-1)^{m+1}\mathsf{s}^m/m$, the exponent in
	\eqref{eq:BE} equals
	\begin{equation*}
		\frac r2\sum_{m\ge1}\frac{\xx^m}{m}+\frac{r^2}{2}\sum_{m\ge1}\frac{\xx^m}{m}=\binom n2\log\frac1{1-\xx}.
	\end{equation*}
	By \eqref{eq:F_TH} and \Cref{lem:BE},
	\begin{equation}
		\label{eq:fredholm}
		(1-\xx)^{\binom n2}F(k,n,\beta)=\det(I-K_k),\qquad
		K_k=\bigl[\psi_{2k+2+i+j}\bigr]_{i,j\ge0},\qquad
		\psi(z)=\Bigl(\frac{1+\mathsf{s}/z}{1+\mathsf{s}z}\Bigr)^{r}.
	\end{equation}

	We bound the trace norm $\|K_k\|_1$. The function $\psi$
	is holomorphic in $0<|z|<1/\mathsf{s}$, so the $\psi_l$ are its
	Laurent coefficients in this punctured disk. Fix
	$1<R<1/\mathsf{s}$. For $z=Re^{\mathrm{i}\theta}$ we have
	\begin{equation*}
		\Bigl|\frac{1+\mathsf{s}/z}{1+\mathsf{s}z}\Bigr|^2=\frac{1+\mathsf{s}^2R^{-2}+2\mathsf{s}R^{-1}\cos\theta}{1+\mathsf{s}^2R^2+2\mathsf{s}R\cos\theta}
	\end{equation*}
	and the right-hand side is a decreasing function of
	$\cos\theta$, since
	$R^{-1}(1+\mathsf{s}^2R^2)-R(1+\mathsf{s}^2R^{-2})=(1-\mathsf{s}^2)(R^{-1}-R)<0$.
	Hence
	$\max_{|z|=R}|\psi(z)|=|\psi(-R)|=\Lambda_R^{\ssp r}$ with
	$\Lambda_R\coloneqq\frac{1-\mathsf{s}/R}{1-\mathsf{s}R}>1$, and Cauchy's
	estimate gives $|\psi_l|\le R^{-l}\Lambda_R^{\ssp r}$ for
	$l\ge0$. The trace norm of a matrix is at most the sum of
	the absolute values of its entries, so
	\begin{equation*}
		\|K_k\|_1\le\sum_{i,j\ge0}|\psi_{2k+2+i+j}|\le\frac{R^{-2k-2}\Lambda_R^{\ssp r}}{(1-R^{-1})^2}\le\frac{R^{-2k}\Lambda_R^{\ssp n}}{(1-R^{-1})^2}.
	\end{equation*}
	With $u\coloneqq\mathsf{s}R<1$,
	\begin{equation*}
		\log\Lambda_R=\int_0^{\log R}\Bigl(\frac{\mathsf{s}e^{-v}}{1-\mathsf{s}e^{-v}}+\frac{\mathsf{s}e^{v}}{1-\mathsf{s}e^{v}}\Bigr)dv\le\frac{2u}{1-u}\log R,
	\end{equation*}
	hence
	$\log\bigl(R^{-2k}\Lambda_R^{\ssp n}\bigr)\le\frac{2(uN-k)}{1-u}\log R$. Take $u=\mathsf{s}+\frac\varepsilon2$, that is, $R=1+\frac{\varepsilon}{2\mathsf{s}}$. Then $u<1$, since $\mathsf{s}+\varepsilon\le k/N<1$, and $uN-k\le-\frac\varepsilon2N$. As $0<1-u<1$, we get
	\begin{equation}
		\label{eq:K_bound}
		\|K_k\|_1\le C_1e^{-\kappa N},\qquad
		C_1\coloneqq\Bigl(1+\frac{2\mathsf{s}}{\varepsilon}\Bigr)^2,\qquad
		\kappa\coloneqq\varepsilon\log\Bigl(1+\frac{\varepsilon}{2\mathsf{s}}\Bigr).
	\end{equation}

	The operator $K_k$ is real symmetric, so its eigenvalues
	$\zeta_i$ are real, $\sum_i|\zeta_i|=\|K_k\|_1$, and
	$\det(I-K_k)=\prod_i(1-\zeta_i)$. Let
	$N\ge N_0\coloneqq\kappa^{-1}\log(2C_1)$, so that
	$\|K_k\|_1\le\frac12$. Then
	$|\log(1-\zeta_i)|\le2|\zeta_i|$ for all $i$, and by
	\eqref{eq:fredholm} and \eqref{eq:K_bound},
	\begin{equation*}
		\Bigl|\log F(k,n,\beta)-\binom n2\log\frac1{1-\xx}\Bigr|=\bigl|\log\det(I-K_k)\bigr|\le2\|K_k\|_1\le2C_1e^{-\kappa N}.
	\end{equation*}
	For $N<N_0$, the left-hand side is at most
	$\binom{N_0}{2}\log\frac1{1-\xx}$ by
	\eqref{eq:site_bounds}, while
	$e^{-\kappa N}>e^{-\kappa N_0}$. This proves
	\eqref{eq:frozen_exact} for $0<\xx<1$, with constants
	depending only on $\xx$ and $\varepsilon$.

	If $\xx=1$, then $\updelta=1$ and there is nothing to
	prove. If $\xx>1$, let $\beta'\coloneqq-\beta/(1+\beta)$,
	so that $1+\beta'=1/\xx$. By \Cref{prop:exact},
	$\log F(k,n,\beta)=k(n-1)\log\xx+\log F(k,n,\beta')$.
	Since $\updelta$ is invariant under $\xx\mapsto1/\xx$,
	the case $0<\xx<1$ applies to $F(k,n,\beta')$, with
	constants depending only on $1/\xx$ and $\varepsilon$.
	Adding $k(n-1)\log\xx$ to the resulting expansion of
	$\log F(k,n,\beta')$ gives \eqref{eq:frozen_exact},
	because $\XX_+=\xx$ and $1-\updelta^2=1-1/\xx$.

	Finally, for $\beta=1$ we have $\xx=2$, $\updelta=1/\sqrt2$,
	$\XX_+=2$, and $1-\updelta^2=\frac12$, so
	\eqref{eq:frozen_exact} reads
	$\log_2F(k,n,1)=k(n-1)+\binom n2+O(e^{-\kappa N})$. Since
	$n=N-k$, we have
	$k(n-1)+\binom n2=\frac{N^2-k^2}{2}-\frac{N+k}{2}$.
\end{proof}

\subsection{Numerical checks}
\label{subsec:asym_numerics}

\begin{remark}
	\label{rmk:num_energy}
	We checked
	\Cref{lem:measure,lem:arcsine,lem:explicit,lem:energy} by
	numerical quadrature. The moments of $\mu_{\xx}$ of order
	at most $8$ agree with $\mathcal L_m(\xx)$ for
	$\xx\in\{\frac12,1,2\}$, and the integrals in
	\Cref{lem:arcsine} agree with the closed forms stated
	there for $\xx\in\{\frac14,\frac12,2,4\}$. For
	$\xx\in\{\frac12,2,4\}$ and values of $\tau$ on both
	sides of $\uptau_c$, and for $\xx=1$ and
	$\tau\in\{\frac12,2\}$, the measure $\rho_\tau$ has mass
	$1$, the function $\Psi_\tau$ is constant on
	$\operatorname{supp}\rho_\tau$ up to $2\cdot10^{-13}$,
	and $\mathcal J_\tau(\rho_\tau)$, computed as a double
	integral, agrees up to $3\cdot10^{-15}$ with
	\eqref{eq:E_hard} for $\tau\le\uptau_c$ and with
	\eqref{eq:E_soft} for $\tau\ge\uptau_c$. For
	$\tau>\uptau_c$, this confirms \eqref{eq:E_soft}
	independently of Proctor's formula, which enters the
	proof of \eqref{eq:E_soft} through
	\Cref{lem:proctor_limit}. Also by quadrature, the
	right-hand side of \eqref{eq:positivity} for
	$\eta=\omega-\nu$, with $\nu$ the uniform distribution on
	$[\uplambda_-,\uplambda_+]$, agrees up to $3\cdot10^{-6}$
	with the left-hand side $\frac32-\log4$, which does not
	depend on $\xx$. For
	$(\xx,\tau)\in\{(\frac12,\frac15),(1,\frac12),(2,1),(4,2)\}$,
	\eqref{eq:variational} holds for $\nu=\omega$ and for
	this uniform $\nu$, while $\mathcal J_\tau$ of their
	mixtures with $\rho_\tau$ does not exceed
	$\mathcal J_\tau(\rho_\tau)$.
\end{remark}

\begin{remark}
	\label{rmk:num_asymptotics}
	In exact arithmetic, by enumerating all pipe dreams of
	size at most $6$, we checked the claims of
	\Cref{prop:sites} about the band and
	\eqref{eq:layered_product}, and that
	\eqref{eq:pipe_dreams} and \eqref{eq:F} give the same
	$F(k,n,\beta)$. For $k\le6$ and $1\le n\le6$, we also checked the
	expansion in \Cref{rmk:usp} and \eqref{eq:F_TH}. For
	$\xx=p/q$ in lowest terms, the Hankel matrices
	$[q^m\mathcal L_m(\xx)]$, $m=n+i+j-2$, have integer
	entries, and the Desnanot--Jacobi identity gives their
	determinants recursively. In this way we computed
	$F(k,n,\beta)$ exactly, by \eqref{eq:F}, for $k+n\le160$
	and the values of $\beta$ below. The convergence in
	\Cref{thm:asymptotics} is slow, but the difference
	between $h_{\xx}(\kk)$ and
	$N^{-2}\log F(\kk N,(1-\kk)N,\beta)$ roughly halves when
	$N$ doubles. Accordingly, the extrapolation, twice the
	value at $N=160$ minus the value at $N=80$, agrees with
	$h_{\xx}(\kk)$ up to $1.5\cdot10^{-6}$:
	\begin{center}
		\begin{tabular}{cc|cccc}
			$\beta$ & $\kk$ & $N=80$ & $N=160$ & extrapolation & $h_{\xx}(\kk)$\\\hline
			$0$ & $\frac12$ & $0.146019$ & $0.148187$ & $0.150356$ & $0.150356$\\
			$1$ & $\frac12$ & $0.245240$ & $0.248590$ & $0.251940$ & $0.251939$\\
			$1$ & $\frac45$ & $0.116969$ & $0.120868$ & $0.124766$ & $0.124766$\\
			$3$ & $\frac35$ & $0.344609$ & $0.350167$ & $0.355725$ & $0.355725$\\
			$-\frac12$ & $\frac14$ & $0.106497$ & $0.107747$ & $0.108998$ & $0.108997$\\
			$-\frac12$ & $\frac34$ & $0.020578$ & $0.021119$ & $0.021661$ & $0.021661$
		\end{tabular}
	\end{center}
	Over all $0\le k\le N$, the largest deviation in
	\eqref{eq:asymptotics} also roughly halves when $N$ doubles, for
	$\beta\in\{-\frac12,0,1,3\}$ and $N=40,80,160$; for
	$\beta\in\{1,3\}$, it occurs at $n=1$, where
	$F(k,1,\beta)=1$. In the third and fourth rows of the
	table, $\kk$ exceeds $\updelta$ by about $0.1$, and the
	extrapolation agrees with $h_{\xx}(\kk)$ up to $10^{-9}$.
	For such $\kk$, by \eqref{eq:frozen_exact},
	$h_{\xx}(\kk)$ and $N^{-2}\log F(\kk N,(1-\kk)N,\beta)$
	differ by a constant multiple of $1/N$ up to an
	exponentially small error, and the extrapolation cancels
	this term. The difference
	$\log F(k,n,\beta)-k(n-1)\log\XX_+-\binom n2\log\frac1{1-\updelta^2}$
	is nonpositive for $n\ge1$ by \eqref{eq:site_bounds}, and for
	$\kk\ge\updelta+0.09$ it decays exponentially in $N$, as
	\Cref{prop:frozen} predicts:
	\begin{center}
		\begin{tabular}{ccc|cccc}
			$\beta$ & $\kk$ & $\updelta$ & $N=20$ & $N=40$ & $N=80$ & $N=160$\\\hline
			$-\frac23$ & $\frac7{10}$ & $0.577$ & $-5.3\cdot10^{-4}$ & $-3.3\cdot10^{-5}$ & $-1.2\cdot10^{-7}$ & $-1.8\cdot10^{-12}$\\
			$1$ & $\frac45$ & $0.707$ & $-1.1\cdot10^{-3}$ & $-1.8\cdot10^{-4}$ & $-3.5\cdot10^{-6}$ & $-1.4\cdot10^{-9}$\\
			$3$ & $\frac35$ & $0.500$ & $-1.7\cdot10^{-3}$ & $-2.1\cdot10^{-4}$ & $-3.3\cdot10^{-6}$ & $-9.1\cdot10^{-10}$
		\end{tabular}
	\end{center}
	The identity
	\eqref{eq:fredholm}, with the Fredholm determinant truncated
	and computed numerically, holds up to $10^{-14}$ for
	$k\le5$, $n\le6$, and $\xx\in\{\frac14,\frac12\}$.
\end{remark}

\section{Layered maxima}
\label{sec:layered}

\subsection{Idea and statement}
\label{subsec:lay_idea}

In this section, we find the growth constant $c_L(\beta)$
\eqref{eq:cL_def} of the layered maximum. A composition
$b=(b_\ell,\ldots,b_1)$ of $M$ determines the layered
permutation $w(b)\in L_M$ and the block boundaries
$M=M_0>M_1>\cdots>M_\ell=0$, where $b_i=M_{i-1}-M_i$, and
$\Upsilon_{w(b)}(\beta)$ factors as in
\eqref{eq:layered_product}. Since $b\mapsto w(b)$ is a
bijection from the compositions of $M$ onto $L_M$, the
maximum in \eqref{eq:cL_def} is over these compositions.
We call $b$ a \emph{maximizer} if it attains this
maximum. The constants $\uplambda_+$, $\XX_+$, $\updelta$
and the function $h_{\xx}$ are as in
\Cref{subsec:asym_statement}.

Optimizing the block sizes one at a time, as
\cite{MoralesPakPanova2019} did for $\beta=0$, predicts
the value of $c_L(\beta)$. Removing the rightmost block
of a layered permutation in $S_M$ leaves a layered
permutation in $S_m$ for some $m<M$. By
\eqref{eq:layered_product}, this removes the factor
$F(m,M-m,\beta)$ and does not change the factors of the
remaining blocks. Hence
$v_M\coloneqq\max_{w\in L_M}\Upsilon_w(\beta)$ satisfies
$v_0=1$ and
\begin{equation*}
	v_M=\max_{0\le m<M}v_m\ssp F(m,M-m,\beta),\qquad M\ge1.
\end{equation*}
Suppose that $\log v_m\approx\gamma m^2$ for a constant
$\gamma$. By \Cref{thm:asymptotics}, we have
$\log F(m,M-m,\beta)\approx M^2h_{\xx}(m/M)$, so the
logarithm of the right-hand side is about
$M^2\max_{\kk}\bigl(h_{\xx}(\kk)+\gamma\kk^2\bigr)$,
where $\kk=m/M$. Comparing with
$\log v_M\approx\gamma M^2$, we see that
$\gamma\ge h_{\xx}(\kk)+\gamma\kk^2$ for all $0\le\kk<1$,
and that $\gamma$ should be the smallest constant with
this property, that is,
$\gamma=\sup_{0\le\kk<1}h_{\xx}(\kk)/(1-\kk^2)$.
For $-1<\beta<1$, we show that this supremum is attained
at a unique point $\upalpha$. The optimal ratio $m/M$ is
then $\upalpha$ at every step, so the block boundaries of
the maximizers, rescaled by $M$, approach the geometric
progression $1,\upalpha,\upalpha^2,\ldots$.

In the proof, instead of inducting on $M$, we bound all
the block factors at once. By \eqref{eq:asymptotics} with
$k=M_i$ and $N=M_{i-1}$, the logarithm of the factor
$F(M_i,b_i,\beta)$ in \eqref{eq:layered_product} is
$M_{i-1}^2h_{\xx}(M_i/M_{i-1})+o(M_{i-1}^2)$. At
$\kk=M_i/M_{i-1}$, we have
$M_{i-1}^2h_{\xx}(\kk)=(M_{i-1}^2-M_i^2)\ssp h_{\xx}(\kk)/(1-\kk^2)$,
and the weights $M_{i-1}^2-M_i^2$ sum to $M^2$. Hence the
quantity $M^{-2}\log\Upsilon_{w(b)}(\beta)$ is, up to
these errors, a weighted average of the values of
$h_{\xx}(\kk)/(1-\kk^2)$ at the ratios $\kk=M_i/M_{i-1}$.
Such an average is at most the supremum of
$h_{\xx}(\kk)/(1-\kk^2)$ over $0\le\kk<1$. Block
boundaries $M_i$ that approximately form a geometric
progression with ratio $\kk$ make this average close to
$h_{\xx}(\kk)/(1-\kk^2)$.

This argument leads to \Cref{thm:layered} below, which we
prove in
\Cref{subsec:lay_scalar,subsec:lay_block,subsec:lay_proof}.
Namely, \Cref{subsec:lay_scalar} studies the function
$h_{\xx}(\kk)/(1-\kk^2)$, and \Cref{subsec:lay_block}
controls the errors above by an upper bound on
$\log F(k,n,\beta)$ in terms of this function that is
uniform in $k$ and $n$. \Cref{subsec:lay_proof} derives
from this bound the upper bound on $c_L(\beta)$, and
obtains the matching lower bound from the compositions
with block boundaries $\lfloor\kk^jM\rfloor$ for
$0<\kk<1$.

\begin{theorem}
	\label{thm:layered}
	The limit \eqref{eq:cL_def} defining $c_L(\beta)$ exists, and
	\begin{equation}
		\label{eq:c_sup}
		c_L(\beta)=\frac1{\log2}\sup_{0\le \kk<1}\frac{h_{\xx}(\kk)}{1-\kk^2}.
	\end{equation}
	\begin{enumerate}[$\bullet$]
		\item For $\beta\ge1$, $c_L(\beta)=\frac12\log_2(1+\beta)$. Moreover,
		\begin{equation*}
			\lim_{M\to\infty}\frac1{M^2}\log_2\max_{w\in S_M}\Upsilon_w(\beta)=\lim_{M\to\infty}\frac1{M^2}\log_2\sum_{w\in S_M}\Upsilon_w(\beta)=\frac12\log_2(1+\beta).
		\end{equation*}
		\item For $-1<\beta<1$, the supremum in \eqref{eq:c_sup} is attained at a unique point $\upalpha$, which is also the unique root in $(0,\updelta)$ of
		\begin{equation}
			\label{eq:alpha}
			(1+\upalpha^2)\log\uplambda_+-\upalpha\log\xx+2\upalpha\log\upalpha-(1+\upalpha)^2\log(1+\upalpha)+(1-\upalpha)^2\log(1-\upalpha)=0,
		\end{equation}
		and
		\begin{equation}
			\label{eq:c_closed}
			c_L(\beta)=\frac12\bigl[\upalpha\log_2\uplambda_+-(1+\upalpha)\log_2(1+\upalpha)-(1-\upalpha)\log_2(1-\upalpha)\bigr],
		\end{equation}
		and $c_L(\beta)>\frac12\log_2\XX_+$. If $b=b^{(M)}$ are compositions of $M$ with $M^{-2}\log_2\Upsilon_{w(b)}(\beta)\to c_L(\beta)$, for instance the maximizers, then the sets $\{M_i/M\colon0\le i\le\ell\}$ converge in the Hausdorff distance to $\{\upalpha^j\colon j\ge0\}\cup\{0\}$.
		\item $c_L'(1^-)=\frac{4\sqrt2-5}{4\log2}$ and $c_L'(1^+)=\frac1{4\log2}$.
	\end{enumerate}
\end{theorem}

In \Cref{subsec:lay_large_beta}, for $\beta>1$, we find
the correction of order $M^{3/2}$ to the leading term
$\frac{M^2}2\log(1+\beta)$ of
$\log\max_{w\in L_M}\Upsilon_w(\beta)$, and show that the
block sizes of every maximizer lie within $O(M^{1/4})$ of
an arithmetic progression. In \Cref{subsec:lay_numerics},
we collect numerical checks of \Cref{thm:layered} and
\Cref{prop:large_beta}. Finally, in
\Cref{subsec:lay_nonlayered}, we show that for all
$\beta$ in an explicit interval containing $0$, no
layered permutation maximizes $\Upsilon_w(\beta)$ over
$S_{17}$.

\subsection{Single-variable problem}
\label{subsec:lay_scalar}

We now study the function under the supremum in
\eqref{eq:c_sup}. Let
$\bar h_{\xx}(\kk)\coloneqq h_{\xx}(\kk)/(1-\kk^2)$ for
$0\le \kk<1$ and
$\bar h_{\xx}(1)\coloneqq\frac12\log \XX_+$. By
\Cref{lem:scalar}(i) below, this makes $\bar h_{\xx}$
continuous on $[0,1]$. Let also
\begin{equation*}
	\mathrm D_{\xx}(\kk)\coloneqq(1+\kk^2)\log\uplambda_+-\kk\log\xx+2\kk\log \kk-(1+\kk)^2\log(1+\kk)+(1-\kk)^2\log(1-\kk),\qquad0<\kk<1,
\end{equation*}
the left-hand side of \eqref{eq:alpha} with $\kk$ in
place of $\upalpha$.

\begin{lemma}
	\label{lem:scalar}
	\begin{enumerate}[(i)]
		\item The function $(\xx,\kk)\mapsto\bar h_{\xx}(\kk)$ is continuous on $(0,\infty)\times[0,1]$, and $\bar h_{\xx}\ge0$.
		\item For $\xx\ne1$ and $\updelta\le \kk<1$, $\bar h_{\xx}(\kk)=\frac12\log \XX_+-\frac{1-\kk}{2(1+\kk)}\log|\beta|$.
		\item For $0<\kk<\updelta$, $\bar h_{\xx}'(\kk)=\mathrm D_{\xx}(\kk)/(1-\kk^2)^2$.
		\item Let $|\beta|<1$. Then $\mathrm D_{\xx}$ has a unique zero $\upalpha\in(0,\updelta)$, with $\mathrm D_{\xx}>0$ on $(0,\upalpha)$ and $\mathrm D_{\xx}<0$ on $(\upalpha,\updelta)$. Moreover, $\bar h_{\xx}$ is strictly increasing on $[0,\upalpha]$ and strictly decreasing on $[\upalpha,1]$, and $\bar h_{\xx}(\upalpha)/\log2$ equals the right-hand side of \eqref{eq:c_closed}.
		\item $\bar h_2(\kk)<\frac12\log2$ for $0\le \kk<\frac1{\sqrt2}$, and $\bar h_2(\kk)=\frac12\log2$ for $\frac1{\sqrt2}\le \kk\le1$.
	\end{enumerate}
\end{lemma}

The proof of \Cref{lem:scalar}, which uses only
elementary calculus, is in \Cref{app:elementary}.

\subsection{A uniform upper bound on block factors}
\label{subsec:lay_block}

The goal of this subsection is \Cref{lem:block}, an upper
bound on $\log F(k,n,\beta)$ in terms of $\bar h_{\xx}$
that is uniform in $k$ and $n$. It gives the upper bound
in \eqref{eq:c_sup}. At $\beta=0$, where
\eqref{eq:site_bounds} does not apply, its proof instead
uses the upper bound on $F(k,n,0)$ from
\cite{MoralesPakPanova2019}.

\begin{lemma}
	\label{lem:block}
	For fixed $\xx>0$ and every $\varepsilon>0$ there is $B_\varepsilon<\infty$ such that for all $k\ge0$ and $n\ge1$,
	\begin{equation}
		\label{eq:block_bound}
		\log F(k,n,\beta)\le\Bigl(\bar h_{\xx}\Bigl(\frac{k}{k+n}\Bigr)+\varepsilon\Bigr)\bigl((k+n)^2-k^2\bigr)+B_\varepsilon\ssp n.
	\end{equation}
\end{lemma}
\begin{proof}
	Write $N\coloneqq k+n$ and $\kk\coloneqq k/N$, so that
	$N^2-k^2=n(2k+n)=N^2(1-\kk^2)$. Since $n\ge1$, we have
	$\kk<1$, so $N^2h_{\xx}(\kk)=\bar h_{\xx}(\kk)(N^2-k^2)$,
	and \eqref{eq:block_bound} with any $B_\varepsilon\ge0$
	follows from $\log F(k,n,\beta)\le N^2h_{\xx}(\kk)$. We
	show this inequality for $\xx=1$, and for $\xx\ne1$ and
	$\kk\ge\updelta$.

	If $\xx=1$, then $\log F(k,n,0)\le N^2h_1(\kk)$ is
	\cite[Lemma~3.2]{MoralesPakPanova2019}, where $F(k,n,0)$
	is denoted by $F(k,n)$ and $h_1$ by $f$.

	Let $\xx\ne1$, so that $\updelta<1$. In terms of $\XX_+$
	and $\updelta$, both upper bounds in
	\eqref{eq:site_bounds} read
	$F(k,n,\beta)\le\XX_+^{k(n-1)}(1-\updelta^2)^{-\binom n2}$. If $\kk\ge\updelta$, this bound and \eqref{eq:h_frozen} give
	\begin{equation*}
		\log F(k,n,\beta)\le k(n-1)\log\XX_+-\binom n2\log(1-\updelta^2)\le kn\log\XX_+-\frac{n^2}{2}\log(1-\updelta^2)=N^2h_{\xx}(\kk).
	\end{equation*}

	It remains to consider $\xx\ne1$ and $\kk<\updelta$.
	Then $1-\kk^2>1-\updelta^2>0$. By the uniform convergence
	\eqref{eq:asymptotics}, there is $N_0$, independent of
	$k$ and $n$, such that
	$\log F(k,n,\beta)\le N^2h_{\xx}(\kk)+\varepsilon(1-\updelta^2)N^2\le(\bar h_{\xx}(\kk)+\varepsilon)(N^2-k^2)$ whenever $N\ge N_0$. For $N<N_0$, \eqref{eq:heine} gives $\log F(k,n,\beta)\le kn\log\uplambda_+\le N_0\ssp n\log\uplambda_+$, and since $\bar h_{\xx}\ge0$ by \Cref{lem:scalar}(i), \eqref{eq:block_bound} holds with $B_\varepsilon\coloneqq N_0\log\uplambda_+$.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:layered}}{theorem on layered maxima}}
\label{subsec:lay_proof}

\begin{proof}
	\emph{The case $\beta\ge1$.} Here $\frac{\xx}{\xx-1}\le\xx$,
	so by \eqref{eq:site_bounds},
	\begin{equation*}
		F(k,n,\beta)\le\xx^{k(n-1)+\binom n2}\le\xx^{((k+n)^2-k^2)/2},
	\end{equation*}
	and \eqref{eq:layered_product} telescopes to
	$\Upsilon_{w(b)}(\beta)\le\xx^{M^2/2}$. Summing
	\eqref{eq:pipe_dreams} over all subsets $D$ of the
	staircase gives
	\begin{equation*}
		\sum_{w\in S_M}\Upsilon_w(\beta)=\sum_{D}\beta^{|D|-\ell(\partial D)}\le(1+\beta)^{\binom M2},
	\end{equation*}
	which bounds the maximum over all of $S_M$ from above.
	For the lower bound, let $L\coloneqq\lfloor M/m\rfloor$
	and take $L$ blocks of size $m$, preceded by one block of
	size $M-Lm<m$ if $M-Lm>0$, which contributes the factor $1$. Counting
	from the left, the $s$-th block of size $m$ is preceded
	by at least $(s-1)m$ elements, so by
	\eqref{eq:site_bounds},
	\begin{equation*}
		\log\Upsilon_{w(b)}(\beta)\ge\log\xx\sum_{s=1}^{L}(s-1)m\ssp(m-1)=\frac{(m-1)\ssp m\ssp L(L-1)}{2}\log\xx,
	\end{equation*}
	which is $\frac{M^2}{2}\log\xx\ssp(1-o(1))$ for
	$1\ll m\ll M$. Since the maximum over $S_M$ lies between
	the layered maximum and the sum above, this proves the
	case $\beta\ge1$.

	\emph{Upper bound in \eqref{eq:c_sup}.} Let
	$\mathcal C\coloneqq\sup_{0\le \kk<1}\bar h_{\xx}(\kk)$, which is finite
	by \Cref{lem:scalar}(i). Fix $\varepsilon>0$ and apply
	\Cref{lem:block} to each factor of
	\eqref{eq:layered_product}, with $k=M_i$, $n=b_i$,
	$k+n=M_{i-1}$:
	\begin{equation}
		\label{eq:upsilon_upper}
		\log\Upsilon_{w(b)}(\beta)\le\sum_{i=1}^{\ell}\Bigl(\bar h_{\xx}\Bigl(\frac{M_i}{M_{i-1}}\Bigr)+\varepsilon\Bigr)\bigl(M_{i-1}^2-M_i^2\bigr)+B_\varepsilon M\le(\mathcal C+\varepsilon)M^2+B_\varepsilon M,
	\end{equation}
	since $\sum_i(M_{i-1}^2-M_i^2)=M^2$. Hence
	$\limsup_{M}M^{-2}\log\max_b\Upsilon_{w(b)}(\beta)\le\mathcal C$.

	\emph{Lower bound.} Fix $\kk\in(0,1)$ and $J\ge1$. For
	$\kk^{J-1}(1-\kk)M\ge2$ put
	$M_j\coloneqq\lfloor \kk^jM\rfloor$, $0\le j\le J$, so that
	$M_{j-1}-M_j\ge1$, and take the composition with blocks
	$b_j=M_{j-1}-M_j$, $1\le j\le J$, preceded by one block
	of size $M_J$ if $M_J>0$, which contributes the factor
	$F(0,M_J,\beta)=1$. As $M\to\infty$, $M_{j-1}\to\infty$,
	$M_{j-1}/M\to \kk^{j-1}$ and $M_j/M_{j-1}\to \kk$, so by
	\eqref{eq:asymptotics} and the continuity of $h_{\xx}$,
	$M^{-2}\log F(M_j,b_j,\beta)\to \kk^{2(j-1)}h_{\xx}(\kk)$ for
	each $j\le J$. Therefore
	\begin{equation*}
		\liminf_{M\to\infty}\frac1{M^2}\log\max_b\Upsilon_{w(b)}(\beta)\ge h_{\xx}(\kk)\sum_{j=1}^{J}\kk^{2(j-1)}\xrightarrow[J\to\infty]{}\bar h_{\xx}(\kk).
	\end{equation*}
	Taking the supremum over $\kk\in(0,1)$, which equals $\mathcal C$ by
	continuity, proves that the limit defining $c_L(\beta)$
	exists and equals $\mathcal C/\log2$.

	\emph{The case $-1<\beta<1$.} By \Cref{lem:scalar}(iv),
	$\bar h_{\xx}$ has the unique maximizer $\upalpha$ on $[0,1]$,
	the unique zero of $\mathrm D_{\xx}$ in $(0,\updelta)$, so
	$c_L(\beta)=\bar h_{\xx}(\upalpha)/\log2$ is given by
	\eqref{eq:c_closed}, and
	$c_L(\beta)>\bar h_{\xx}(1)/\log2=\frac12\log_2\XX_+$.

	\emph{Profile.} Let $b=b^{(M)}$ be as in the statement,
	$\varepsilon_M\coloneqq\mathcal C-M^{-2}\log\Upsilon_{w(b)}(\beta)\to0$, and $T_i\coloneqq M_i/M$. For $0<\rho<\upalpha$ let $\varpi(\rho)\coloneqq\mathcal C-\max\{\bar h_{\xx}(\kk)\colon \kk\in[0,1],\ |\kk-\upalpha|\ge\rho\}$, which is positive by \Cref{lem:scalar}(iv) and compactness, and call block $i$ bad if $|T_i/T_{i-1}-\upalpha|\ge\rho$ and good otherwise. Estimating the bad terms of \eqref{eq:upsilon_upper} separately, we get
	\begin{equation*}
		(\mathcal C-\varepsilon_M)M^2\le\log\Upsilon_{w(b)}(\beta)\le(\mathcal C+\varepsilon)M^2-\varpi(\rho)\sum_{i\text{ bad}}\bigl(M_{i-1}^2-M_i^2\bigr)+B_\varepsilon M,
	\end{equation*}
	so
	$\sum_{i\text{ bad}}(T_{i-1}^2-T_i^2)\le(\varepsilon+\varepsilon_M+B_\varepsilon/M)/\varpi(\rho)$. Since $\varepsilon$ is arbitrary, this sum is $o(1)$ as $M\to\infty$.

	From now on we also assume that
	$\rho\le\frac{1-\upalpha}2$. Fix $0<\eta<1$ and let
	$i_\eta\coloneqq\max\{i\colon T_{i-1}\ge\eta\}$, so that
	$T_{i_\eta}<\eta$. For $i\le i_\eta$ we have
	$T_{i-1}^2-T_i^2\ge\eta(T_{i-1}-T_i)$, hence
	$\Delta\coloneqq\sum_{i\le i_\eta\text{ bad}}(T_{i-1}-T_i)=o(1)$. Let $g(i)$ be the number of good blocks among $1,\ldots,i$. A good step multiplies $T$ by a factor in $(\upalpha-\rho,\upalpha+\rho)$, and a bad step $j$ decreases it by $T_{j-1}-T_j$. Let $\Delta_i$ be the sum of these decrements over the bad $j\le i$, so that $\Delta_i\le\Delta$ for $i\le i_\eta$. Since $0<\upalpha-\rho<1$, induction on $i\le i_\eta$ gives $(\upalpha-\rho)^{g(i)}-\Delta_i\le T_i\le(\upalpha+\rho)^{g(i)}$: at a good step, $(\upalpha-\rho)\bigl((\upalpha-\rho)^{g(i-1)}-\Delta_{i-1}\bigr)\ge(\upalpha-\rho)^{g(i)}-\Delta_{i-1}$. Hence
	\begin{equation}
		\label{eq:sandwich}
		(\upalpha-\rho)^{g(i)}-\Delta\le T_i\le(\upalpha+\rho)^{g(i)},\qquad i\le i_\eta.
	\end{equation}

	For $i\le i_\eta$, the bound $T_{i-1}\ge\eta$ and the
	upper bound in \eqref{eq:sandwich} give
	$g(i)\le J_\eta\coloneqq1+\log\eta/\log\frac{1+\upalpha}2$.
	Let $0<\varepsilon'\le(1-\upalpha)\upalpha^{J_\eta}$, and choose
	$\rho$ so small that
	$|(\upalpha\pm\rho)^g-\upalpha^g|<\varepsilon'/2$ for all
	$g\le J_\eta$, and then $M$ so large that
	$\Delta<\varepsilon'/2$. By \eqref{eq:sandwich}, every
	$T_i$ with $i\le i_\eta$ is within $\varepsilon'$ of
	$\upalpha^{g(i)}$. Since $g$ increases by steps of one from
	$g(0)=0$, every $\upalpha^j$ with $j\le g(i_\eta)$ is
	within $\varepsilon'$ of some $T_i$. Moreover, every
	$\upalpha^j\ge\eta$ has $j\le g(i_\eta)$, for otherwise
	$\upalpha^{g(i_\eta)}-\varepsilon'\le T_{i_\eta}<\eta\le\upalpha^{g(i_\eta)+1}$, contradicting $\varepsilon'\le(1-\upalpha)\upalpha^{J_\eta}$. Finally, every $T_i\ge\eta$ has $i<i_\eta$, and both sets $\{T_i\}$ and $A\coloneqq\{\upalpha^j\colon j\ge0\}\cup\{0\}$ contain $0$, so their points in $[0,\eta)$ are within $\eta$ of the other set. Thus the Hausdorff distance is at most $\max(\varepsilon',\eta)$ for large $M$, and it tends to $0$ since $\eta$ and $\varepsilon'$ are arbitrary.

	\emph{Derivatives.} We now let $\xx=1+\beta>0$ vary and
	write $\mathcal C(\xx)$ and $\updelta(\xx)$, so that
	$c_L(\beta)=\mathcal C(\xx)/\log2$. By
	\Cref{lem:scalar}(i) and the compactness of $[0,1]$,
	$\mathcal C(\xx)=\max_{0\le\kk\le1}\bar h_{\xx}(\kk)$ is
	continuous in $\xx>0$. For $0<\xx<2$, let
	$\upalpha(\xx)\in(0,\updelta(\xx))$ be the unique
	maximizer of $\bar h_{\xx}$ given by
	\Cref{lem:scalar}(iv). Let $\xx_n\in(0,2)$ converge to
	$\xx_0\in(0,2]$, and let $\kk^*$ be a limit point of
	$\upalpha(\xx_n)$. By the joint continuity in
	\Cref{lem:scalar}(i),
	$\bar h_{\xx_0}(\kk^*)=\lim_n\bar h_{\xx_n}(\upalpha(\xx_n))=\lim_n\mathcal C(\xx_n)=\mathcal C(\xx_0)$, so $\kk^*$ maximizes $\bar h_{\xx_0}$. For $\xx_0<2$, this gives $\kk^*=\upalpha(\xx_0)$. For $\xx_0=2$, also $\kk^*\le\lim_n\updelta(\xx_n)=\frac1{\sqrt2}$, so $\kk^*=\frac1{\sqrt2}$ by \Cref{lem:scalar}(v). Since the sequence $\upalpha(\xx_n)$ lies in the compact interval $[0,1]$, it converges to its only limit point. Hence $\upalpha$ is continuous on $(0,2)$, and $\upalpha(\xx)\to\frac1{\sqrt2}$ as $\xx\to2^-$.

	For $\xx>0$ and $0\le\kk<1$, let
	\begin{equation}
		\label{eq:dxE}
		\mathrm W_{\xx}(\kk)\coloneqq\frac{1}{1-\kk^2}\Bigl(\frac{\kk}{\sqrt\xx\ssp(1+\sqrt\xx)}-\frac{\kk^2}{2\xx}\Bigr),
	\end{equation}
	a continuous function of $(\xx,\kk)$. By
	\eqref{eq:h_soft} and
	$\partial_{\xx}\log\uplambda_+=1/(\sqrt\xx(1+\sqrt\xx))$,
	we have
	$\partial_{\xx}\bar h_{\xx}(\kk)=\mathrm W_{\xx}(\kk)$
	for $0\le\kk<\updelta(\xx)$. Fix $\xx_0\in(0,2)$. Since
	$\upalpha$ and $\updelta$ are continuous and
	$\upalpha(\xx_0)<\updelta(\xx_0)$, for $\xx$ near $\xx_0$
	both $\upalpha(\xx)$ and $\upalpha(\xx_0)$ are less than
	$\min_I\updelta$, where $I$ is the closed interval
	between $\xx_0$ and $\xx$. So the mean value theorem
	gives $\xi,\xi'\in I$ with
	\begin{align*}
		\mathcal C(\xx)-\mathcal C(\xx_0)&\ge\bar h_{\xx}(\upalpha(\xx_0))-\bar h_{\xx_0}(\upalpha(\xx_0))=(\xx-\xx_0)\ssp\mathrm W_{\xi}(\upalpha(\xx_0)),\\
		\mathcal C(\xx)-\mathcal C(\xx_0)&\le\bar h_{\xx}(\upalpha(\xx))-\bar h_{\xx_0}(\upalpha(\xx))=(\xx-\xx_0)\ssp\mathrm W_{\xi'}(\upalpha(\xx)).
	\end{align*}
	Dividing by $\xx-\xx_0$ (which reverses the inequalities
	for $\xx<\xx_0$) and letting $\xx\to\xx_0$, so that
	$\xi,\xi'\to\xx_0$, we obtain
	$\mathcal C'(\xx_0)=\mathrm W_{\xx_0}(\upalpha(\xx_0))$
	by the continuity of $\upalpha$ and $\mathrm W$. Thus
	$\mathcal C'(\xx)=\mathrm W_{\xx}(\upalpha(\xx))$ for
	$0<\xx<2$. Since $\upalpha(\xx)\to\frac1{\sqrt2}$ as
	$\xx\to2^-$, the continuity of $\mathrm W$ gives
	\begin{equation*}
		\lim_{\xx\to2^-}\mathcal C'(\xx)=\mathrm W_2\bigl(\tfrac1{\sqrt2}\bigr)=2\Bigl(\frac{1}{2(1+\sqrt2)}-\frac18\Bigr)=\sqrt2-\frac54.
	\end{equation*}
	Since $\mathcal C$ is continuous on $(0,2]$ and
	differentiable on $(0,2)$, the mean value theorem shows
	that the left derivative of $\mathcal C$ at $2$ exists
	and equals this limit, so
	$c_L'(1^-)=(\sqrt2-\frac54)/\log2=\frac{4\sqrt2-5}{4\log2}$. Finally, $c_L(\beta)=\frac12\log_2(1+\beta)$ for $\beta\ge1$ gives $c_L'(1^+)=\frac1{4\log2}$.
\end{proof}

\subsection{Second-order term and optimal block sizes for\texorpdfstring{$\beta>1$}{beta > 1}}
\label{subsec:lay_large_beta}

For $\beta>1$, \Cref{thm:layered} gives the leading term
$\frac{M^2}{2}\log\xx=M^2c_L(\beta)\log2$, and the next
statement determines the correction of order $M^{3/2}$
and the optimal block sizes. We set $b_j\coloneqq0$ for
$j>\ell$. Let $b^*=(\ldots,b_2^*,b_1^*)$ be the real
vector with
\begin{equation*}
	b_j^*\coloneqq\max\bigl(b_1^*-(j-1)\log_\beta\xx,\ssp0\bigr),\qquad j\ge1,
\end{equation*}
where $b_1^*>0$ is determined by $\sum_{j\ge1}b_j^*=M$
(the sum is continuous and strictly increasing in
$b_1^*\ge0$, and vanishes at $b_1^*=0$). Let $\ell^*$ be
the number of positive entries of $b^*$.

\begin{proposition}
	\label{prop:large_beta}
	Let $\beta>1$. The constants in the $O$-terms below depend only on $\beta$.
	\begin{enumerate}[(i)]
		\item For every composition $b$ of $M$,
		\begin{equation}
			\label{eq:large_beta}
			\log\Upsilon_{w(b)}(\beta)\le\frac{M^2}{2}\log\xx-\frac{2\sqrt2}{3}\sqrt{\log\beta\ssp\log\xx}\;M^{3/2}+\frac M2\log\beta,
		\end{equation}
		and $\log\Upsilon_{w(b)}(\beta)$ is at least the right-hand side minus $O(\sqrt M)$ when $b$ is a maximizer.
		\item Uniformly over the compositions $b$ of $M$,
		\begin{equation*}
			\frac{\log\beta}{2}\sum_{j\ge1}(b_j-b_j^*)^2\le\log\max_{b'}\Upsilon_{w(b')}(\beta)-\log\Upsilon_{w(b)}(\beta)+O(\sqrt M).
		\end{equation*}
		\item We have $b_1^*=\sqrt{2M\log_\beta\xx}+O(1)$ and $\ell^*=\sqrt{2M/\log_\beta\xx}+O(1)$. Every maximizer $b$ satisfies $|b_j-b_j^*|=O(M^{1/4})$ for all $j\ge1$, and $\ell=\ell^*+O(M^{1/4})$. If $b=b^{(M)}$ are compositions of $M$ with $M^{-2}\log\Upsilon_{w(b)}(\beta)\to\frac12\log\xx$, then $\max_ib_i=o(M)$, that is, the sets $\{M_i/M\colon0\le i\le\ell\}$ converge in the Hausdorff distance to $[0,1]$.
	\end{enumerate}
\end{proposition}

\begin{proof}
	\emph{Reduction to a quadratic problem.} For a real
	vector $b=(\ldots,b_2,b_1)$ with finitely many nonzero
	entries, let
	\begin{equation*}
		\mathcal Q(b)\coloneqq\frac12\sum_{j\ge1}b_j^2+\log_\beta\xx\sum_{j\ge1}(j-1)\ssp b_j.
	\end{equation*}
	Let $b$ be a composition of $M$. Summing
	$M_{i-1}^2-M_i^2=2M_ib_i+b_i^2$ over $i$, the left-hand
	side telescopes to $M^2$, so
	$\sum_iM_ib_i=\frac12\bigl(M^2-\sum_ib_i^2\bigr)$.
	Moreover, $\sum_iM_i=\sum_j(j-1)\ssp b_j$, since $b_j$
	enters $M_1,\ldots,M_{j-1}$. These two identities and
	$\log\xx-\log\frac\xx\beta=\log\beta$ give
	\begin{equation}
		\label{eq:Q_frozen}
		\sum_{i=1}^{\ell}\Bigl(M_i(b_i-1)\log\xx+\binom{b_i}2\log\frac\xx\beta\Bigr)=\frac{M^2}{2}\log\xx-\mathcal Q(b)\log\beta-\frac M2\log\frac\xx\beta.
	\end{equation}
	As $\frac{\xx}{\xx-1}=\frac\xx\beta$, the $i$-th term on the
	left is the upper bound for $\log F(M_i,b_i,\beta)$ given
	by \eqref{eq:site_bounds}. Hence, by
	\eqref{eq:layered_product},
	\begin{equation}
		\label{eq:Q_upper}
		\log\Upsilon_{w(b)}(\beta)\le\frac{M^2}{2}\log\xx-\mathcal Q(b)\log\beta-\frac M2\log\frac\xx\beta.
	\end{equation}

	\emph{The quadratic problem.} For real $y$ and $j\ge1$,
	let $y_j\coloneqq y-(j-1)\log_\beta\xx$ and
	$y_j^\pm\coloneqq\max(\pm y_j,0)$. Checking the cases
	$y_j\ge0$ and $y_j<0$ separately, we get, for real $b_j$,
	\begin{equation*}
		\frac12b_j^2+(j-1)\log_\beta\xx\ssp b_j=\frac12(b_j-y_j^+)^2-\frac12(y_j^+)^2+y_j^-b_j+y\ssp b_j.
	\end{equation*}
	Summing over $j$, for every real vector $b$ with finitely
	many nonzero entries and $\sum_jb_j=M$,
	\begin{equation}
		\label{eq:Q_identity}
		\mathcal Q(b)=yM-\frac12\sum_{j\ge1}(y_j^+)^2+\frac12\sum_{j\ge1}(b_j-y_j^+)^2+\sum_{j\ge1}y_j^-\ssp b_j.
	\end{equation}
	If all $b_j\ge0$, the last two sums are nonnegative, so
	$\mathcal Q(b)\ge yM-\frac12\sum_j(y_j^+)^2$. For
	$y=b_1^*$ we have $y_j^+=b_j^*$ and $y_j^-b_j^*=0$, so
	\eqref{eq:Q_identity} for $b^*$ and for $b$ gives
	\begin{equation}
		\label{eq:Q_gap}
		\mathcal Q(b)-\mathcal Q(b^*)=\frac12\sum_{j\ge1}(b_j-b_j^*)^2+\sum_{j\ge1}y_j^-\ssp b_j,\qquad y=b_1^*.
	\end{equation}

	The functions $u\mapsto\max(y-u,0)$ and
	$u\mapsto\max(y-u,0)^2$ are convex and nonincreasing. We
	compare their values at the points $u=(j-1)\log_\beta\xx$,
	$j\ge1$, with their integrals: for a convex function, the
	trapezoid rule overestimates the integral, and the
	midpoint rule underestimates it. For $y\ge0$, this gives
	\begin{equation}
		\label{eq:progression}
		\begin{aligned}
			\frac{y^2}{2\log_\beta\xx}+\frac y2&\le\sum_{j\ge1}y_j^+\le\frac{(y+\frac12\log_\beta\xx)^2}{2\log_\beta\xx},\\
			\frac{y^3}{3\log_\beta\xx}+\frac{y^2}{2}&\le\sum_{j\ge1}(y_j^+)^2\le\frac{(y+\frac12\log_\beta\xx)^3}{3\log_\beta\xx},
		\end{aligned}
	\end{equation}
	and the upper bounds hold for all
	$y\ge-\frac12\log_\beta\xx$. For $y=b_1^*$, where
	$\sum_jy_j^+=M$, the first line gives
	\begin{equation*}
		\sqrt{2M\log_\beta\xx}-\frac12\log_\beta\xx\le b_1^*\le\sqrt{2M\log_\beta\xx}.
	\end{equation*}
	Since $b_j^*>0$ exactly when $j-1<b_1^*/\log_\beta\xx$, we
	have $\ell^*=\lceil b_1^*/\log_\beta\xx\rceil$, which
	proves the first claim of (iii).

	\emph{Proof of (i).} Let $b$ be a composition of $M$, and
	let
	$y\coloneqq\sqrt{2M\log_\beta\xx}-\frac12\log_\beta\xx$. By
	\eqref{eq:Q_identity} and \eqref{eq:progression},
	\begin{equation*}
		\mathcal Q(b)\ge yM-\frac{(y+\frac12\log_\beta\xx)^3}{6\log_\beta\xx}=\frac23\sqrt{2\log_\beta\xx}\;M^{3/2}-\frac M2\log_\beta\xx.
	\end{equation*}
	Multiplying by $\log\beta$ and inserting the result into
	\eqref{eq:Q_upper} gives \eqref{eq:large_beta}, because
	$\log\beta\sqrt{\log_\beta\xx}=\sqrt{\log\beta\ssp\log\xx}$
	and $\log\xx-\log\frac\xx\beta=\log\beta$.

	For the lower bound, \eqref{eq:Q_identity} for $b^*$ with
	$y=b_1^*$ and \eqref{eq:progression} give
	\begin{equation*}
		\mathcal Q(b^*)=b_1^*M-\frac12\sum_{j\ge1}(b_j^*)^2\le\max_{y\ge0}\Bigl(yM-\frac{y^3}{6\log_\beta\xx}-\frac{y^2}{4}\Bigr).
	\end{equation*}
	The function in parentheses is concave on $[0,\infty)$
	and maximal at the positive root $y_0$ of
	$y^2+y\log_\beta\xx=2M\log_\beta\xx$. Using this equation,
	we find that the maximum equals
	\begin{equation*}
		\frac23My_0-\frac M6\log_\beta\xx+\frac{y_0}{12}\log_\beta\xx,\qquad y_0=\sqrt{2M\log_\beta\xx}-\frac12\log_\beta\xx+O(M^{-1/2}),
	\end{equation*}
	so that
	\begin{equation}
		\label{eq:Q_star}
		\mathcal Q(b^*)\le\frac23\sqrt{2\log_\beta\xx}\;M^{3/2}-\frac M2\log_\beta\xx+O(\sqrt M).
	\end{equation}

	Now we round $b^*$. Since
	$\sum_j\lfloor b_j^*\rfloor\le M$ and
	$M\le\sum_j\lceil b_j^*\rceil$, there are integers
	$\hat b_j\in\{\lfloor b_j^*\rfloor,\lceil b_j^*\rceil\}$
	with $\sum_j\hat b_j=M$, and $\hat b_j=0$ for $j>\ell^*$.
	By the formula for $\ell^*$, we have
	$0<b_{\ell^*}^*\le\log_\beta\xx$. Since
	$b_j^*-b_{\ell^*}^*=(\ell^*-j)\log_\beta\xx$ for
	$j\le\ell^*$,
	\begin{equation}
		\label{eq:progression_sizes}
		(\ell^*-j)\log_\beta\xx<b_j^*\le(\ell^*-j+1)\log_\beta\xx,\qquad1\le j\le\ell^*.
	\end{equation}
	As $\xx>\beta$, we have $\log_\beta\xx>1$, so $\hat b_j\ge1$
	for $j<\ell^*$, and the nonzero $\hat b_j$ form a
	composition $\hat b$ of $M$ with $\ell^*$ or $\ell^*-1$
	blocks. By \eqref{eq:Q_gap}, where $y_j^-=0$ for
	$j\le\ell^*$,
	\begin{equation*}
		\mathcal Q(\hat b)=\mathcal Q(b^*)+\frac12\sum_{j\le\ell^*}(\hat b_j-b_j^*)^2\le\mathcal Q(b^*)+\frac{\ell^*}{2}.
	\end{equation*}

	Let $\hat M_i\coloneqq M-\hat b_1-\cdots-\hat b_i$, let
	$1\le i\le\ell^*$, and let $r\coloneqq\ell^*-i$. By
	\eqref{eq:progression_sizes},
	\begin{equation*}
		\hat b_i<(r+1)\log_\beta\xx+1,\qquad\hat M_{i-1}=\sum_{j=i}^{\ell^*}\hat b_j>\frac{r(r+1)}{2}\log_\beta\xx-r-1.
	\end{equation*}
	Since $\xx>1$, we have $\updelta=\xx^{-1/2}$. Let
	$\varepsilon\coloneqq\frac{1-\updelta}{2}$. By the last
	display, there is $r_\beta\ge1$, depending only on
	$\beta$, such that $\hat b_i\le\varepsilon\hat M_{i-1}$,
	that is, $\hat M_i/\hat M_{i-1}\ge\updelta+\varepsilon$,
	whenever $r\ge r_\beta$. For such $i$, \Cref{prop:frozen}
	with $\XX_+=\xx$ and $1-\updelta^2=\beta/\xx$ gives
	\begin{equation*}
		\log F(\hat M_i,\hat b_i,\beta)=\hat M_i(\hat b_i-1)\log\xx+\binom{\hat b_i}2\log\frac\xx\beta+O(e^{-\kappa\hat M_{i-1}}),
	\end{equation*}
	and the sum of $e^{-\kappa\hat M_{i-1}}$ over these $i$
	is at most $\sum_{N\ge1}e^{-\kappa N}$, as the
	$\hat M_{i-1}$ are distinct positive integers. The at
	most $r_\beta$ remaining blocks have sizes less than
	$r_\beta\log_\beta\xx+1$, so for them the lower bound
	$\hat M_i(\hat b_i-1)\log\xx$ for
	$\log F(\hat M_i,\hat b_i,\beta)$ from
	\eqref{eq:site_bounds} is within $O(1)$ of the
	corresponding upper bound. By \eqref{eq:layered_product},
	\eqref{eq:Q_frozen}, the bound on $\mathcal Q(\hat b)$,
	and $\ell^*=O(\sqrt M)$,
	\begin{equation}
		\label{eq:Q_lower}
		\log\max_{b'}\Upsilon_{w(b')}(\beta)\ge\log\Upsilon_{w(\hat b)}(\beta)\ge\frac{M^2}{2}\log\xx-\mathcal Q(b^*)\log\beta-\frac M2\log\frac\xx\beta-O(\sqrt M).
	\end{equation}
	Together with \eqref{eq:Q_star}, this completes the proof
	of (i).

	\emph{Proof of (ii).} By \eqref{eq:Q_upper},
	\eqref{eq:Q_lower}, and \eqref{eq:Q_gap}, every
	composition $b$ of $M$ satisfies
	\begin{equation}
		\label{eq:Q_stable}
		\Bigl(\frac12\sum_{j\ge1}(b_j-b_j^*)^2+\sum_{j\ge1}y_j^-\ssp b_j\Bigr)\log\beta\le\log\max_{b'}\Upsilon_{w(b')}(\beta)-\log\Upsilon_{w(b)}(\beta)+O(\sqrt M),
	\end{equation}
	where $y=b_1^*$. As $y_j^-b_j\ge0$, this implies (ii).

	\emph{Proof of (iii).} Let $b$ be a maximizer. By
	\eqref{eq:Q_stable}, $\sum_j(b_j-b_j^*)^2=O(\sqrt M)$, so
	$|b_j-b_j^*|\le C_\beta M^{1/4}$ for all $j$, with $C_\beta$ depending
	only on $\beta$. By \eqref{eq:progression_sizes}, it
	follows that $b_j>0$, that is, $j\le\ell$, whenever
	$(\ell^*-j)\log_\beta\xx\ge C_\beta M^{1/4}$, and hence
	$\ell\ge\ell^*-O(M^{1/4})$. Also by \eqref{eq:Q_stable},
	$\sum_jy_j^-b_j=O(\sqrt M)$. For $\ell^*<j\le\ell$ we
	have $b_j\ge1$ and $y_j^-=(j-1)\log_\beta\xx-b_1^*$, which
	is at least $(j-1-\ell^*)\log_\beta\xx$, as
	$b_1^*\le\ell^*\log_\beta\xx$. Summing over these $j$
	shows that $(\ell-\ell^*-1)^2\log_\beta\xx=O(\sqrt M)$, so
	$\ell\le\ell^*+O(M^{1/4})$. Finally, for the last claim
	of (iii), assume only that
	$M^{-2}\log\Upsilon_{w(b)}(\beta)\to\frac12\log\xx$. Then
	\eqref{eq:Q_upper} gives $\mathcal Q(b)=o(M^2)$, and
	$\mathcal Q(b)\ge\frac12\max_ib_i^2$, so
	$\max_ib_i=o(M)$. The set $\{M_i/M\colon0\le i\le\ell\}$
	contains $0$ and $1$, and its consecutive points differ
	by $b_i/M$, so its Hausdorff distance to $[0,1]$ is
	$\max_ib_i/(2M)$.
\end{proof}

\subsection{Numerical checks}
\label{subsec:lay_numerics}

\begin{remark}
	\label{rmk:table}
	The following table lists $\upalpha$ and $c_L(\beta)$
	for several $\beta\in(-1,1)$, computed from
	\eqref{eq:alpha} and \eqref{eq:c_closed}:
	\begin{center}
		\begin{tabular}{c|ccccc}
			$\beta$ & $-\frac12$ & $0$ & $\frac12$ & $0.9$ & $0.99$\\\hline
			$\upalpha$ & $0.32892$ & $0.43318$ & $0.52717$ & $0.62949$ & $0.68257$\\
			$c_L(\beta)$ & $0.17427$ & $0.29324$ & $0.39719$ & $0.47830$ & $0.49771$
		\end{tabular}
	\end{center}
	A direct numerical maximization of
	$h_{\xx}(\kk)/(1-\kk^2)$ in \eqref{eq:c_sup} gives the
	same values. At $\beta=0$, we recover the optimal ratio
	$\upalpha=0.4331818312$ and the constant
	$c_L(0)=0.2932362762$ of \cite{MoralesPakPanova2019}.
	For finite $M$, we computed the layered maximum
	$v_M=\max_b\Upsilon_{w(b)}(\beta)$ exactly by the
	recursion for $v_M$ in \Cref{subsec:lay_idea}, which
	removes the rightmost block, with $F(k,n,\beta)$
	computed as in \Cref{rmk:num_asymptotics}. In the table
	below, the values $M^{-2}\log_2v_M$ increase with $M$ towards
	$c_L(\beta)$, and their distance to $c_L(\beta)$
	roughly halves when $M$ doubles. Accordingly, the
	extrapolation, twice the value at $M=120$ minus the
	value at $M=60$, is within $7\cdot10^{-4}$ of
	$c_L(\beta)$:
	\begin{center}
		\begin{tabular}{c|cccc|c}
			$\beta$ & $M=30$ & $M=60$ & $M=120$ & extrapolation & $c_L(\beta)$\\\hline
			$-\frac12$ & $0.159689$ & $0.166809$ & $0.170533$ & $0.174257$ & $0.174266$\\
			$0$ & $0.266034$ & $0.279313$ & $0.286129$ & $0.292945$ & $0.293236$\\
			$\frac12$ & $0.356063$ & $0.375548$ & $0.386036$ & $0.396525$ & $0.397191$
		\end{tabular}
	\end{center}
	For $M=120$, the recursion yields the following
	maximizers $b$ for $\beta=-\frac12,0,\frac12$,
	respectively:
	\begin{equation*}
		(1,3,9,26,81),\qquad(1,2,5,13,30,69),\qquad(1,2,4,8,16,31,58).
	\end{equation*}
	For each of them, the ratios $M_i/M_{i-1}$ with
	$M_{i-1}\ge20$ are within $0.06$ of $\upalpha$,
	consistent with the last claim of the second item of
	\Cref{thm:layered}. Finally, at $\beta=1$, the
	one-sided difference quotients of $c_L$ with step
	$10^{-6}$ are $0.236829$ from the left and $0.360674$
	from the right, while \Cref{thm:layered} gives
	$c_L'(1^-)=0.236910$ and $c_L'(1^+)=0.360674$. For the
	steps $10^{-3},10^{-4},10^{-5},10^{-6}$, the left
	quotient differs from $c_L'(1^-)$ by about $-0.08$
	times the square root of the step. This suggests a term
	of order $(1-\beta)^{3/2}$ in the expansion of
	$c_L(\beta)$ as $\beta\to1^-$.
\end{remark}

\begin{remark}
	\label{rmk:num_large_beta}
	For $\beta\in\{2,3\}$ and $M\in\{40,80,160\}$, we
	computed $v_M$ and a maximizer $b$ exactly, as in
	\Cref{rmk:table}. For $M=40,80,160$, respectively, the
	right-hand side of \eqref{eq:large_beta} exceeds
	$\log v_M$ by about $0.20\sqrt M$, $0.17\sqrt M$, and
	$0.16\sqrt M$ for $\beta=2$, and by about $0.17\sqrt M$,
	$0.16\sqrt M$, and $0.16\sqrt M$ for $\beta=3$. This is
	consistent with \Cref{prop:large_beta}(i), by which the
	excess is nonnegative and $O(\sqrt M)$. In all six
	cases, this maximizer has exactly $\ell^*$ blocks and
	satisfies $|b_j-b_j^*|<0.55$ for all $j$. The ratio
	$\max_j|b_j-b_j^*|/M^{1/4}$ is at most $0.22$ and
	decreases from $M=40$ to $M=160$ for both values of
	$\beta$, consistent with \Cref{prop:large_beta}(iii).
	For instance, for $\beta=2$ and $M=160$, the maximizer,
	listed from the rightmost block, is
	$(b_1,b_2,\ldots,b_{14})=(22,20,19,17,15,14,12,11,9,7,6,4,3,1)$,
	and $b_j^*=b_1^*-(j-1)\log_23$ for $1\le j\le\ell^*=14$,
	with $b_1^*\approx21.73$.
\end{remark}

\subsection{Beyond layered permutations}
\label{subsec:lay_nonlayered}

\begin{remark}[Non-layered maximizers]
	\label{rmk:non_layered}
	For some $M$ and $\beta$, no layered permutation
	attains the maximum of $\Upsilon_w(\beta)$ over $S_M$.
	At $\beta=0$, a counterexample to the Merzon--Smirnov
	conjecture \cite{merzon2016determinantal} from
	\cite[Theorem~2]{AndersonPanovaPetrov2026} shows this: the
	permutation
	\begin{equation*}
		u^*=(1,3,2,8,6,5,17,4,16,15,14,13,12,11,10,9,7)\in S_{17}
	\end{equation*}
	has $\Upsilon_{u^*}(0)=3\ssp528\ssp445\ssp515\ssp842\ssp977\ssp489\ssp500$,
	while the maximum over $L_{17}$ is
	\begin{equation*}
		\Upsilon_{w(1,2,4,10)}(0)=3\ssp050\ssp684\ssp475\ssp186\ssp219\ssp300\ssp000.
	\end{equation*}
	We
	show that $u^*$ beats every layered permutation in
	$S_{17}$ also for small $\beta\ne0$. By
	\eqref{eq:pipe_dreams}, every $\Upsilon_w(\beta)$ is a
	polynomial in $\beta$ with nonnegative coefficients, so
	$\Upsilon_{u^*}(\beta)\ge\Upsilon_{u^*}(0)$ and each
	$\Upsilon_{w(b)}(\beta)$ is nondecreasing in
	$\beta\ge0$. Evaluating \eqref{eq:layered_product}
	exactly at $\beta_1\coloneqq523/131072\approx0.004$ for
	all $2^{16}$ compositions $b$ of $17$ gives
	$\max_b\Upsilon_{w(b)}(\beta_1)<\Upsilon_{u^*}(0)$.
	Hence
	$\Upsilon_{w(b)}(\beta)\le\Upsilon_{w(b)}(\beta_1)<\Upsilon_{u^*}(0)\le\Upsilon_{u^*}(\beta)$
	for all $b$ and $0\le\beta\le\beta_1$. For $\beta<0$,
	the nonnegativity of the coefficients gives
	$\Upsilon_{w(b)}(\beta)\le\Upsilon_{w(b)}(|\beta|)$ and,
	since the odd-degree terms cancel in
	$\Upsilon_{u^*}(\beta)+\Upsilon_{u^*}(|\beta|)$,
	also
	$\Upsilon_{u^*}(\beta)\ge2\Upsilon_{u^*}(0)-\Upsilon_{u^*}(|\beta|)$.
	To bound $\Upsilon_{u^*}(|\beta|)$, note that every
	$D\in PD(u^*)$ contains a reduced pipe dream $D_0$ of
	$u^*$ \cite[Lemma~3.4(1)]{KnutsonMiller2004}, and
	$D\setminus D_0$ is a subset of the
	$\binom{17}{2}-\ell(u^*)=82$ cells of the staircase of
	size $17$ outside $D_0$. As $\Upsilon_{u^*}(0)$ is the
	number of reduced pipe dreams of $u^*$, summing
	$|\beta|^{|D\setminus D_0|}$ over all $D_0$ and all
	such subsets gives
	$\Upsilon_{u^*}(|\beta|)\le\Upsilon_{u^*}(0)(1+|\beta|)^{82}$.
	Evaluating \eqref{eq:layered_product} exactly at
	$\beta_2\coloneqq75/65536\approx0.0011$ gives
	$\max_b\Upsilon_{w(b)}(\beta_2)<\Upsilon_{u^*}(0)\bigl(2-(1+\beta_2)^{82}\bigr)$.
	Hence, for all $b$ and $-\beta_2\le\beta<0$,
	\begin{equation*}
		\Upsilon_{w(b)}(\beta)\le\Upsilon_{w(b)}(\beta_2)<\Upsilon_{u^*}(0)\bigl(2-(1+|\beta|)^{82}\bigr)\le\Upsilon_{u^*}(\beta).
	\end{equation*}
	Thus no layered permutation maximizes
	$\Upsilon_w(\beta)$ over $S_{17}$ for
	$-\beta_2\le\beta\le\beta_1$. For large $M$, the
	question remains open. For $\beta\ge1$, by
	\Cref{thm:layered},
	$M^{-2}\log_2\max_{w\in S_M}\Upsilon_w(\beta)$
	converges to $c_L(\beta)$. For $-1<\beta<1$, we do not
	know whether this convergence holds; at $\beta=0$, it
	is conjectured in
	\cite[Conjecture~24]{AndersonPanovaPetrov2026}.
\end{remark}

\appendix

\section{Proofs of potential-theoretic lemmas}
\label{app:potential}

In this appendix, we prove
\Cref{lem:variational,lem:potential,lem:arcsine}. The
proof of \Cref{lem:variational} uses the following
positivity property of the logarithmic energy.

\begin{lemma}
	\label{lem:positivity}
	Let $\eta$ be a finite signed Borel measure on
	$\mathbb R$ with compact support and $\eta(\mathbb R)=0$,
	and let
	$\hat\eta(\xi)\coloneqq\int e^{\mathrm i\xi t}\ssp\eta(dt)$.
	Then for every $\varepsilon>0$,
	\begin{equation}
		\label{eq:positivity_eps}
		-\iint\tfrac12\log\bigl((s-t)^2+\varepsilon^2\bigr)\ssp\eta(ds)\eta(dt)=\int_0^\infty e^{-\varepsilon\xi}\ssp|\hat\eta(\xi)|^2\ssp\frac{d\xi}{\xi}\ge0.
	\end{equation}
	If moreover
	$\iint|\log|s-t||\ssp|\eta|(ds)|\eta|(dt)<\infty$, then
	\begin{equation}
		\label{eq:positivity}
		-\iint\log|s-t|\ssp\eta(ds)\eta(dt)=\int_0^\infty|\hat\eta(\xi)|^2\ssp\frac{d\xi}{\xi}\ge0.
	\end{equation}
\end{lemma}
\begin{proof}
	For $\operatorname{Re}\zeta>0$, integrating $e^{-z\xi}$
	first over $z$ on the segment from $1$ to $\zeta$ and
	then over $\xi>0$, and exchanging the two integrations by
	Fubini's theorem, gives
	$\int_0^\infty(e^{-\xi}-e^{-\zeta\xi})\ssp\frac{d\xi}{\xi}=\operatorname{Log}\zeta$
	with the principal branch of the logarithm. With
	$\zeta=\varepsilon-\mathrm iu$, the real part of this
	identity reads
	\begin{equation*}
		\tfrac12\log(u^2+\varepsilon^2)=\int_0^\infty\bigl(e^{-\xi}-e^{-\varepsilon\xi}\cos(u\xi)\bigr)\frac{d\xi}{\xi},\qquad u\in\mathbb R.
	\end{equation*}
	The integrand is bounded in absolute value by
	$1+\varepsilon+u^2/2$ for $\xi\le1$ and by
	$e^{-\xi}+e^{-\varepsilon\xi}$ for $\xi\ge1$. Since
	$\eta$ has compact support, we may put $u=s-t$, integrate
	against $\eta(ds)\eta(dt)$, and use Fubini's theorem. As
	$\iint\cos(\xi(s-t))\ssp\eta(ds)\eta(dt)=|\hat\eta(\xi)|^2$
	and $\eta(\mathbb R)=0$, this gives
	\eqref{eq:positivity_eps}.

	Now let $\varepsilon\downarrow0$ in
	\eqref{eq:positivity_eps}. On the right-hand side, the
	integrand $e^{-\varepsilon\xi}|\hat\eta(\xi)|^2/\xi$ is
	nonnegative and increases pointwise as
	$\varepsilon\downarrow0$, since
	$e^{-\varepsilon\xi}\uparrow1$ for each $\xi>0$. By
	monotone convergence, the right-hand side increases to
	that of \eqref{eq:positivity}. On the left, the finite
	energy of $|\eta|$ implies that $\eta$ has no atoms, so
	$\frac12\log((s-t)^2+\varepsilon^2)\to\log|s-t|$ almost
	everywhere for $|\eta|\otimes|\eta|$. Moreover,
	$|\frac12\log(u^2+\varepsilon^2)|\le|\log|u||+\frac12\log(1+R^2)$
	for
	$|u|\le R\coloneqq\operatorname{diam}\operatorname{supp}\eta$
	and $\varepsilon\le1$, and dominated convergence gives
	\eqref{eq:positivity}.
\end{proof}

\begin{proof}[Proof of \Cref{lem:variational}]
	Since $\Psi=\ell$ $\rho$-almost everywhere, we have
	$\int\Psi\ssp d\rho=\ell$, and
	$\int U^\rho d\rho=\iint\log|s-t|\ssp\rho(ds)\rho(dt)$ is
	finite because $\rho$ has finite energy. Hence
	$\tau\int\log t\ssp d\rho=\ell-2\int U^\rho d\rho$ is
	finite, and
	$\mathcal J_\tau(\rho)=\int U^\rho d\rho+\tau\int\log t\ssp d\rho$
	equals the last expression in \eqref{eq:variational}.

	Let $\nu\in\mathcal P(\Sigma)$ with
	$\mathcal J_\tau(\nu)>-\infty$, and let
	$R\coloneqq\operatorname{diam}\Sigma$, so that
	$\log|s-t|\le\log R$ on $\Sigma^2$. As both terms of
	$\mathcal J_\tau(\nu)$ are bounded above, $\nu$ has
	finite energy and, if $\tau>0$,
	$\int|\log t|\ssp d\nu<\infty$. Let
	$\chi_\varepsilon(u)\coloneqq-\frac12\log(u^2+\varepsilon^2)$,
	a bounded continuous function on $[-R,R]$. Expanding the
	square in \eqref{eq:positivity_eps} for
	$\eta\coloneqq\nu-\rho$ gives
	\begin{equation*}
		2\iint \chi_\varepsilon(s-t)\ssp\nu(ds)\rho(dt)\le\iint \chi_\varepsilon(s-t)\ssp\nu(ds)\nu(dt)+\iint \chi_\varepsilon(s-t)\ssp\rho(ds)\rho(dt).
	\end{equation*}
	As $\varepsilon\downarrow0$, $\chi_\varepsilon(u)$
	increases to $-\log|u|$, and
	$\chi_\varepsilon\ge-\frac12\log(1+R^2)$ on $[-R,R]$ for
	$\varepsilon\le1$. By monotone convergence,
	$-\iint\log|s-t|\ssp\nu(ds)\rho(dt)$ is at most the
	average of $-\iint\log|s-t|\ssp d\nu\ssp d\nu$ and
	$-\iint\log|s-t|\ssp d\rho\ssp d\rho$, and it is at least
	$-\log R$. Hence
	$\iint|\log|s-t||\ssp\nu(ds)\rho(dt)<\infty$. Since $\nu$
	and $\rho$ also have finite energy, \eqref{eq:positivity}
	applies to $\eta$. Now all integrals in
	\begin{equation*}
		\mathcal J_\tau(\nu)-\mathcal J_\tau(\rho)=\iint\log|s-t|\ssp\eta(ds)\eta(dt)+\int\Psi\ssp d\nu-\int\Psi\ssp d\rho
	\end{equation*}
	are finite, and the displayed identity follows by
	expanding the first term on the right and using
	$\int\Psi\ssp d\nu=2\iint\log|s-t|\ssp\rho(ds)\nu(dt)+\tau\int\log t\ssp d\nu$,
	which holds by Fubini's theorem. Since
	$\int\Psi\ssp d\nu\le\ell=\int\Psi\ssp d\rho$,
	\eqref{eq:variational} follows from
	\eqref{eq:positivity}.
\end{proof}

\begin{proof}[Proof of \Cref{lem:potential}]
	Let $p'\coloneqq p/(p-1)$, let $K$ be a compact interval
	containing $\operatorname{supp}\rho$, and let
	$\varphi_y(u)\coloneqq\frac12\log(u^2+y^2)$ for
	$y\in\mathbb R$, so that $\varphi_0(u)=\log|u|$ and
	$U^\rho(u+\mathrm iy)=\int_K\varphi_y(u-s)\ssp g(s)\ssp ds$.
	By H\"older's inequality, part~(i) and the continuity of
	$U^\rho$ at real points reduce to properties of the
	kernels $\varphi_y$ in $L^{p'}$ on bounded intervals,
	which we establish first.

	The function $\varphi_0$ lies in $L^{p'}$ on every
	bounded interval, since $p'<\infty$ and its only
	singularity is logarithmic. For $u\ne0$, the difference
	$\varphi_y(u)-\varphi_0(u)=\frac12\log(1+y^2/u^2)$ is
	nonnegative, increases in $|y|$, and tends to $0$ as
	$y\to0$. Hence
	$0\le\varphi_y-\varphi_0\le\varphi_1-\varphi_0$ for
	$|y|\le1$. This majorant,
	$\varphi_1(u)-\varphi_0(u)=\frac12\log(1+u^{-2})$, is at
	most $\frac12\log2+|\log|u||$ for $|u|\le1$ and at most
	$\frac12\log2$ for $|u|\ge1$, so it also lies in $L^{p'}$
	on every bounded interval. By dominated convergence,
	$\varphi_y\to\varphi_0$ in $L^{p'}$ on every bounded
	interval as $y\to0$.

	(i) Let $t\in K$. Since $g$ vanishes outside $K$,
	H\"older's inequality gives
	\begin{equation*}
		\int|\log|t-s||\ssp\rho(ds)\le\|\varphi_0(t-\cdot)\|_{L^{p'}(K)}\|g\|_p=\|\varphi_0\|_{L^{p'}(t-K)}\|g\|_p\le\|\varphi_0\|_{L^{p'}(K-K)}\|g\|_p,
	\end{equation*}
	where $K-K\coloneqq\{a-b\colon a,b\in K\}$ is a bounded
	interval containing $t-K$. The right-hand side is finite
	and does not depend on $t$. Integrating over $\rho(dt)$,
	which has finite mass and is supported in $K$, shows that
	$\rho$ has finite energy.

	(ii) For $y\ne0$, the function $\log|z-s|$ is smooth in
	$z$ with
	$\partial_u\log|z-s|=\operatorname{Re}\frac1{z-s}$, and
	its derivatives are bounded uniformly for $s\in K$ and
	$z$ in compact subsets of $\mathbb C\setminus\mathbb R$.
	Differentiating under the integral sign gives the
	continuity of $U^\rho$ off $\mathbb R$ and
	$\partial_uU^\rho=\operatorname{Re}G^\rho$ there. At a
	point $u_0\in\mathbb R$, H\"older's inequality gives
	\begin{equation*}
		|U^\rho(u+\mathrm iy)-U^\rho(u_0)|\le\Bigl(\|\varphi_y-\varphi_0\|_{L^{p'}(u-K)}+\|\varphi_0(u-\cdot)-\varphi_0(u_0-\cdot)\|_{L^{p'}(K)}\Bigr)\|g\|_p,
	\end{equation*}
	and both norms tend to $0$ as $(u,y)\to(u_0,0)$: the
	first by the convergence $\varphi_y\to\varphi_0$ in
	$L^{p'}$ on the bounded interval
	$\bigcup_{|u-u_0|\le1}(u-K)$, and the second by the
	continuity of translations in $L^{p'}(\mathbb R)$,
	applied to the restriction of $\varphi_0$ to that
	interval, extended by zero. So $U^\rho$ is continuous on
	$\mathbb C$.

	(iii) For $t_0<t$ in $I$ and $y>0$, part~(ii) gives
	$U^\rho(t+\mathrm iy)-U^\rho(t_0+\mathrm iy)=\int_{t_0}^t\operatorname{Re}G^\rho(u+\mathrm iy)\ssp du$.
	As $y\downarrow0$, the left-hand side tends to
	$U^\rho(t)-U^\rho(t_0)$ by the continuity of $U^\rho$,
	and $G^\rho(u+\mathrm iy)\to G^\rho_+(u)$ uniformly for
	$u\in[t_0,t]$, by the uniform continuity of the extension
	on $[t_0,t]\times[0,1]$. Hence
	$U^\rho(t)-U^\rho(t_0)=\int_{t_0}^t\operatorname{Re}G^\rho_+(u)\ssp du$.
	The integrand is continuous, so $U^\rho$ is continuously
	differentiable on $I$ with
	$(U^\rho)'=\operatorname{Re}G^\rho_+$.
\end{proof}

\begin{proof}[Proof of \Cref{lem:arcsine}]
	On $[0,\pi]$ we have
	$dt=-2\sqrt\xx\sin\theta\ssp d\theta$ and
	$\sqrt{(t-\uplambda_-)(\uplambda_+-t)}=2\sqrt\xx\sin\theta$,
	which gives the description of $\omega$. For real
	$p>|q|$,
	$\frac1\pi\int_0^\pi\frac{d\theta}{p-q\cos\theta}=\frac1{\sqrt{p^2-q^2}}$.
	With $p=z-1-\xx$, $q=2\sqrt\xx$ and real $z>\uplambda_+$
	this gives
	$G^\omega(z)=1/\sqrt{(z-\uplambda_-)(z-\uplambda_+)}=1/((z-\uplambda_+)S_{\uplambda_-}(z))$,
	and the identity extends to
	$\mathbb C\setminus[\uplambda_-,\uplambda_+]$, where both
	sides are analytic. Since
	$\uplambda_\pm=(1\pm\sqrt\xx)^2$, we have
	$|1-\xx|=\sqrt{\uplambda_-\uplambda_+}$, and the choice
	$p=1+\xx$ and $q=-2\sqrt\xx$, valid for $\xx\ne1$, gives
	$\int\omega(dt)/t=1/|1-\xx|$. For
	$t=1+\xx+2\sqrt\xx\cos\theta$ and
	$s=1+\xx+2\sqrt\xx\cos\theta'$ we have
	$|t-s|=4\sqrt\xx\ssp|\sin\frac{\theta+\theta'}2\sin\frac{\theta-\theta'}2|$,
	so
	\begin{equation*}
		U^\omega(t)=\frac12\log\xx+\frac1\pi\int_0^\pi\Bigl(\log\bigl|2\sin\tfrac{\theta+\theta'}2\bigr|+\log\bigl|2\sin\tfrac{\theta-\theta'}2\bigr|\Bigr)d\theta'=\frac12\log\xx+\frac1\pi\int_0^{2\pi}\log|1-e^{\mathrm iv}|\ssp dv,
	\end{equation*}
	where we substituted $\theta'\mapsto-\theta'$ in the
	first term, then $v=\theta-\theta'$, and used the
	periodicity of the integrand. The last integral vanishes:
	the substitution $v\mapsto2v$ and
	$|1-e^{2\mathrm iv}|=|1-e^{\mathrm iv}|\ssp|1-e^{\mathrm i(v+\pi)}|$
	show that it equals twice itself, and it is finite.

	Next,
	$\int\log t\ssp\omega(dt)=\frac1\pi\int_0^{2\pi}\log|1+\sqrt\xx\ssp e^{\mathrm i\theta}|\ssp d\theta$
	by evenness. For $\xx=1$ this is
	$\frac1\pi\int_0^{2\pi}\log|1-e^{\mathrm iv}|\ssp dv=0$.
	For $\xx<1$, the function $\log|1+\sqrt\xx\ssp w|$ is
	harmonic on a neighborhood of the closed unit disk, so
	its mean over $|w|=1$ is its value $0$ at $w=0$. For
	$\xx>1$ we write
	$\log|1+\sqrt\xx\ssp e^{\mathrm i\theta}|=\log\sqrt\xx+\log|1+\xx^{-1/2}e^{-\mathrm i\theta}|$
	and obtain the mean $\log\sqrt\xx$. In all cases the
	integral is twice the mean, that is, $\log \XX_+$.

	Finally, let $0<\xx<1$. The Poisson kernel formula
	$\frac{1-\varrho^2}{1-2\varrho\cos\theta+\varrho^2}=\sum_{m\in\mathbb Z}\varrho^{|m|}e^{\mathrm im\theta}$
	for $-1<\varrho<1$, at $\varrho=-\sqrt\xx$, and the
	expansion of the logarithm give the absolutely convergent
	Fourier series
	\begin{equation*}
		\frac{1-\xx}{t}=\sum_{m\in\mathbb Z}(-1)^m\xx^{|m|/2}e^{\mathrm im\theta},
		\qquad
		\log t=2\operatorname{Re}\log\bigl(1+\sqrt\xx\ssp e^{\mathrm i\theta}\bigr)=\sum_{m\ne0}\frac{(-1)^{m+1}\xx^{|m|/2}}{|m|}\ssp e^{\mathrm im\theta},
	\end{equation*}
	so, by Parseval's identity,
	\begin{align*}
		\int\frac{\log t}t\ssp\omega(dt)&=\frac1{2\pi}\int_0^{2\pi}\frac{\log t}{t}\ssp d\theta=\frac{1}{1-\xx}\sum_{m\ne0}\frac{(-1)^{m+1}\xx^{|m|/2}}{|m|}\ssp(-1)^{m}\xx^{|m|/2}\\
		&=-\frac{2}{1-\xx}\sum_{m\ge1}\frac{\xx^m}m=\frac{2\log(1-\xx)}{1-\xx}.
	\end{align*}
	For $\xx>1$ we write
	$t=\xx\ssp|1+\xx^{-1/2}e^{\mathrm i\theta}|^2$ and apply
	the case $\xx^{-1}<1$:
	\begin{equation*}
		\int\frac{\log t}t\ssp\omega(dt)=\frac1\xx\biggl(\frac{\log\xx}{1-\xx^{-1}}+\frac{2\log(1-\xx^{-1})}{1-\xx^{-1}}\biggr)=\frac{2\log(\xx-1)-\log\xx}{\xx-1}.
	\end{equation*}
	Both cases are \eqref{eq:arcsine_ints}.
\end{proof}

\section{Proofs of elementary lemmas}
\label{app:elementary}

In this appendix, we prove
\Cref{lem:proctor_limit,lem:transition,lem:scalar}. Their
proofs use only elementary real analysis.

\begin{proof}[Proof of \Cref{lem:proctor_limit}]
	Recall Proctor's formula
	$F(k,n,0)=\prod_{1\le i<j\le n}\frac{2k+i+j-1}{i+j-1}$
	\cite{Proctor90}, \cite{FK},
	\cite[Theorem~6.13]{GrothendieckShenanigans2024}.
	Let $g(w)\coloneqq\log(1+2/w)$ for $w>0$. This function
	is positive and decreasing, and
	$\log\frac{2k+m}{m}=g(m/k)$. The number of pairs $i<j$ in
	$\{1,\ldots,n\}$ with $i+j-1=m$ is
	$c_n(m)\coloneqq\lfloor m/2\rfloor-\max(0,m-n)$ for
	$2\le m\le2n-1$. Let
	$\mathrm C_n(w)\coloneqq\frac w2-\max(0,w-\frac nk)$ for
	$0\le w\le\frac{2n}k$. Then
	$0\le \mathrm C_n\le\frac n{2k}$,
	$\mathrm C_n$ is $\frac12$-Lipschitz, and
	$|c_n(m)-k\mathrm C_n(m/k)|\le\frac12$. Since
	$g(m/k)\le g(2/k)\le\log(1+k)$ for $m\ge2$, we have
	\begin{equation*}
		\frac1{k^2}\log F(k,n,0)=\sum_{m=2}^{2n-1}\frac{c_n(m)}{k^2}\ssp g\Bigl(\frac mk\Bigr)=\frac1k\sum_{m=2}^{2n-1}\mathrm C_n\Bigl(\frac mk\Bigr)g\Bigl(\frac mk\Bigr)+O\Bigl(\frac{n\log(1+k)}{k^2}\Bigr).
	\end{equation*}
	On $[\frac{m-1}k,\frac mk]$ we have
	$g(\frac mk)\le g\le g(\frac{m-1}k)$ and
	$|\mathrm C_n-\mathrm C_n(\frac mk)|\le\frac1{2k}$, so
	\begin{equation*}
		\Bigl|\frac1k\mathrm C_n\Bigl(\frac mk\Bigr)g\Bigl(\frac mk\Bigr)-\int_{(m-1)/k}^{m/k}\mathrm C_n\ssp g\ssp dw\Bigr|\le\frac{n}{2k^2}\Bigl(g\Bigl(\frac{m-1}k\Bigr)-g\Bigl(\frac mk\Bigr)\Bigr)+\frac1{2k}\int_{(m-1)/k}^{m/k}g\ssp dw,
	\end{equation*}
	and summing these bounds over $2\le m\le2n-1$ gives at
	most
	$\frac{n}{2k^2}\ssp g(\frac1k)+\frac1{2k}\int_0^{2n/k}g\ssp dw\to0$
	for $n=n_k$, as does the $O$-term in the first display,
	because $n_k/k\to\tau$, $g(\frac1k)=\log(1+2k)$, and $g$
	is integrable on bounded intervals. The two remaining
	cells $[0,\frac1k]$ and $[\frac{2n-1}k,\frac{2n}k]$,
	where $\mathrm C_n\le\frac w2$ and
	$\mathrm C_n\le\frac1{2k}$, respectively, contribute at
	most
	$\int_0^{1/k}\frac w2\ssp g(w)\ssp dw+\frac{\log(1+2k)}{2k^2}\to0$
	to $\int_0^{2n/k}\mathrm C_n\ssp g\ssp dw$. Finally, let
	$\mathrm C_\tau(w)\coloneqq\frac w2-\max(0,w-\tau)=\min(\frac w2,\tau-\frac w2)$.
	Extended by zero to $[0,\infty)$, the functions
	$\mathrm C_n$ and $\mathrm C_\tau$ satisfy
	$|\mathrm C_n-\mathrm C_\tau|\le|\frac nk-\tau|$ there
	and, for $n=n_k$ and large $k$, vanish outside a fixed
	bounded interval. Hence
	$\int_0^{2n/k}\mathrm C_n\ssp g\ssp dw\to\int_0^{2\tau}\mathrm C_\tau\ssp g\ssp dw$
	as $n/k\to\tau$. This proves the first equality.

	For the second equality, let
	$\Theta(z)\coloneqq\frac{z^2}2\log z-\frac{3z^2}4$ for
	$z>0$ and $\Theta(0)\coloneqq0$, so that
	$\Theta''(z)=\log z$. The function
	$\mathrm G(w)\coloneqq\Theta(w+2)-\Theta(w)$ is
	continuously differentiable on $[0,2\tau]$, with
	$\mathrm G''=g$ on $(0,2\tau]$. As $\mathrm C_\tau$ is
	piecewise linear with slopes $\pm\frac12$ and vanishes at
	$0$ and $2\tau$, two integrations by parts give
	$\int_0^{2\tau}\mathrm C_\tau\ssp g\ssp dw=\frac12\bigl(\mathrm G(2\tau)-2\ssp\mathrm G(\tau)+\mathrm G(0)\bigr)$.
	In this second difference the terms $-\frac34z^2$ cancel,
	and
	\begin{align*}
		\int_0^{2\tau}\mathrm C_\tau\ssp g\ssp dw&=\frac14\Bigl((2\tau+2)^2\log(2\tau+2)-(2\tau)^2\log(2\tau)\\
		&\hspace{25mm}-2(\tau+2)^2\log(\tau+2)+2\tau^2\log\tau+4\log2\Bigr)\\
		&=(\tau+1)^2\log(\tau+1)-\frac{\tau^2}2\log\tau-\frac{(\tau+2)^2}2\log(\tau+2)\\
		&\hspace{25mm}+\bigl((\tau+1)^2-\tau^2+1\bigr)\log2,
	\end{align*}
	which is $H(\tau)+(1+\tau)\log4$.
\end{proof}

\begin{proof}[Proof of \Cref{lem:transition}]
	With $0\log0\coloneqq0$, the branch \eqref{eq:h_soft} is
	continuous on $[0,\updelta]$, and all its terms vanish at
	$\kk=0$. For $\xx\ne1$, the branch \eqref{eq:h_frozen} is
	continuous on $[\updelta,1]$, all its terms vanish at
	$\kk=1$, and it agrees with \eqref{eq:h_soft} at
	$\kk=\updelta$: since $\updelta<1$, the computation in
	the proof of \Cref{lem:energy} identifies both branches
	there with
	$\kk^2(\mathcal E_{\xx}(\tau)-\frac12\log\xx)$. For
	$\xx=1$ we have $\updelta=1$, and \eqref{eq:h_soft} gives
	$h_1(1)=\log4-2\log2=0$. This proves the first claim.

	Now let $\xx\ne1$, and let $\mathcal E^{\mathrm h}$ and
	$\mathcal E^{\mathrm s}$ be the right-hand sides of
	\eqref{eq:E_hard} and \eqref{eq:E_soft}. They are a
	polynomial and a real-analytic function on $(0,\infty)$,
	respectively, and
	\begin{gather*}
		H'(\tau)=2(\tau+1)\log(\tau+1)-\tau\log\tau-(\tau+2)\log(\tau+2),\\
		H''(\tau)=\log\frac{(\tau+1)^2}{\tau(\tau+2)},\qquad
		H'''(\tau)=-\frac{2}{\tau(\tau+1)(\tau+2)}.
	\end{gather*}
	At $\uptau_c=1/\updelta-1$ we have
	$\uptau_c+1=1/\updelta$ and
	$\uptau_c+2=(1+\updelta)/\updelta$. For $\xx<1$ we have
	$\log\uplambda_+=2\log(1+\updelta)$,
	$\log\xx=2\log\updelta$, and $\log \XX_+=0$, and for
	$\xx>1$ we have
	$\log\uplambda_+=2\log(1+\updelta)-2\log\updelta$ and
	$\log\xx=\log \XX_+=-2\log\updelta$. In both cases
	$\log\frac{\XX_+}{|1-\xx|}=-\log(1-\updelta^2)$.
	Substituting these values, we find that both functions
	and their first two derivatives agree at $\uptau_c$:
	\begin{align*}
		\mathcal E^{\mathrm h}(\uptau_c)=\mathcal E^{\mathrm s}(\uptau_c)&=\frac12\log\xx-\frac{(1-\updelta)^2}{2\updelta^2}\log(1-\updelta^2)+\frac{1-\updelta}{\updelta}\log \XX_+,\\
		(\mathcal E^{\mathrm h})'(\uptau_c)=(\mathcal E^{\mathrm s})'(\uptau_c)&=\log \XX_+-\frac{1-\updelta}{\updelta}\log(1-\updelta^2),
	\end{align*}
	and
	$(\mathcal E^{\mathrm h})''(\uptau_c)=(\mathcal E^{\mathrm s})''(\uptau_c)=-\log(1-\updelta^2)$,
	while $(\mathcal E^{\mathrm h})'''=0$ and
	$(\mathcal E^{\mathrm s})'''(\uptau_c)=-\frac2{\uptau_c(\uptau_c+1)(\uptau_c+2)}<0$.
	By \Cref{lem:energy}, $\mathcal E_{\xx}$ is therefore
	twice continuously differentiable on $(0,\infty)$, smooth
	on $(0,\infty)\setminus\{\uptau_c\}$, and
	$\mathcal E_{\xx}'''$ jumps at $\uptau_c$.

	By \eqref{eq:h_from_E},
	$h_{\xx}(\kk)=\kk^2(\mathcal E_{\xx}(\tau(\kk))-\frac12\log\xx)$
	for $0<\kk<1$, where $\tau(\kk)=(1-\kk)/\kk$ is a smooth
	bijection of $(0,1)$ onto $(0,\infty)$ whose derivative
	$-1/\kk^2$ does not vanish. Hence $h_{\xx}$ is $C^2$ on
	$(0,1)$. For $\kk\ne\updelta$ we have
	$h_{\xx}'''(\kk)=\kk^2\ssp\tau'(\kk)^3\ssp\mathcal E_{\xx}'''(\tau(\kk))$
	plus a continuous function of $\kk$. As $\kk=\updelta$
	corresponds to $\tau=\uptau_c$ and $\mathcal E_{\xx}'''$
	jumps at $\uptau_c$, the derivative $h_{\xx}'''$ jumps at
	$\kk=\updelta$, and $h_{\xx}$ is not $C^3$ there.

	By the computation in the proof of \Cref{lem:energy}, the
	right-hand side of \eqref{eq:h_frozen} is equal to
	$\kk^2(\mathcal E^{\mathrm h}(\tau(\kk))-\frac12\log\xx)$
	for every $0<\kk<1$. The difference
	$\mathcal E^{\mathrm s}-\mathcal E^{\mathrm h}$ vanishes
	at $\uptau_c$ together with its first two derivatives,
	and its third derivative $H'''$ is negative on
	$(0,\infty)$, so
	$\mathcal E^{\mathrm s}<\mathcal E^{\mathrm h}$ on
	$(\uptau_c,\infty)$. For $0<\kk<\updelta$ we have
	$\tau(\kk)>\uptau_c$, and $\mathcal E_{\xx}$ equals
	$\mathcal E^{\mathrm s}$ on $(\uptau_c,\infty)$ by
	\Cref{lem:energy}. Hence, by \eqref{eq:h_from_E},
	$h_{\xx}$ is strictly smaller than the right-hand side of
	\eqref{eq:h_frozen} on $(0,\updelta)$.
\end{proof}

\begin{proof}[Proof of \Cref{lem:scalar}]
	We prove (ii) and (iii) before (i), whose proof uses the
	derivative of $h_{\xx}$ computed in (iii).

	(ii) For $\xx>1$ we have $1-\updelta^2=(\xx-1)/\xx$, and
	\eqref{eq:h_frozen} gives
	$\bar h_{\xx}(\kk)=\frac{\kk}{1+\kk}\log\xx+\frac{1-\kk}{2(1+\kk)}\log\frac{\xx}{\xx-1}$.
	Since $\frac{\kk}{1+\kk}=\frac12-\frac{1-\kk}{2(1+\kk)}$,
	this is the claim. For $\xx<1$ we have
	$1-\updelta^2=1-\xx$ and
	$\bar h_{\xx}(\kk)=-\frac{1-\kk}{2(1+\kk)}\log(1-\xx)$.

	(iii) Differentiating \eqref{eq:h_soft}, we see that the
	terms without logarithms cancel:
	\begin{equation}
		\label{eq:h_prime}
		h_{\xx}'(\kk)=\log\uplambda_+-\kk\log\xx+2\kk\log \kk-(1+\kk)\log(1+\kk)+(1-\kk)\log(1-\kk),\qquad0<\kk\le\updelta,\ \kk<1.
	\end{equation}
	Hence
	$(1-\kk^2)h_{\xx}'(\kk)+2\kk\ssp h_{\xx}(\kk)=\mathrm D_{\xx}(\kk)$,
	and (iii) follows by the quotient rule.

	(i) On the closed sets $\{\kk\le\updelta\}$ and
	$\{\kk\ge\updelta\}$ of $(0,\infty)\times[0,1]$ the
	branches \eqref{eq:h_soft} and \eqref{eq:h_frozen} are
	continuous (at the point $(1,1)$ of the second set, use
	$(1-\kk)^2\le(1-\updelta)^2$ and
	$(1-\updelta)^2\log(1-\updelta^2)\to0$). They agree at
	$\kk=\updelta$ together with their $\kk$-derivatives:
	substituting
	$\log\uplambda_+=2\log(1+\updelta)-2\log\updelta$,
	$\log\xx=-2\log\updelta$ for $\xx>1$, and
	$\log\uplambda_+=2\log(1+\updelta)$,
	$\log\xx=2\log\updelta$ for $\xx<1$, both branches give
	$h_{\xx}(\updelta)=\updelta(1-\updelta)\log \XX_+-\frac{(1-\updelta)^2}{2}\log(1-\updelta^2)$
	and
	$h_{\xx}'(\updelta)=(1-2\updelta)\log \XX_++(1-\updelta)\log(1-\updelta^2)$.
	Thus $h_{\xx}(\kk)$ is continuous in $(\xx,\kk)$, and so
	is $\bar h_{\xx}(\kk)$ on $\{\kk<1\}$. Since
	$h_{\xx}(1)=0$, we have
	\begin{equation*}
		\bar h_{\xx}(\kk)=-\frac{1}{1+\kk}\cdot\frac{1}{1-\kk}\int_{\kk}^1h_{\xx}'(s)\ssp ds,\qquad0<\kk<1.
	\end{equation*}
	The map $(\xx,s)\mapsto h_{\xx}'(s)$ is continuous on
	$(0,\infty)\times(0,1]$ once we set
	$h_{\xx}'(1)\coloneqq-\log \XX_+$. Since the derivatives
	of the two branches agree at $\kk=\updelta$, it suffices
	to check this at the points $(\xx_0,1)$. On the branch
	\eqref{eq:h_frozen},
	$h_{\xx}'(s)=(1-2s)\log \XX_++(1-s)\log(1-\updelta^2)$,
	where
	$(1-s)|\log(1-\updelta^2)|\le(1-\updelta)|\log(1-\updelta^2)|\to0$
	as $\xx\to1$, and on the branch \eqref{eq:h_soft}, the
	right-hand side of \eqref{eq:h_prime} tends to $0$ as
	$(\xx,s)\to(1,1)$. Averaging over $s\in[\kk,1]$ gives
	$\bar h_{\xx}(\kk)\to-\frac12h_{\xx_0}'(1)=\bar h_{\xx_0}(1)$
	as $(\xx,\kk)\to(\xx_0,1)$. Finally, $F\ge1$ by
	\Cref{prop:sites}, so \eqref{eq:asymptotics} and the
	continuity of $h_{\xx}$ give $h_{\xx}\ge0$, and hence
	$\bar h_{\xx}\ge0$.

	(iv) From the definition of $\mathrm D_{\xx}$,
	\begin{align*}
		\mathrm D_{\xx}'(\kk)&=2\kk\log\uplambda_+-\log\xx+2\log \kk-2(1+\kk)\log(1+\kk)-2(1-\kk)\log(1-\kk),\\
		\mathrm D_{\xx}''(\kk)&=2\Bigl(\log\uplambda_++\frac1\kk-\log\frac{1+\kk}{1-\kk}\Bigr),\qquad
		\mathrm D_{\xx}'''(\kk)=-\frac{2}{\kk^2}-\frac{4}{1-\kk^2}<0.
	\end{align*}
	So $\mathrm D_{\xx}''$ decreases strictly from $+\infty$
	at $0^+$ to $-\infty$ at $1^-$. Let $\kk_0\in(0,1)$ be
	its zero and $\kk_1\coloneqq\min(\kk_0,\updelta)$. Then
	$\mathrm D_{\xx}$ is strictly convex on $(0,\kk_1]$ and
	strictly concave on $[\kk_1,\updelta]$. At the right end,
	the substitutions of (i) give, for $\xx\ne1$,
	\begin{equation*}
		\mathrm D_{\xx}(\updelta)=(1-\updelta)^2\log|\beta|<0,\qquad \mathrm D_{\xx}'(\updelta)=-2(1-\updelta)\log|\beta|>0,
	\end{equation*}
	while for $\xx=1$ (where $\updelta=1$)
	$\mathrm D_1(1^-)=\mathrm D_1'(1^-)=0$ and
	$\kk_1=\kk_0<1$. By strict concavity, the derivative
	$\mathrm D_{\xx}'$ is strictly decreasing on
	$[\kk_1,\updelta)$, so
	$\mathrm D_{\xx}'>\mathrm D_{\xx}'(\updelta^-)\ge0$
	there, $\mathrm D_{\xx}$ is strictly increasing on
	$[\kk_1,\updelta]$, and
	$\mathrm D_{\xx}(\kk)<\mathrm D_{\xx}(\updelta^-)\le0$
	for $\kk_1\le \kk<\updelta$. In all cases
	$\mathrm D_{\xx}(\kk_1)<0$, while
	$\mathrm D_{\xx}(0^+)=\log\uplambda_+>0$. Let
	$\upalpha\coloneqq\inf\{\kk\in(0,\kk_1]\colon \mathrm D_{\xx}(\kk)\le0\}$.
	Then $\mathrm D_{\xx}(\upalpha)=0$, $\mathrm D_{\xx}>0$
	on $(0,\upalpha)$, and for $\upalpha<\kk<\kk_1$ convexity
	gives
	$\mathrm D_{\xx}(\kk)\le\frac{\kk_1-\kk}{\kk_1-\upalpha}\mathrm D_{\xx}(\upalpha)+\frac{\kk-\upalpha}{\kk_1-\upalpha}\mathrm D_{\xx}(\kk_1)<0$.
	This proves the sign pattern, so by (iii) $\bar h_{\xx}$
	is strictly increasing on $[0,\upalpha]$ and strictly
	decreasing on $[\upalpha,\updelta]$. By (ii),
	$\bar h_{\xx}'(\kk)=\log|\beta|/(1+\kk)^2<0$ on
	$(\updelta,1)$ if $\xx\ne1$, and (i) extends the
	monotonicity to $[\upalpha,1]$. For the closed form,
	solve $\mathrm D_{\xx}(\upalpha)=0$ for $\upalpha\log\xx$
	and substitute into
	$\frac{\upalpha^2}{2}\log\xx=\frac\upalpha2\cdot\upalpha\log\xx$
	in \eqref{eq:h_soft}: the terms with $\log\upalpha$
	cancel, and
	\begin{equation*}
		h_{\xx}(\upalpha)=\frac{1-\upalpha^2}{2}\bigl[\upalpha\log\uplambda_+-(1+\upalpha)\log(1+\upalpha)-(1-\upalpha)\log(1-\upalpha)\bigr].
	\end{equation*}
	Hence $\bar h_{\xx}(\upalpha)/\log2$ is the right-hand
	side of \eqref{eq:c_closed}.

	(v) At $\xx=2$ we have $\updelta=\frac1{\sqrt2}$ and
	$|\beta|=1$, so $\bar h_2=\frac12\log2$ on $[\updelta,1]$
	by (ii) and (i). The formulas for $\mathrm D_{\xx}$ and
	$\mathrm D_{\xx}'$ at $\updelta$ in (iv) hold for every
	$\xx\ne1$ and give
	$\mathrm D_2(\updelta)=\mathrm D_2'(\updelta)=0$. Since
	$\frac{1+\updelta}{1-\updelta}=(1+\sqrt2)^2=\uplambda_+$,
	we get $\mathrm D_2''(\updelta)=2/\updelta>0$. As
	$\mathrm D_{\xx}''$ is decreasing, $\mathrm D_2''>0$ on
	$(0,\updelta]$, so $\mathrm D_2$ is strictly convex
	there, and
	$\mathrm D_2(\kk)>\mathrm D_2(\updelta)+\mathrm D_2'(\updelta)(\kk-\updelta)=0$
	for $0<\kk<\updelta$. By (iii), $\bar h_2$ is strictly
	increasing on $[0,\updelta]$, so
	$\bar h_2(\kk)<\bar h_2(\updelta)=\frac12\log2$ for
	$\kk<\updelta$.
\end{proof}

\bibliographystyle{alpha}
\bibliography{bib}

@article{BilleyBergeron,
  author = {Bergeron, N. and Billey, S.},
  issn = {1058-6458,1944-950X},
  journal = {Experiment. Math.},
  mrnumber = {1281474},
  number = {4},
  pages = {257--269},
  title = {{R{C}-graphs and {Schubert} polynomials}},
  url = {http://projecteuclid.org/euclid.em/1048516036},
  volume = {2},
  year = {1993},
}

@article{GrothendieckShenanigans2024,
  author = {Morales, A.H. and Panova, G. and Petrov, L. and Yeliussizov, D.},
  doi = {10.1016/j.aim.2025.110510},
  journal = {Adv. Math.},
  pages = {110510},
  title = {{Grothendieck Shenanigans: Permutons from pipe dreams via integrable probability}},
  volume = {480},
  year = {2025},
  note = {arXiv:2407.21653 [math.PR]}
}

@article{colomo2024scaling,
  author = {Colomo, F. and Pronko, A.},
  title = {{Scaling limit of domino tilings on a pentagonal domain}},
  journal = {Phys. Rev. E},
  volume = {110},
  number = {5},
  pages = {054140},
  year = {2024},
  doi = {10.1103/PhysRevE.110.054140},
  note = {arXiv:2407.07849 [math-ph]}
}

@article{FK,
  author = {Fomin, S. and Kirillov, A.N.},
  doi = {10.1023/A:1008694825493},
  issn = {0925-9899,1572-9192},
  journal = {J. Algebraic Combin.},
  mrnumber = {1471891},
  number = {4},
  pages = {311--319},
  title = {{Reduced words and plane partitions}},
  url = {https://doi.org/10.1023/A:1008694825493},
  volume = {6},
  year = {1997},
}

@article{BilleyJockuschStanley1993,
  author = {Billey, S. C. and Jockusch, W. and Stanley, R. P.},
  doi = {10.1023/A:1022419800503},
  journal = {J. Algebraic Combin.},
  number = {4},
  pages = {345--374},
  title = {{Some combinatorial properties of {S}chubert polynomials}},
  volume = {2},
  year = {1993}
}

@article{HKYY2019reverse,
  author = {Hwang, B.-H. and Kim, J. S. and Yoo, M. and Yun, S.-M.},
  doi = {10.1016/j.jcta.2019.05.013},
  journal = {J. Combin. Theory Ser. A},
  note = {arXiv:1711.02337 [math.CO]},
  pages = {120--163},
  title = {{Reverse plane partitions of skew staircase shapes and $q$-{Euler} numbers}},
  volume = {168},
  year = {2019}
}

@article{merzon2016determinantal,
  author = {Merzon, G. and Smirnov, E.},
  doi = {10.1007/s40879-015-0078-9},
  journal = {Eur. J. Math.},
  note = {arXiv:1410.6857 [math.CO]},
  number = {1},
  pages = {227--245},
  title = {{Determinantal identities for flagged Schur and Schubert polynomials}},
  volume = {2},
  year = {2016}
}

@article{MoralesPakPanova2019,
  author = {Morales, A.H. and Pak, I. and Panova, G.},
  doi = {10.1090/proc/14369},
  journal = {Proc. Amer. Math. Soc.},
  note = {arXiv:1805.04341 [math.CO]},
  number = {4},
  pages = {1377--1389},
  title = {{Asymptotics of principal evaluations of Schubert polynomials for layered permutations}},
  volume = {147},
  year = {2019},
}

@article{Proctor90,
  author = {Proctor, R.},
  doi = {10.1016/S0195-6698(13)80128-X},
  issn = {0195-6698,1095-9971},
  journal = {European J. Combin.},
  mrnumber = {1059559},
  number = {3},
  pages = {289--300},
  title = {New symmetric plane partition identities from invariant theory work of {D}e {C}oncini and {P}rocesi},
  url = {https://doi.org/10.1016/S0195-6698(13)80128-X},
  volume = {11},
  year = {1990},
}

@article{MPP4GrothExcited,
  author = {Morales, A.H. and Pak, I. and Panova, G.},
  doi = {10.1007/s10958-022-05777-0},
  journal = {J. Math. Sci.},
  note = {arXiv:2108.10140 [math.CO]. Published in Zapiski Nauchnykh Seminarov POMI, Vol. 507, 2021, pp. 59--98},
  number = {5},
  pages = {630--657},
  title = {{Hook Formulas for Skew Shapes IV. Increasing Tableaux and Factorial Grothendieck Polynomials}},
  volume = {261},
  year = {2022},
}

@article{lascoux1982structure,
  author = {Lascoux, A. and Sch\"utzenberger, M.-P.},
  journal = {C. R. Acad. Sci. Paris S\'er. I Math.},
  number = {11},
  pages = {629--633},
  title = {{Structure de Hopf de l'anneau de cohomologie et de l'anneau de Grothendieck d'une vari\'et\'e de drapeaux}},
  volume = {295},
  year = {1982}
}

@inproceedings{fomin1994grothendieck,
  author = {Fomin, S. and Kirillov, A.N.},
  booktitle = {{Proceedings of the 6th Conference on Formal Power Series and Algebraic Combinatorics ({DIMACS}, 1994)}},
  pages = {183--190},
  title = {{Grothendieck polynomials and the Yang-Baxter equation}},
  year = {1994}
}

@article{forrester2019meet,
  author = {Forrester, P.J.},
  journal = {Random Matrices Theory Appl.},
  note = {arXiv:1806.10411 [math-ph]},
  number = {02},
  pages = {1930001},
  publisher = {World Scientific},
  title = {{Meet Andr{\'e}ief, Bordeaux 1886, and Andreev, Kharkov 1882--1883}},
  volume = {8},
  year = {2019}
}

@article{stanley2017some,
  author = {Stanley, R.},
  journal = {arXiv preprint},
  note = {arXiv:1704.00851 [math.CO]},
  title = {{Some Schubert shenanigans}},
  year = {2017}
}

@article{Weigandt2020_bumpless,
  author = {Weigandt, A.},
  doi = {10.1016/j.jcta.2021.105470},
  journal = {J. Combin. Theory Ser. A},
  note = {arXiv:2003.07342 [math.CO]},
  pages = {105470},
  title = {{Bumpless pipe dreams and alternating sign matrices}},
  volume = {182},
  year = {2021},
}

@book{ismailBook,
  author = {Ismail, M.E.H.},
  series = {Encyclopedia of Mathematics and its Applications},
  volume = {98},
  publisher = {Cambridge University Press},
  title = {{Classical and Quantum Orthogonal Polynomials in One Variable}},
  year = {2005}
}

@article{kuperberg1996another,
  author = {Kuperberg, G.},
  journal = {Int. Math. Res. Not.},
  note = {arXiv:math/9712207 [math.CO]},
  number = {3},
  pages = {139--150},
  title = {{Another proof of the alternating-sign matrix conjecture}},
  volume = {1996},
  year = {1996}
}

@article{zeilberger1996proof,
  author = {Zeilberger, D.},
  journal = {Electron. J. Combin.},
  note = {arXiv:math/9407211 [math.CO]},
  number = {2},
  pages = {R13},
  title = {{Proof of the alternating sign matrix conjecture}},
  volume = {3},
  year = {1996}
}

@book{saff2013logarithmic,
  author = {Saff, E. and Totik, V.},
  title = {{Logarithmic potentials with external fields}},
  series = {Grundlehren der mathematischen Wissenschaften},
  volume = {316},
  publisher = {Springer-Verlag},
  address = {Berlin},
  year = {1997},
  doi = {10.1007/978-3-662-03329-6}
}

@article{MarchenkoPastur,
  author = {Marchenko, V. and Pastur, L.},
  title = {{Distribution of eigenvalues for some sets of random matrices}},
  journal = {Math. USSR-Sb.},
  volume = {1},
  number = {4},
  pages = {457--483},
  year = {1967},
  doi = {10.1070/SM1967v001n04ABEH001994}
}

@article{KeatingSnaith2000Lfunctions,
  author = {Keating, J. and Snaith, N.},
  title = {{Random matrix theory and {$L$}-functions at $s=1/2$}},
  journal = {Commun. Math. Phys.},
  volume = {214},
  number = {1},
  pages = {91--110},
  year = {2000},
  doi = {10.1007/s002200000262}
}

@book{AndersonGuionnetZeitouniBook,
  author = {Anderson, G.W. and Guionnet, A. and Zeitouni, O.},
  publisher = {Cambridge University Press},
  series = {Cambridge Studies in Advanced Mathematics},
  title = {{An introduction to random matrices}},
  volume = {118},
  year = {2010}
}

@article{baik_rains2001algebraic,
  author = {Baik, J. and Rains, E.M.},
  title = {{Algebraic aspects of increasing subsequences}},
  journal = {Duke Math. J.},
  volume = {109},
  number = {1},
  pages = {1--65},
  year = {2001},
  doi = {10.1215/S0012-7094-01-10911-3},
  note = {arXiv:math/9905083 [math.CO]}
}

@book{Forrester-LogGas,
  author = {Forrester, P. J.},
  publisher = {Princeton University Press},
  series = {London Mathematical Society Monographs Series},
  title = {{Log-gases and random matrices}},
  volume = {34},
  year = {2010}
}

@book{Szego1975,
  author = {Szeg{\H{o}}, G.},
  title = {{Orthogonal Polynomials}},
  edition = {Fourth},
  series = {American Mathematical Society Colloquium Publications},
  volume = {23},
  year = {1975},
  publisher = {American Mathematical Society},
  address = {Providence, RI}
}

@book{Weyl1946,
  author = {Weyl, H.},
  publisher = {Princeton University Press},
  note = {Reprint of the second (1946) edition},
  title = {{The Classical Groups. Their Invariants and Representations}},
  year = {1997}
}

@article{LamLeeShimozono2021BPD,
  author = {Lam, T. and Lee, S. J. and Shimozono, M.},
  doi = {10.1112/S0010437X21007028},
  journal = {Compos. Math.},
  note = {arXiv:1806.11233 [math.CO]},
  number = {5},
  pages = {883--962},
  title = {{Back stable {Schubert} calculus}},
  volume = {157},
  year = {2021}
}

@article{LascouxSchutzenberger1982Schubert,
  author = {Lascoux, A. and Sch\"utzenberger, M.-P.},
  journal = {C. R. Acad. Sci. Paris S\'er. I Math.},
  pages = {447--450},
  title = {{Polyn\^omes de {Schubert}}},
  volume = {294},
  year = {1982}
}

@article{AndersonPanovaPetrov2026,
  author = {Anderson, D. and Panova, G. and Petrov, L.},
  title = {{Computation and sampling for {Schubert} specializations}},
  journal = {Proc. Natl. Acad. Sci. USA},
  volume = {123},
  number = {44},
  pages = {e2615757123},
  year = {2026},
  doi = {10.1073/pnas.2615757123},
  note = {arXiv:2603.20104 [math.CO]}
}

@article{BorodinOkounkov2000,
  author = {Borodin, A. and Okounkov, A.},
  title = {{A {Fredholm} determinant formula for {Toeplitz} determinants}},
  journal = {Integral Equations Operator Theory},
  volume = {37},
  number = {4},
  pages = {386--396},
  year = {2000},
  note = {arXiv:math/9907165}
}

@article{GeronimoCase1979,
  author = {Geronimo, J. S. and Case, K. M.},
  title = {{Scattering theory and polynomials orthogonal on the unit circle}},
  journal = {J. Math. Phys.},
  volume = {20},
  pages = {299--310},
  year = {1979}
}

@article{ColomoPronko2008EFP,
  author = {Colomo, F. and Pronko, A.},
  title = {{Emptiness formation probability in the domain-wall six-vertex model}},
  journal = {Nuclear Phys. B},
  volume = {798},
  pages = {340--362},
  year = {2008},
  doi = {10.1016/j.nuclphysb.2007.12.016},
  note = {arXiv:0712.1524 [math-ph]}
}

@article{BasorEhrhardt2009,
  author = {Basor, E. L. and Ehrhardt, T.},
  title = {{Determinant computations for some classes of {Toeplitz-Hankel} matrices}},
  journal = {Oper. Matrices},
  volume = {3},
  number = {2},
  pages = {167--186},
  year = {2009},
  doi = {10.7153/oam-03-09},
  note = {arXiv:0804.3073 [math.FA]}
}

@article{BumpGamburd2006,
  author = {Bump, D. and Gamburd, A.},
  title = {{On the averages of characteristic polynomials from classical groups}},
  journal = {Commun. Math. Phys.},
  volume = {265},
  number = {1},
  pages = {227--274},
  year = {2006},
  doi = {10.1007/s00220-006-1503-1},
  note = {arXiv:math-ph/0502043}
}

@article{KnutsonMiller2004,
  author = {Knutson, A. and Miller, E.},
  title = {{Subword complexes in {Coxeter} groups}},
  journal = {Adv. Math.},
  volume = {184},
  number = {1},
  pages = {161--176},
  year = {2004},
  doi = {10.1016/S0001-8708(03)00142-7},
  note = {arXiv:math/0309259 [math.CO]}
}

@article{dennin2022,
  author = {Dennin, H.},
  title = {{Pattern bounds for principal specializations of $\beta$-{Grothendieck} polynomials}},
  journal = {Algebr. Comb.},
  volume = {8},
  number = {3},
  pages = {745--763},
  year = {2025},
  doi = {10.5802/alco.422},
  note = {arXiv:2206.10017 [math.CO]}
}

@article{KitaevPronko2019,
  author = {Kitaev, A. and Pronko, A.},
  title = {{Some explicit results for the generalized emptiness formation probability of the six-vertex model}},
  journal = {J. Math. Sci.},
  volume = {238},
  number = {6},
  pages = {870--882},
  year = {2019},
  doi = {10.1007/s10958-019-04282-1},
  note = {Translated from Zap. Nauchn. Sem. POMI 465 (2017), 157--173}
}

@article{Zhang2025multilayered,
  author = {Zhang, N.},
  title = {{Principal specializations of {Schubert} polynomials, multi-layered permutations and asymptotics}},
  journal = {Adv. Appl. Math.},
  volume = {163},
  pages = {102806},
  year = {2025},
  doi = {10.1016/j.aam.2024.102806},
  note = {arXiv:2311.04487 [math.CO]}
}

@article{CharlierClaeys2025,
  author = {Charlier, C. and Claeys, T.},
  title = {{Asymptotics for the number of domino tilings of {L}-shaped {Aztec} domains}},
  journal = {arXiv preprint},
  year = {2025},
  note = {arXiv:2512.20388 [math.PR]}
}

@article{ColomoPronko2013,
  author = {Colomo, F. and Pronko, A.},
  title = {{Third-order phase transition in random tilings}},
  journal = {Phys. Rev. E},
  volume = {88},
  number = {4},
  pages = {042125},
  year = {2013},
  doi = {10.1103/PhysRevE.88.042125},
  note = {arXiv:1306.6207 [math-ph]}
}

@article{BenArousGuionnet1997,
  author = {Ben Arous, G. and Guionnet, A.},
  title = {{Large deviations for {Wigner}'s law and {Voiculescu}'s non-commutative entropy}},
  journal = {Probab. Theory Relat. Fields},
  volume = {108},
  number = {4},
  pages = {517--542},
  year = {1997},
  doi = {10.1007/s004400050119}
}

@article{GrossWitten1980,
  author = {Gross, D. and Witten, E.},
  title = {{Possible third-order phase transition in the large-{$N$} lattice gauge theory}},
  journal = {Phys. Rev. D},
  volume = {21},
  number = {2},
  pages = {446--453},
  year = {1980},
  doi = {10.1103/PhysRevD.21.446}
}

@article{DouglasKazakov1993,
  author = {Douglas, M. and Kazakov, V.},
  title = {{Large {$N$} phase transition in continuum {QCD}$_2$}},
  journal = {Phys. Lett. B},
  volume = {319},
  number = {1-3},
  pages = {219--230},
  year = {1993},
  doi = {10.1016/0370-2693(93)90806-S},
  note = {arXiv:hep-th/9305047 [hep-th]}
}

@article{MajumdarSchehr2014,
  author = {Majumdar, S. and Schehr, G.},
  title = {{Top eigenvalue of a random matrix: large deviations and third order phase transition}},
  journal = {J. Stat. Mech.},
  volume = {2014},
  number = {1},
  pages = {P01012},
  year = {2014},
  doi = {10.1088/1742-5468/2014/01/P01012},
  note = {arXiv:1311.0580 [cond-mat.stat-mech]}
}

@incollection{DesainteCatherineViennot1986,
  author = {Desainte-Catherine, M. and Viennot, G.},
  title = {{Enumeration of certain {Young} tableaux with bounded height}},
  booktitle = {{Combinatoire {\'e}num{\'e}rative ({Montr{\'e}al}, 1985)}},
  series = {Lecture Notes in Math.},
  volume = {1234},
  pages = {58--67},
  publisher = {Springer},
  year = {1986},
  doi = {10.1007/BFb0072509}
}

\noindent
\begin{minipage}[t]{0.49\textwidth}
	\textsc{G. Panova\\ University of Southern California\\ Los Angeles, CA, USA}

	E-mail: \texttt{gpanova@usc.edu}
\end{minipage}\hfill
\begin{minipage}[t]{0.49\textwidth}
	\textsc{L. Petrov\\ University of Virginia\\ Charlottesville, VA, USA}

	E-mail: \texttt{lenia.petrov@gmail.com}
\end{minipage}

\end{document}